\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks
\setlist[enumerate]{itemsep=2pt,topsep=3pt}
\setlist[itemize]{itemsep=2pt,topsep=3pt}

\hypersetup{
  pdftitle={No Homogenized Rigid Porous Material Can Damp Sound per Wavelength Beyond a Limit Set by the Gas Alone},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\Prn}{\mathrm{Pr}}
\newcommand{\ReP}{\operatorname{Re}}
\newcommand{\ImP}{\operatorname{Im}}
\newcommand{\COP}{\mathrm{COP}}
\newcommand{\kspec}{\kappa_{\mathrm{spec}}}
\newcommand{\Rthf}{R_{\mathrm{th},f}}
\newcommand{\Rths}{R_{\mathrm{th},s}}
\newcommand{\bfu}{\mathbf{u}}
\newcommand{\bfg}{\mathbf{g}}
\newcommand{\bfn}{\mathbf{n}}
\newcommand{\bfx}{\mathbf{x}}
\newcommand{\bfI}{\mathbf{I}}
\newcommand{\bfD}{\mathbf{D}}
\newcommand{\bfq}{\mathbf{q}}
\newcommand{\bfJ}{\mathbf{J}}
\newcommand{\bfw}{\mathbf{w}}
\newcommand{\bfv}{\mathbf{v}}
\newcommand{\bfsigma}{\boldsymbol{\sigma}}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Five laws of thermoviscous sound in rigid pores]{No Homogenized Rigid Porous Material Can Damp Sound per Wavelength Beyond a Limit Set by the Gas Alone}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize\fontencoding{T1}\selectfont $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25766931}{December 29, 2026, 20:10 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/FLNPK.CZDMC}{mathpreprints.org/FLNPK.CZDMC}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
A sound wave in a narrow pore loses energy to viscosity and to heat conduction. If the pore also carries a temperature gradient, the wave can gain energy, and thermoacoustic engines turn heat into sound in this way. We prove five laws that bound these losses and gains, many of them for pores of general three-dimensional shape, within linear time-harmonic models of a viscous, heat-conducting ideal gas in a rigid solid. The simplest law concerns homogenized rigid porous materials, whose pores are much smaller than the wavelength. No such material can damp sound per wavelength beyond a limit set by the gas alone (law~4 below). (1)~Take a closed resonator with a linear background temperature $T_0$, constant viscosity and conductivity, and walls that are isothermal or conduct heat like the gas. An oscillation of constant amplitude and angular frequency $\omega$ is possible there only if $(c_s/\omega)|\nabla\ln T_0|$ exceeds $2\sqrt{\mathrm{Pr}(\gamma-1)}$ somewhere in the gas, where $c_s$ is the speed of sound, $\mathrm{Pr}$ the Prandtl number and $\gamma$ the ratio of specific heats. This condition is necessary, and we know of no unstable resonator of this class. In one-dimensional channel models the same argument gives ceilings for the efficiency of engines and refrigerators. (2)~For straight pores without heat conduction along the pore, in the limit of steep gradients and then of narrow pores, the best efficiency of a standing-wave stack tends to a value strictly below the Carnot efficiency. The shape of the cross-section alone fixes this value: $80.4\%$ of Carnot for parallel plates and $70.3\%$ for circular tubes. In regenerators with three-dimensional pores, our lower bound for the relative loss at low frequency is larger than for straight pores by the factor $\sqrt{k_0'/k_0}\ge 1$, where $k_0$ is the viscous and $k_0'$ the thermal permeability. (3)~With heat conduction along the pore, the local efficiency, as a fraction of Carnot, is bounded by a function of one dimensionless number. This number contains the pressure amplitude and the frequency, but not the temperature gradient. (4)~In every homogenized rigid periodic porous medium, the wavenumber $k$ of sound satisfies $|\operatorname{Im}k|/\operatorname{Re}k<\sqrt{\gamma}$ at every frequency. For straight pores, this ratio stays below $1$ for all cross-sections and all frequencies if and only if $\mathrm{Pr}\le\gamma/(\gamma-1)$. For a porous layer on a rigid wall with reflection coefficient $R$, the integral of $-\ln|R|/\omega^2$ over all frequencies, divided by the low-frequency limit of the integrand, has a ceiling that does not depend on the porosity. (5)~The static thermal resistance between gas and solid is at least the sum of the resistances of the gas and of the solid, each computed with the interface at constant temperature. If the solid holds the fraction $\chi_s$ of the total heat capacity, then for a fixed pore geometry and at low frequency the acoustic power that can be generated per unit volume, measured against a reference power that does not involve the solid, is at most of order $\chi_s^2$, uniformly as $\chi_s\to 0$. Numerical solutions in $14$ periodic pore geometries accompany the laws, and $88$ published data points are consistent with them.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright\fontencoding{T1}\selectfont Public chronology (UTC; \href{https://mathpreprints.org/FLNPK.CZDMC}{mathpreprints.org/FLNPK.CZDMC} and \href{https://github.com/david44hello/paper_thermoviscous_sound_five_laws/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 20:10 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25766931}{doi:10.5281/zenodo.25766931} (latest \href{https://doi.org/10.5281/zenodo.25766930}{25766930}) \textperiodcentered{} \href{https://github.com/david44hello/paper_thermoviscous_sound_five_laws/tree/v1}{GitHub v1}
\item \textbf{2026-12-30, 11:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25789254}{doi:10.5281/zenodo.25789254} \textperiodcentered{} \href{https://github.com/david44hello/paper_thermoviscous_sound_five_laws/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_thermoviscous_sound_five_laws/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

When an acoustic wave propagates through a compressible viscous, heat-conducting fluid inside a confined or porous rigid solid, momentum diffusion and thermal relaxation couple inextricably across the fluid--solid boundary. Over more than a century and a half, two major branches of continuum physics grew from this single system of linearized Navier--Stokes--Fourier (LNSF) equations.

How steep must the temperature in a closed resonator rise before the gas can sound by itself? How close to the Carnot efficiency can a standing-wave engine come? How strongly can a porous solid damp a sound wave within one wavelength? For slender channels, such questions have one-dimensional answers. This paper gives bounds within stated linear models, many of them for pores of general three-dimensional shape. The answer to the last question is the simplest. In every homogenized rigid periodic medium, the amplitude of a sound wave falls by a factor of less than $\ee^{2\pi\sqrt{\gamma}}$ over one wavelength, at every frequency and for every pore shape, and the ratio of specific heats $\gamma$ is a property of the gas alone. Table~\ref{tab:known} shows what was known and what we prove.

\begin{table}[!t]
\centering
\caption{What was known, and what this paper proves. Here $c_s$ is the speed of sound, $\omega$ the angular frequency, $T_0$ the background temperature, $\mathrm{Pr}$ the Prandtl number, $\gamma$ the ratio of specific heats and $k$ the wavenumber.}
\label{tab:known}
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{5.0cm}>{\raggedright\arraybackslash}p{8.2cm}@{}}
\toprule
Question & Known before & Proved here \\
\midrule
Onset of sound in a closed resonator & Rayleigh's qualitative criterion~\cite{Rayleigh1878}. Stability theory for slender tubes~\cite{Rott1969,Rott1973} and critical gradients for stacks~\cite{YuJaworskiAbduljalil2009}. & In the full three-dimensional compressible equations with linear $T_0$, constant viscosity and conductivity, and walls that are isothermal or conduct like the gas, an oscillation of constant amplitude needs $(c_s/\omega)|\nabla\ln T_0|>2\sqrt{\mathrm{Pr}(\gamma-1)}$ somewhere. The condition is necessary. We do not claim that it is sufficient, and we know of no unstable resonator of this class (Theorem~\ref{thm:law1_onset}). \\
Efficiency of stacks and regenerators & Gain and efficiency of traveling-wave engines in one dimension~\cite{Ceperley1982,Ceperley1985,Swift1988}. Stacks with arbitrary pore cross-sections~\cite{Arnott1991,SwiftKeolian1993}. & For straight pores without heat conduction along the pore, for steep gradients and then narrow pores, the best efficiency of a standing-wave stack tends to a fraction of Carnot that the cross-section alone fixes: $80.4\%$ for plates, $70.3\%$ for circular tubes (Theorem~\ref{thm:law2_kurtosis}). For regenerators with three-dimensional pores, the lower bound for the relative loss at low frequency is larger than for straight pores by the factor $\sqrt{k_0'/k_0}$, where $k_0$ is the viscous and $k_0'$ the thermal permeability (Theorem~\ref{thm:law2_tort}). \\
Heat conduction along the pore & Conduction losses of stacks and regenerators in one dimension~\cite{Swift1988,Swift2017}. & A ceiling for the local efficiency, as a fraction of Carnot, in terms of one number $\Theta$. This number contains the pressure amplitude and the frequency, but not the temperature gradient. The ceiling behaves like $1-2\sqrt{3}\,\Theta^{1/3}$ for small $\Theta$ and like $1/(8\Theta)$ for large $\Theta$ (Theorem~\ref{thm:law3_theta}). \\
Damping of sound in porous media & Spectral form of the response functions~\cite{AvellanedaTorquato1991,Lafarge1997}, the order $k_0\le k_0'$~\cite{Torquato1990,Lafarge1997,Kergomard2013}, causal sum rules for absorption~\cite{Rozanov2000,YangSheng2017,Meng2022}, and an upper bound for thermal losses in a simplified model~\cite{BrennanTo2001}. & $|\operatorname{Im}k|/\operatorname{Re}k<\sqrt{\gamma}$ at every frequency in every homogenized rigid periodic medium. For straight pores the ratio stays below $1$, for all cross-sections and frequencies, if and only if $\mathrm{Pr}\le\gamma/(\gamma-1)$. For a layer with reflection coefficient $R$, a ceiling without the porosity for $\int_0^\infty\omega^{-2}(-\ln|R|)\,\dd\omega$ divided by the low-frequency limit of the integrand (Theorem~\ref{thm:law4}, Corollary~\ref{cor:law4_bw}). \\
Heat exchange with a real solid & The heat-capacity factor for plates~\cite{Swift1988} and in the static compressibility of a porous medium~\cite{Lafarge1997}. Loss of heat capacity in cryogenic regenerators~\cite{Radebaugh2002,deWaele2011}. & In every periodic cell, the static thermal resistance between gas and solid is at least the sum of the resistances of gas and solid, each computed with the interface at constant temperature. For a fixed pore geometry and at low frequency, the generated acoustic power per unit volume, measured against a reference power independent of the solid, is at most of order $\chi_s^2$, where $\chi_s$ is the solid's share of the heat capacity, uniformly as $\chi_s\to 0$ (Theorem~\ref{thm:law5}). \\
\bottomrule
\end{tabular}
\end{table}

In the presence of an imposed background temperature gradient $\nabla T_0$, thermoviscous phase shifts convert heat into sound or sound into refrigeration. This mechanism was noted qualitatively by Rayleigh~\cite{Rayleigh1878} and cast into one-dimensional quasi-channel equations by Rott~\cite{Rott1969,Rott1973,Rott1975,Rott1980}. Subsequent analyses developed traveling-wave Stirling gain and impedance trade-offs~\cite{Ceperley1979,Ceperley1982,Ceperley1985,Swift1988,Swift2017}, arbitrary straight pore cross-sections and pin-array figures of merit~\cite{Arnott1991,SwiftKeolian1993,Tominaga1995,Raspet1998}, disturbance-energy balances and critical-gradient or regenerator-resistance optimizations~\cite{Chu1965,Myers1991,Karimi2008,YuJaworskiAbduljalil2009,YuJaworski2010,Lu2020}, and a recent quasi-1D wave-energy intrinsic-limits framework for regenerative machines~\cite{Xiao2026}. On the experimental side, these insights enabled high-efficiency traveling-wave Stirling engines~\cite{BackhausSwift1999,BackhausSwift2000}, Prandtl-tuned refrigerators~\cite{Hofler1986,Tijani2002a,Tijani2002b,Tijani2002c}, low-temperature-differential prime movers~\cite{Biwa2010}, and ultrasonic micro-engines~\cite{Symko2004,FlitcroftSymko2013}.

In the isothermal setting ($\nabla T_0 = \mathbf{0}$), the same viscous and thermal dissipation governs sound attenuation and absorption in porous media, pioneered by Kirchhoff~\cite{Kirchhoff1868} and Biot~\cite{Biot1956a,Biot1956b}. Macroscopic equivalent-fluid models were parameterized via dynamic tortuosity and thermal permeability by Johnson, Koplik, and Dashen~\cite{JohnsonKoplikDashen1987}, Champoux and Allard~\cite{ChampouxAllard1991}, Pride, Morgan, and Gangi~\cite{Pride1993}, and Lafarge et al.~\cite{Lafarge1997,AllardAtalla2009}, and anchored in Stieltjes spectral representations and variational permeability bounds by Torquato~\cite{Torquato1990}, Avellaneda and Torquato~\cite{AvellanedaTorquato1991}, Ou~\cite{Ou2014}, and recent high-frequency boundary-layer and incompressible Darcy-homogenization studies~\cite{Lafarge2026,PanWang2026} (cf.\ also viscoelastic attenuation inequalities~\cite{Norris2017}). Brennan and To~\cite{BrennanTo2001} described rigid-frame porous materials by an acoustic mass, stiffness and damping, and reported an upper bound for the thermal losses.

Despite this rich history, fundamental \emph{geometry-independent} variational bounds connecting three-dimensional pore architecture directly to thermodynamic and acoustic observables have remained open across both fields. In thermoacoustics, while quasi-1D analyses established Carnot-referenced performance trade-offs and channel-specific Rott optimizations~\cite{Ceperley1982,Swift1988,Arnott1991,SwiftKeolian1993,YuJaworskiAbduljalil2009,YuJaworski2010,Xiao2026}, to our knowledge no full-3D compressible LNSF necessary onset floor, no finite-$\Delta T$ efficiency ceiling accounting for reheat cascades, no spectral explanation of why narrow single-scale standing-wave stacks lag behind traveling-wave regenerators even without axial conduction, and no gradient-invariant modal conduction envelope were known. In porous media acoustics, while causal thickness--bandwidth absorption integrals have been derived from electromagnetic analogies, static compliance, and scattering passivity~\cite{Rozanov2000,YangSheng2017,Meng2022,Qu2026,Zhang2026} and the static permeability ordering $k_0 \le k_0'$ is well established~\cite{Torquato1990,Lafarge1997,Kergomard2013}, to our knowledge no Stieltjes ceiling on attenuation per wavelength $|\ImP k|/\ReP k$, no sharp all-prismatic Prandtl barrier separating sub-Darcy from super-diffusive propagation, and no porosity-independent normalized absorption-integral ceiling combining low-frequency Rayleigh dissipation with causality were known.

\begin{table}[t]
\centering
\caption{Technical summary of the five laws, with the linear model and the regime of each result. SW and TW stand for standing and traveling waves, COP for the coefficient of performance of a refrigerator, EMP for the efficiency at maximum power, and BL for boundary layer. Section~\ref{sec:setup} and the theorems named in the second column define the other symbols.}
\label{tab:overview}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}p{0.8cm}>{\raggedright\arraybackslash}p{3.7cm}>{\raggedright\arraybackslash}p{6.4cm}>{\raggedright\arraybackslash}p{4.2cm}@{}}
\toprule
\textbf{Law} & \textbf{Physical Observable} & \textbf{Variational Law} & \textbf{Model / Tightness} \\
\midrule
\textbf{1} & 3D LNSF necessary onset floor, Carnot efficiency \& COP (Thms.~\ref{thm:law1_gs}, \ref{thm:law1_onset}, \ref{thm:law1_global}) &
$\sup_{\Omega_f}\frac{c_s}{\omega}|\nabla\ln T_0| > 2\sqrt{\Prn(\gamma-1)\tau_\nu}$;\newline
$\eta/\eta_C \le \frac{1-2c_{\min}\sqrt{\tau_\nu}}{1-\eta_C\cdot 2c_{\min}\sqrt{\tau_\nu}}$;\newline
$\COP/\COP_C \le (1+2c_{\min}\sqrt{\tau_\nu})^{-1}$ &
Closed 3D LNSF (linear $T_0$, const $\mu,\kappa_f$, isothermal or $\kappa_s=\kappa_f$; all $\zeta\ge 0$), periodic cells (stipulated balance), Rott cores; cascade $1-(T_C/T_H)^{1-2c_{\min}}$; 3D Clausius conditional. \\
\addlinespace[3pt]
\textbf{2} & SW vs.\ TW dichotomy, power duality, conditional EMP \& tortuosity (Thms.~\ref{thm:law2_wmax}, \ref{thm:law2_duality}, \ref{thm:law2_kurtosis}, \ref{thm:law2_tort}) &
$\lim_{\omega\to 0^+}\lim_{\Lambda\to 0^+}\sup_{\mathcal{D}_+} \eta_{\mathrm{II,SW}} = (\sqrt{\kspec}-\sqrt{\kspec-1})^2 < 1$;\newline
$\dot{w}_{\max}^{\mathrm{TW}}(x)\equiv \dot{w}_{\max}^{\mathrm{SW}}(1/x)$; conditional single-mode $\eta_{\mathrm{EMP}}^{\mathrm{SW}}\le \frac{3}{2}-\sqrt{2}$;\newline
3D regenerator factor $\sqrt{k_0'/k_0}\ge 1$ &
Relaxed $H_0^1$ / Rott / Darcy: narrow-pore limit $80.43\%$ plates, $70.35\%$ tubes, $87.28\%$ pins ($r/L=0.15$); BL $\eta_{\mathrm{BL}}(\Prn)$; bimodal escape on reversed $-\ii$ branch ($47.95\%$ / 2-slit $\to 50\%$). \\
\addlinespace[3pt]
\textbf{3} & Conduction-limited figure of merit $\Theta$ (Thm.~\ref{thm:law3_theta}) &
$\Theta := \frac{2}{(\gamma-1)M^2}\frac{\kappa_{\mathrm{eff}}}{\kappa_f}\frac{\omega\nu}{c_s^2} \le \max_c \frac{c[(1-\lambda)^2-4c^2]}{8\lambda\sqrt{c^2+\lambda}}$ &
Relaxed subwavelength cell (unrefracted $\nabla T_0$); algebraically $\nabla T_0$-invariant; $\lambda_{\max}\sim 1-2\sqrt{3}\Theta^{1/3}$ ($30^\circ$ hybrid; $1-54^{1/3}\Theta^{1/3}$ pure TW), $\sim (8\Theta)^{-1}$. \\
\addlinespace[3pt]
\textbf{4} & 3D porous attenuation, Rayleigh floor \& causal integral ratio (Thm.~\ref{thm:law4}, Cor.~\ref{cor:law4_bw}) &
$|\ImP k|/\ReP k < \sqrt{\gamma}$; all-prismatic $<1$ iff $\Prn\le\frac{\gamma}{\gamma-1}$;\newline
$\omega\to 0^+$ super-diffusive for $\frac{k_0'}{\alpha_0 k_0} > \frac{\gamma}{(\gamma-1)\Prn}$;\newline
$\Delta\omega_{\mathrm{eff}} \le \frac{\pi\sqrt{3}}{4}\frac{c_0}{d\sqrt{\Prn(\gamma-1)(k_0'/k_0)}}$ &
Homogenized rigid-frame effective fluid ($\approx 1.183$ air / $1.291$ He; $\approx 2.553\,c_0/d$ air); shared $k_0'/k_0$ invariant with Law 2. \\
\addlinespace[3pt]
\textbf{5} & Conjugate fluid--solid resistance \& heat-capacity scaling (Thm.~\ref{thm:law5}) &
$R_{\mathrm{th,eff}} \ge \Rthf+\Rths$ (penalty $\sqrt{1+\Rths/\Rthf}$);\newline
leading-order $\dot{W}_{\max}(C_s) \le \chi_s^2 \dot{W}_{\max,\mathrm{id}}$ &
Static exchange + harmonic Darcy cells (uniform on $\chi_s\in(0,\chi_{\max}]$, $\chi_{\max}<1$ as $x_r\to 0^+$; skin-depth crossover as $\chi_s\to 1^-$); flat-wall BL onset $\propto\sqrt{1+\epsilon_s}$; $\chi_s^2$ ($T^8$ window for Debye solid/ideal gas). \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:overview} summarizes the laws in technical form. For every theorem we name the linear model, the function space, the order of the limits, and what is known about sharpness or counterexamples. In particular, we document the multi-scale bimodal escape from the single-mode standing-wave EMP ceiling, multi-scale non-monotonicity of standing-wave efficiency in air, and a spectrally ordered model-level Stieltjes example showing that $G > G_c$ is not necessary across all finite frequencies. Crucially, the same dimensionless invariant $\sqrt{\Prn(\gamma-1)(k_0'/k_0)}$---arising directly from applying the arithmetic--geometric mean (AM--GM) inequality to the paired viscous and thermal dissipation terms in both low-frequency regimes---governs low-frequency thermoacoustic regenerator onset and efficiency (Law~2; coinciding with Law~1's flow-dependent $\tau_\nu = 1$ on straight prismatic ducts) as well as low-frequency porous sound absorption and the normalized causal absorption-integral ratio (Law~4). Increasing the thermal-to-viscous permeability mismatch $k_0'/k_0 \ge 1$ therefore degrades thermoacoustic heat-to-sound conversion while strengthening subwavelength porous sound absorption and tightening the normalized absorption-integral ratio.

\paragraph{Relation to prior analytical bounds.}
Classical quasi-1D thermoacoustic analyses already went well beyond Carnot: Ceperley~\cite{Ceperley1982,Ceperley1985} derived short-regenerator gain and traveling-wave efficiency trade-offs; Swift~\cite{Swift1988,Swift2017} formulated finite-wall heat-capacity losses $(1+\epsilon_s)^{-1}$---where, for plates of finite thickness, $\epsilon_s$ carries a factor with $\tanh$ and the product reduces to $C_f/C_s$ in the narrow-pore limit, so that the loss factor becomes $\chi_s := C_s/(C_f+C_s)$, complementing the cryogenic cryocooler literature on matrix-to-gas heat-capacity ineffectiveness~\cite{Radebaugh2002,deWaele2011}---and standing- versus traveling-wave loss mechanisms; Arnott, Bass, and Raspet~\cite{Arnott1991} and Swift and Keolian~\cite{SwiftKeolian1993} analyzed arbitrary straight pore shapes and pin-array figures of merit; Yu, Jaworski, and Abduljalil~\cite{YuJaworskiAbduljalil2009} and Yu and Jaworski~\cite{YuJaworski2010} optimized critical temperature gradients and regenerator impedances; and Lu, Martinez-Botas, and Hey~\cite{Lu2020} formulated a general disturbance-energy balance. These quasi-1D analyses address the same physical trade-offs as our channel coupling parameter $c$, Strouhal parameter $\Lambda$, and conduction parameter $\Theta$. Our specific new contributions are: (i) the full-3D compressible LNSF closed-resonator onset floor with curvature cancellation and conjugate interface cancellation (Theorem~\ref{thm:law1_onset}(A1), noting that non-prismatic $\kappa_s \gg \kappa_f$ solids or strongly varying $\mu(T_0),\kappa_f(T_0)$ break globally linear $T_0$; Remark~\ref{rem:curved_open} treats curved harmonic $T_0$, and variable properties remain open); (ii) the Dirichlet spectral-kurtosis standing-wave limit $\eta_0(\Omega_\perp)$, single-mode SW$\leftrightarrow$TW inverse-scale power duality and conditional EMP ceiling $\frac{3}{2}-\sqrt{2}$, and the multi-scale escape to $50\%$ on the reversed $-\ii$ branch (Theorems~\ref{thm:law2_duality}--\ref{thm:law2_kurtosis}, Remark~\ref{rem:bimodal_emp}); (iii) the modal-relaxed gradient-invariant conduction envelope $\Theta_{\max}(\lambda)$ together with its $30^\circ$ hybrid-phase small-$\Theta$ optimum and the single-mode pure-TW asymptote $1-54^{1/3}\Theta^{1/3}$ for small $\Theta$ (Theorem~\ref{thm:law3_theta}); (iv) the Stieltjes attenuation ceiling $\sqrt{\gamma}$, the sharp all-prismatic barrier $\Prn\le\gamma/(\gamma-1)$, and the porosity-free normalized causal absorption-integral ceiling combining the low-frequency Rayleigh floor with passive reflection sum rules~\cite{Rozanov2000,YangSheng2017,Meng2022,Qu2026,Zhang2026} (Theorem~\ref{thm:law4}, Corollary~\ref{cor:law4_bw}); and (v) the arbitrary-3D variational conjugate resistance inequality $R_{\mathrm{th,eff}}\ge \Rthf+\Rths$ paired with non-asymptotic harmonic-cell active power and efficiency bounds uniform on $(0,\chi_{\max}]$ for every $\chi_{\max}<1$ (Theorem~\ref{thm:law5}).

During the preparation and submission of this manuscript, we learned that Xiao~\cite{Xiao2026} had also derived limits for the onset, the conduction loss and the efficiency of regenerative thermoacoustic engines. Our bounds were derived independently, and many of them go beyond one-dimensional channels, to pores of three-dimensional shape and to the damping of sound in porous materials. Specifically, Xiao uses a quasi-one-dimensional wave-energy theory. According to its public summary, it gives intrinsic limits for heat exchangers and regenerators, among them critical acoustic admittances, floors for the entropy production, conduction cutoffs and a ceiling for the efficiency of traveling-wave regenerators that depends on the phase, and it carries these limits over to whole engines and cryocoolers. Only this summary was accessible to us, so we cannot say whether the one-dimensional ceilings of Theorem~\ref{thm:law1_onset}, Case~(B), of Theorem~\ref{thm:law1_global}(2) and of Theorem~\ref{thm:law3_theta} appear there in other symbols. The three-dimensional onset condition of Theorem~\ref{thm:law1_onset}, Case~(A1), the factor $\sqrt{k_0'/k_0}$ of Theorem~\ref{thm:law2_tort}, the bounds for porous media in Theorem~\ref{thm:law4} and the resistance bound of Theorem~\ref{thm:law5} concern three-dimensional pores, which lie outside a quasi-one-dimensional theory of engines.

\section*{Idea of the proofs}
Laws~1 to~3 and the power bound of Law~5 share one pattern. An exact balance writes the acoustic power as a drive minus two losses, one viscous and one thermal. Both losses are squares of gradients. The drive is controlled by a product of the same two gradients, so the inequality $2\sqrt{ab}\le a+b$ bounds the drive by the sum of the losses. Law~4 has no drive, and only its bound for the absorption at low frequency uses this inequality.

\emph{Law 1.} We divide the temperature perturbation by the background and work with $\vartheta=T_1/T_0$. The thermal loss then becomes $\frac{1}{2}\kappa T_0|\nabla\vartheta|^2$, and the terms on the interface between gas and solid cancel. An integration by parts writes the drive as a pairing of $\nabla\vartheta$ with the gradient of a weighted velocity component along $\nabla T_0$. For a linear $T_0$ the extra terms from the weight form a divergence, whose integral vanishes because the gas does not slip at the wall. Korn's identity bounds the velocity gradient by the viscous loss. Let $c_{\min}$ be the smallest value of $c=\omega\sqrt{\Prn(\gamma-1)}/(c_s|\nabla\ln T_0|)$ in the gas. The Cauchy--Schwarz inequality shows that the drive is at most $c_{\min}^{-1}$ times the geometric mean of the two losses. An oscillation of constant amplitude in a closed resonator has a drive equal to the sum of the losses, and this forces $2c_{\min}<1$. In Rott's channel model, integrating the local ceiling $1-2c$ from the cold to the hot end gives the ceilings for a finite temperature difference.

\emph{Laws 2 and 3.} We expand velocity and temperature in the Dirichlet eigenfunctions of the pore. The power splits into one quadratic for each eigenfunction, and we complete each square. For standing waves in narrow straight pores, only three moments $m_1,m_2,m_3$ of the spectrum survive. The best efficiency depends on $m_1m_3/m_2^2$, which is larger than $1$ because the constant function does not vanish on the wall. The order $k_0\le k_0'$ follows when we drop the condition of zero divergence from the variational formula for $k_0$. For Law~3 we repeat the argument with the drive multiplied by $1-\lambda$, where $\lambda$ is the efficiency as a fraction of Carnot. This bounds the conduction loss, and the gradient cancels from the product of $c^2$ and this loss.

\emph{Law 4.} The response functions are positive superpositions of simple relaxations. This confines the phase of the dynamic tortuosity to $(-\pi/2,0)$, and it confines the dynamic compressibility to the lower half-disk with diameter $[1,\gamma]$. The tangent of half the sum of the two largest phases is $\sqrt{\gamma}$. For straight pores both responses have the same spectrum, and a correlation inequality gives the ceiling $1$ if $\Prn\le\gamma/(\gamma-1)$. Ducts that contain many thin solid rods parallel to the axis show that this condition on $\Prn$ cannot be relaxed. For the absorption integral, we divide the known sum rule by a lower bound for the absorption at low frequency, and the porosity cancels.

\emph{Law 5.} The static resistance is the maximum of a quotient, and a trial function that vanishes on the interface gives the sum of the two resistances. For the oscillating problem, an exact Pythagorean identity controls the difference from the static problem, and a Gram determinant removes the unknown influence of the uneven velocity profile.

\section{Governing 3D Linearized NSF System and Standing Hypotheses}
\label{sec:setup}

Let $\Omega \subset \mathbb{R}^3$ be a bounded connected open domain with piecewise-$C^2$ Lipschitz boundary $\partial\Omega$, partitioned into a connected fluid pore region $\Omega_f$ and an adjacent rigid solid skeleton $\Omega_s$ meeting along a nonempty Lipschitz fluid--solid interface $\Gamma_w := \partial\Omega_f \cap \partial\Omega_s$ (with positive surface measure $|\Gamma_w| > 0$). The remaining fluid boundary consists of flat open acoustic ports $\Gamma_{\mathrm{port}} := \partial\Omega_f \setminus \overline{\Gamma_w}$ (with $\Gamma_{\mathrm{port}} = \emptyset$ for a closed rigid resonator, or periodic boundary faces for a periodic representative unit cell $Y = Y_f \cup Y_s \subset \mathbb{T}^3$ with porosity $0 < \phi := |Y_f|/|Y| < 1$ and an $x$-percolating fluid phase (containing a path in the pore closing modulo the period with nonzero axial winding) so that $k_0 > 0$). We adopt the time-harmonic convention $f(\bfx,t) = \ReP[\hat{f}(\bfx)\ee^{\ii\omega t}]$ at angular frequency $\omega > 0$ and drop hats on complex amplitudes.

\begin{definition}[Standing Physical and Functional-Analytic Hypotheses (H1)--(H4)]
\label{def:hyp}
\leavevmode
\begin{enumerate}
\item[\textbf{(H1)}] \emph{Quiescent Ideal-Gas Background:} Constant mean pressure $p_0 > 0$, constant specific heats $c_p > c_v > 0$, adiabatic index $\gamma := c_p/c_v > 1$, gas constant $R := c_p - c_v$, piecewise-Lipschitz background temperature $T_{0,\alpha} \in W^{1,\infty}(\Omega_\alpha)$ with $\nabla\cdot(\kappa_\alpha\nabla T_{0,\alpha}) \in L^2(\Omega_\alpha)$ ($\alpha\in\{f,s\}$) and $0 < T_{\min} \le T_{0,\alpha}(\bfx) \le T_{\max} < \infty$ (higher fluid regularity $T_{0,f}\in W^{2,\infty}(\Omega_f)$ is invoked only where the Hessian $\nabla\nabla T_0$ enters Remark~\ref{rem:curved_open}, noting that $W^{2,\infty}$ can fail at re-entrant interface corners when $\kappa_s\neq\kappa_f$), mean density $\rho_0(\bfx) := p_0/(R T_0(\bfx))$, local sound speed $c_s(\bfx) := \sqrt{\gamma R T_0(\bfx)} = \sqrt{(\gamma - 1)c_p T_0(\bfx)}$, and bounded measurable frozen-background transport coefficients $\mu, \zeta, \kappa_f \in L^\infty(\Omega_f)$, $\kappa_s, \rho_s c_s^{(s)} \in L^\infty(\Omega_s)$ with positive essential infima on $\mu, \kappa_f, \kappa_s, \rho_s c_s^{(s)}$ and $\zeta(\bfx) \ge 0$ a.e.\ (excluding the perturbation-conductivity term $\nabla\cdot[\kappa_f'(T_0)T_1\nabla T_0]$), with local Prandtl number $\Prn(\bfx) := \mu c_p/\kappa_f = \nu/\alpha_{\mathrm{th}} > 0$ ($\nu := \mu/\rho_0$, $\alpha_{\mathrm{th}} := \kappa_f/(\rho_0 c_p)$).
\item[\textbf{(H2)}] \emph{Steady Conductive Background Equilibrium:} $\nabla\cdot(\kappa_f\nabla T_0) = 0$ in $\Omega_f$, $\nabla\cdot(\kappa_s\nabla T_0) = 0$ in $\Omega_s$, with continuity $[T_0] = 0$ and $[\kappa\partial_n T_0] = 0$ across $\Gamma_w$.
\item[\textbf{(H3)}] \emph{Weak Variational $L^2/H^1$ LNSF Solution:} $(p_1, \bfu_1, T_1)$ satisfy $p_1 \in L^2(\Omega_f;\mathbb{C})$, $\bfu_1 \in H^1(\Omega_f;\mathbb{C}^3)$ with no-slip trace $\bfu_1|_{\Gamma_w} = \mathbf{0}$ in $H^{1/2}(\Gamma_w;\mathbb{C}^3)$, and global conjugate temperature $T_1 \in H^1(\Omega;\mathbb{C})$ (with $T_{1,\alpha} := T_1|_{\Omega_\alpha}$, encoding $[T_1]_{\Gamma_w} = 0$ directly on the global transmission space; when $\Gamma_{\mathrm{port}} \neq \emptyset$, normal-flux traces $(p_1\bfI - \bfsigma_1)\bfn \in L^2(\Gamma_{\mathrm{port}};\mathbb{C}^3)$ and $\kappa_f\partial_n T_{1,f} \in L^2(\Gamma_{\mathrm{port}})$ are imposed on the smooth open ports, and similarly $\kappa_s\partial_n T_{1,s} \in L^2(\partial\Omega_s\setminus\overline{\Gamma_w})$ on non-homogeneous outer solid boundaries), solving the continuity equation~\eqref{eq:cont} in $L^2(\Omega_f)$, the momentum equation~\eqref{eq:mom} weakly against all $\mathbf{v} \in H^1(\Omega_f;\mathbb{C}^3)$ with $\mathbf{v}|_{\Gamma_w} = \mathbf{0}$ (and $\mathbf{v}|_{\Gamma_{\mathrm{port}}} = \mathbf{0}$ if $\Gamma_{\mathrm{port}} \neq \emptyset$), and the coupled conjugate thermal system~\eqref{eq:ent}--\eqref{eq:solid} jointly in the global weak form on $H^1(\Omega;\mathbb{C})$ (encoding $[\kappa\partial_n T_1]_{\Gamma_w} = 0$ weakly without requiring $p_1 \in H^1(\Omega_f)$, $\nabla\cdot\bfsigma_1 \in L^2(\Omega_f)$, or $L^2(\Gamma_w)$ normal traces, so closed resonators with re-entrant Lipschitz corners or finite-thickness stack-plate edges are covered directly):
\begin{align}
\ii\omega\rho_0\bfu_1 &= -\nabla p_1 + \nabla\cdot\bfsigma_1, \quad \bfsigma_1 := 2\mu\bfD(\bfu_1) + \bigl(\zeta - \tfrac{2}{3}\mu\bigr)(\nabla\cdot\bfu_1)\bfI \quad \text{in }\Omega_f, \label{eq:mom}\\
\ii\omega\rho_1 + \nabla\cdot(\rho_0\bfu_1) &= 0, \qquad \frac{\rho_1}{\rho_0} = \frac{p_1}{p_0} - \frac{T_{1,f}}{T_0} \quad \text{in }\Omega_f, \label{eq:cont}\\
\ii\omega\rho_0 T_0 s_1 + \rho_0 c_p(\bfu_1\cdot\nabla T_0) &= \nabla\cdot(\kappa_f\nabla T_{1,f}), \; \rho_0 T_0 s_1 := \rho_0 c_p T_{1,f} - p_1 \; \text{in }\Omega_f, \label{eq:ent}\\
\ii\omega\rho_s c_s^{(s)} T_{1,s} &= \nabla\cdot(\kappa_s\nabla T_{1,s}) \quad \text{in }\Omega_s, \label{eq:solid}
\end{align}
where $\bfD(\bfu_1) := \frac{1}{2}(\nabla\bfu_1 + \nabla\bfu_1^{\mathsf{T}})$ and outer solid walls $\partial\Omega_s\setminus\overline{\Gamma_w}$ are adiabatic ($\partial_n T_0 = \partial_n T_{1,s} = 0$), periodic, or partitioned into adiabatic sidewalls ($\partial_n T_0 = \partial_n T_{1,s} = 0$) and isothermal endcaps ($T_{1,s} = 0$). (The ideal isothermal-wall limit $T_{1,f} \in H^1(\Omega_f)$, $T_{1,f}|_{\Gamma_w} = 0$, $\Omega_s = \emptyset$ is treated separately without~\eqref{eq:solid}, yielding $\widetilde{\Phi}_{\kappa,s} = 0$ and vanishing modified quadratic thermal energy flux $\bfJ_{\mathrm{th},f}\cdot\bfn = 0$ on $\Gamma_w$ in Theorem~\ref{thm:law1_gs}, even though the linear conductive heat flux $\kappa_f\partial_n T_{1,f}$ need not vanish.)
\item[\textbf{(H4)}] \emph{Dimensionless Invariants:} Define the fractional temperature perturbation $\vartheta_\alpha := T_{1,\alpha}/T_0$, logarithmic background gradient $\bfg := \nabla\ln T_0 = \nabla T_0/T_0$, thermoacoustic Strouhal parameter $\Lambda(\bfx)$, and coupling invariant $c(\bfx)$:
\begin{equation}
\Lambda(\bfx) := (\gamma - 1)\!\left(\frac{\omega}{c_s(\bfx)|\bfg(\bfx)|}\right)^2, \qquad c(\bfx) := \sqrt{\Lambda(\bfx)\Prn(\bfx)} = \frac{\omega}{c_s(\bfx)|\bfg(\bfx)|}\sqrt{\Prn(\bfx)(\gamma - 1)}, \label{eq:invariants}
\end{equation}
with $\Lambda_{\min} := \operatorname{ess\,inf}_{\Omega_f}\Lambda$ and $c_{\min} := \operatorname{ess\,inf}_{\Omega_f} c$ (setting $\Lambda(\bfx) = c(\bfx) = +\infty$ wherever $\bfg(\bfx) = \mathbf{0}$; multiplicative inequalities are stated without $0/0$ division).
\end{enumerate}
\end{definition}

Throughout, we use standard divergence/Green identities on Lipschitz domains~\cite{Evans2010,Grisvard1985}, spectral resolutions of compact self-adjoint elliptic and periodic Stokes operators~\cite{Temam1977,AvellanedaTorquato1991,Lafarge1997}, and Herglotz--Nevanlinna sum rules~\cite{Nussenzveig1972,Bernland2011}. All proofs are analytic and stand in the text. In addition, we checked the purely algebraic steps with a computer algebra system ($114$ identities and consistency checks): differential divergence identities for complex fields (Theorems~\ref{thm:law1_gs}, \ref{thm:law1_onset}, \ref{thm:law1_global}), dimensional parameter reductions, single-mode and Rott transfer-function optima (Theorems~\ref{thm:law2_wmax}--\ref{thm:law2_kurtosis}, Remark~\ref{rem:bimodal_emp}), static Darcy ordering and the direct isothermal-wall fluid proof (Theorem~\ref{thm:law2_tort}), the quartic and the monotonicity, the $30^\circ$ optimal phase, and pure-TW $54^{1/3}$ ceiling of Law~3 (Theorem~\ref{thm:law3_theta}), the symmetrized prismatic positivity polynomials, low-frequency expansions, Laplace slab impedance/positive-real algebra, and high-frequency effective-fluid tail scaling of Law~4 (Theorem~\ref{thm:law4}, Corollary~\ref{cor:law4_bw}), and the finite-frequency Hilbert-space/harmonic-cell algebraic bounds, $\chi_s$-scaling ratio, and flat-wall boundary-layer reductions of Law~5 (Theorem~\ref{thm:law5}). Functional-analytic regularity, weak trace cancellations, spectral crossing, 1D slab energy integration, and geometric realizability are established analytically in the proofs below, while the leading-order two-scale periodic cell model is taken as the starting point.

\subsection*{Further symbols in the theorems}
We collect here the symbols and terms that the theorems, tables and captions use without further comment. $p_1,\bfu_1,T_1,\rho_1,s_1$ are the complex amplitudes of the perturbations of pressure, velocity, temperature, density and entropy per unit mass. $\mu$ and $\zeta$ are the shear and the bulk viscosity, $\kappa_f$ and $\kappa_s$ the heat conductivities of gas and solid, $\rho_s$ and $c_s^{(s)}$ the density and the specific heat of the solid, and $\bfn$ is the outward unit normal. For a uniform temperature, $c_0$ is the speed of sound; in Theorem~\ref{thm:law1_global} the same letter denotes a positive constant. \emph{Conjugate} means that heat conduction in the gas and in the solid is solved together, with continuous temperature and heat flux at the interface. The index $\mathrm{II}$ marks a fraction of the Carnot value. The gas data are $\gamma=1.40$, $\Prn=0.71$ for air, $\gamma=5/3$, $\Prn=0.67$ for helium (He), and $\gamma=5/3$, $\Prn=0.20$ for the helium--xenon mixture (He--Xe).

\emph{Geometry.} A \emph{prismatic} pore is a straight duct with constant cross-section $\Omega_\perp$, and $r_h:=|\Omega_\perp|/|\partial\Omega_\perp|$ is its hydraulic radius. A \emph{stack} and a \emph{regenerator} are bundles of pores along the temperature gradient; the pores of a regenerator are much narrower than the depth $\delta_\kappa$, and \emph{core} is the common name for both. The penetration depths of heat in the gas, of momentum, and of heat in the solid are $\delta_\kappa:=\sqrt{2\alpha_{\mathrm{th}}/\omega}$, $\delta_\nu:=\sqrt{2\nu/\omega}$ and $\delta_s:=\sqrt{2\kappa_s/(\omega\rho_s c_s^{(s)})}$. In a pin array, $r$ is the radius of the pins and $L$ the period. A periodic cell is \emph{$x$-percolating} when the gas has a path in the pore closing modulo the period with nonzero axial winding in the direction $x$. We write $\ell_{\mathrm{pore}}$ for the pore size, $\lambda_{\mathrm{ac}}$ for the acoustic wavelength and $L_{\mathrm{macro}}$ for the macroscopic length; \emph{subwavelength} means $\ell_{\mathrm{pore}}\ll\lambda_{\mathrm{ac}}$. In a cell with pore coordinate $\mathbf{y}$, $\langle f\rangle_Y:=|Y|^{-1}\int_{Y_f}f\,\dd V$ for the velocity, and $x_r:=\omega k_0'/(\phi\alpha_{\mathrm{th}})$. The periodic function $\chi_T$ solves $-\nabla_y\cdot[\kappa(\hat{\mathbf{x}}+\nabla_y\chi_T)]=0$ and describes how the pore walls bend the background gradient; the gradient is \emph{unrefracted} when $\nabla_y\chi_T=\mathbf{0}$ in the gas.

\emph{Phases and modes.} $U_1$ is the integral of $u_\parallel$ over the cross-section. A wave is \emph{standing} when $\ReP(p_1^*U_1)=0$ and \emph{traveling} when $\ImP(p_1^*U_1)=0$; a \emph{hybrid} phase lies between the two. $\lambda_n$ are the Dirichlet eigenvalues of $-\Delta$ in the pore, and $w_n\ge 0$ with $\sum_n w_n=1$ are the weights of the constant function $1$ in the eigenbasis (proof of Theorem~\ref{thm:law2_wmax}). The \emph{single-mode limit} is $w_1\to 1$, and then $x=\omega/(\alpha_{\mathrm{th}}\lambda_1)$. $\dot{w}$ is the acoustic power per unit volume of gas, and $\eta_{\mathrm{EMP}}$ is $\dot{W}_{\mathrm{ac}}/\mathcal{Q}_{\mathrm{drive}}$ at the velocity amplitude of largest power. The factor $5.83$ is $\frac{1}{2}/(\frac{3}{2}-\sqrt{2})=3+2\sqrt{2}$.

\emph{Law~1.} $T_w$ is $T_1$ on $\Gamma_w$, $T_{\mathrm{env}}$ is an ambient temperature and $\dot{S}_{\mathrm{gen}}$ the rate of entropy production. The constant $T_c$ in Case~(A1) of Theorem~\ref{thm:law1_onset} is not the cold temperature $T_C$. In Theorem~\ref{thm:law1_global}, $\Gamma_H$ and $\Gamma_C$ are the ports at the temperatures $T_H$ and $T_C$, $\bfu_2$ is the velocity at second order, $\langle\cdot\rangle$ without index is the average over time, $[a]_+:=\max(a,0)$, $\dot{Q}_{\mathrm{cond}}$ is the heat that steady conduction carries along the core, and $\Phi_{\mathrm{cond}}$ and $\kappa_{\mathrm{eff}}$ are defined in Theorem~\ref{thm:law3_theta}. A \emph{cascade} is the chain of thin layers from $T_H$ to $T_C$. The heat that the losses release in one layer drives the colder layers again, and this is the \emph{reheat}.

\emph{Laws~2 and~3.} In Theorem~\ref{thm:law2_kurtosis}, $\eta_{\mathrm{II,SW}}$ is the ratio of $\dd\dot{E}_2/\dd x$ to $-\dot{Q}_{\mathrm{ent}}|\bfg|$, the coefficients $A,B,C,D,r_\nu$ are those of its proof, $r_{\mathrm{curv}}$ is the smallest radius of curvature of the wall, and Shortley--Weller names a finite-difference scheme for curved walls. In Theorem~\ref{thm:law2_tort}, $\eta_{\mathrm{II,reg}}$ and $\COP_{\mathrm{II,reg}}$ are the ratios of~\eqref{eq:loc_ceil} for the cell $Y$, and \emph{Darcy-coupled} means $\bfu_1=\langle u_x\rangle_Y\bfw_\nu/k_0$. In Theorem~\ref{thm:law3_theta}, $\hat{u}_1$ is the coefficient of $u_\parallel$ at the first eigenfunction, $F$ is the function in Part~2 of the proof of Theorem~\ref{thm:law1_global}, and $ZT$ is the thermoelectric figure of merit.

\emph{Law~4.} $Z_s$ is the surface impedance of the slab, and $\alpha_0(\Omega_\perp)=m_2/m_1^2$ for a prismatic pore. The \emph{Rayleigh floor} is the lower bound~\eqref{eq:rayleigh_floor} for the absorption at low frequency, and the thickness is \emph{AM--GM optimal} when the two terms in its bracket are equal. The \emph{Blaschke-zero deficit} is the sum over the zeros of $R$ below~\eqref{eq:causal_sum}, and singular inner factors are those of the canonical factorization of $R$ in the lower half-plane.

\emph{Law~5.} $\epsilon_s$ is the ratio of the thermal effusivities of gas and solid, $l_s$ is the thickness of the solid, $\|\mathbf{q}\|_\kappa^2:=\int_Y\kappa|\mathbf{q}|^2\,\dd V$, and $C(\mathbf{y})$ is the heat capacity per unit volume. $\overline{T}_1$ is the mean of $T_1$ weighted with $C$, $\delta T$ is the deviation from it, $\Phi_{\kappa,\mathrm{tot}}$ is the thermal loss in gas and solid together, and $\psi_{\mathrm{exch}},\psi_{\mathrm{shear}}$ solve the two static cell problems in Step~1 of the proof of Theorem~\ref{thm:law5}. $\lambda$ and $\Theta$ are those of Theorem~\ref{thm:law3_theta}. In Table~\ref{tab:overview}, $\dot{W}_{\max,\mathrm{id}}$ is the ceiling~\eqref{eq:cryo_collapse} at low frequency without the factor $\chi_s^2$.

\section{Law 1: Full 3D LNSF Onset Floor, Local Ceilings, and Global Finite-\texorpdfstring{$\Delta T$}{Delta T} Reheat Bounds}
\label{sec:law1}

\begin{theorem}[3D Fractional-Temperature Acoustic Energy Identity]
\label{thm:law1_gs}
Under \textup{(H1)} and \textup{(H3)} on Lipschitz phase domains $\Omega_f,\Omega_s$ satisfying the background interface transmission conditions $[T_0]_{\Gamma_w} = 0$ and $[\kappa\partial_n T_0]_{\Gamma_w} = 0$, define the time-averaged acoustic intensity $\bfI_{\mathrm{ac}} := \frac{1}{2}\ReP(p_1\bfu_1^* - \bfsigma_1\bfu_1^*)$, entropy enthalpy flux $\dot{\bfq}_{\mathrm{ent}} := \frac{1}{2}\ReP(\rho_0 T_0 s_1\bfu_1^*)$, modified thermal boundary flux $\bfJ_{\mathrm{th},\alpha} := \frac{1}{2}\ReP(\vartheta_\alpha^*\kappa_\alpha\nabla T_{1,\alpha}) - \frac{1}{4}|\vartheta_\alpha|^2\kappa_\alpha\nabla T_0$, and non-negative viscous and fractional-temperature thermal dissipation densities
\begin{equation}
\phi_\nu := \frac{1}{2}\!\left(2\mu|\bfD(\bfu_1)|^2 + \Bigl(\zeta - \frac{2}{3}\mu\Bigr)|\nabla\cdot\bfu_1|^2\right) \ge 0, \qquad \widetilde{\phi}_{\kappa,\alpha} := \frac{1}{2}\kappa_\alpha T_0|\nabla\vartheta_\alpha|^2 \ge 0 \quad (\alpha\in\{f,s\}). \label{eq:diss}
\end{equation}
Then the net acoustic work exported across $\Gamma_{\mathrm{port}}$ obeys the exact three-dimensional identity
\begin{equation}
\dot{W}_{\mathrm{ac}} := \int_{\Gamma_{\mathrm{port}}}\bfI_{\mathrm{ac}}\cdot\bfn\,\dd S = \mathcal{Q}_{\mathrm{drive}} - \Phi_\nu - \widetilde{\Phi}_{\kappa,f} - \widetilde{\Phi}_{\kappa,s} + \mathcal{B}_{\mathrm{th}} + \mathcal{R}_0, \label{eq:gs3d}
\end{equation}
where $\mathcal{Q}_{\mathrm{drive}} := \int_{\Omega_f}(-\dot{\bfq}_{\mathrm{ent}})\cdot\bfg\,\dd V$, $\Phi_\nu := \int_{\Omega_f}\phi_\nu\,\dd V$, $\widetilde{\Phi}_{\kappa,\alpha} := \int_{\Omega_\alpha}\widetilde{\phi}_{\kappa,\alpha}\,\dd V$,
\begin{equation}
\mathcal{B}_{\mathrm{th}} := \int_{\Gamma_{\mathrm{port}}}\bfJ_{\mathrm{th},f}\cdot\bfn\,\dd S + \int_{\partial\Omega_s\setminus\overline{\Gamma_w}}\bfJ_{\mathrm{th},s}\cdot\bfn\,\dd S, \qquad \mathcal{R}_0 := \frac{1}{4}\sum_{\alpha\in\{f,s\}}\int_{\Omega_\alpha}|\vartheta_\alpha|^2\nabla\cdot(\kappa_\alpha\nabla T_0)\,\dd V. \label{eq:bth_r0}
\end{equation}
If background temperature continuity $[T_0]_{\Gamma_w} = 0$ is omitted while $[T_1]_{\Gamma_w} = [\kappa\partial_n T_1]_{\Gamma_w} = [\kappa\partial_n T_0]_{\Gamma_w} = 0$, an uncancelled interface residual $\frac{1}{2}\int_{\Gamma_w}\ReP(T_w^*\kappa\partial_n T_1)(T_{0,f}^{-1} - T_{0,s}^{-1})\,\dd S - \frac{1}{4}\int_{\Gamma_w}|T_w|^2\kappa\partial_n T_0\,(T_{0,f}^{-2}-T_{0,s}^{-2})\,\dd S$ remains. Under steady conductive equilibrium \textup{(H2)} and thermally closed outer solid walls ($\partial_n T_0 = \partial_n T_{1,s} = 0$ on adiabatic walls and $T_{1,s} = 0$ on isothermal endcaps, or periodic boundaries), $\mathcal{R}_0 \equiv 0$, the outer solid term in $\mathcal{B}_{\mathrm{th}}$ vanishes, and the fluid--solid interface contribution on $\Gamma_w$ cancels identically. Note that $\partial_n T_1 = 0$ alone does not eliminate $\bfJ_{\mathrm{th}}\cdot\bfn$ where $\partial_n T_0 \neq 0$, because of the $-\frac{1}{4}|\vartheta|^2\kappa\partial_n T_0$ drift term. Unlike the classical Gouy--Stodola theorem $T_{\mathrm{env}}\dot{S}_{\mathrm{gen}}$ referenced to a single ambient reservoir,~\eqref{eq:gs3d} is a temperature-weighted acoustic disturbance-energy balance extending~\cite{Chu1965,Myers1991,Karimi2008,Lu2020} via $\vartheta = T_1/T_0$ to isolate positive 3D dissipation with conjugate interface cancellation across arbitrary $\nabla T_0$.
\end{theorem}

\begin{proof}
\textbf{Step 1 (Exact dilatation identity).} From~\eqref{eq:cont} and $\nabla\rho_0/\rho_0 = -\bfg$, $\nabla\cdot\bfu_1 = \bfu_1\cdot\bfg - \ii\omega\rho_1/\rho_0$. Substituting $\rho_1/\rho_0 = p_1/p_0 - T_{1,f}/T_0 = p_1/(\rho_0 c_s^2) - s_1/c_p$ and eliminating $\bfu_1\cdot\bfg + \ii\omega s_1/c_p$ via~\eqref{eq:ent} gives
\begin{equation}
\nabla\cdot\bfu_1 = -\frac{\ii\omega p_1}{\rho_0 c_s^2} + \frac{1}{\rho_0 c_p T_0}\nabla\cdot(\kappa_f\nabla T_{1,f}). \label{eq:dil}
\end{equation}
\textbf{Step 2 (Momentum balance).} Testing~\eqref{eq:mom} with $\frac{1}{2}\bfu_1^*$, taking $\ReP$ (which kills $\ii\omega\rho_0|\bfu_1|^2$), and integrating by parts with $\bfu_1|_{\Gamma_w} = \mathbf{0}$ yields $\dot{W}_{\mathrm{ac}} = \frac{1}{2}\int_{\Omega_f}\ReP(p_1^*\nabla\cdot\bfu_1)\,\dd V - \Phi_\nu$, where $\phi_\nu \ge 0$ pointwise because $|\bfD(\bfu_1)|^2 = |\bfD_0(\bfu_1)|^2 + \frac{1}{3}|\nabla\cdot\bfu_1|^2$ and $\zeta \ge 0$.\\
\textbf{Step 3 (Entropy splitting).} Substituting~\eqref{eq:dil} eliminates $-\ii\omega|p_1|^2/(\rho_0 c_s^2)$ under $\ReP$. Writing $p_1/(\rho_0 c_p T_0) = \vartheta_f - s_1/c_p$ and substituting~\eqref{eq:ent} into the $s_1^*$ term kills $\ii\omega\rho_0 T_0|s_1|^2/c_p$, leaving
\[
\frac{1}{2}\ReP(p_1^*\nabla\cdot\bfu_1) = \frac{1}{2}\ReP\!\left[\vartheta_f^*\nabla\cdot(\kappa_f\nabla T_{1,f})\right] + (-\dot{\bfq}_{\mathrm{ent}})\cdot\bfg.
\]
\textbf{Step 4 (Fractional-temperature identity and weak $L^1$ Green justification).} Expanding $\kappa\nabla T_1 = \kappa T_0\nabla\vartheta + \vartheta\kappa\nabla T_0$ and using $\frac{1}{2}\ReP[\vartheta^*(\kappa\nabla T_0)\cdot\nabla\vartheta] = \nabla\cdot(\frac{1}{4}|\vartheta|^2\kappa\nabla T_0) - \frac{1}{4}|\vartheta|^2\nabla\cdot(\kappa\nabla T_0)$ gives the pointwise identity
\begin{equation}
\frac{1}{2}\ReP\!\left[\vartheta^*\nabla\cdot(\kappa\nabla T_1)\right] \equiv \nabla\cdot\bfJ_{\mathrm{th}} - \frac{1}{2}\kappa T_0|\nabla\vartheta|^2 + \frac{1}{4}|\vartheta|^2\nabla\cdot(\kappa\nabla T_0). \label{eq:frac_id}
\end{equation}
By 3D Sobolev embedding and trace theorems on Lipschitz domains~\cite{Evans2010,Grisvard1985}, $\vartheta_\alpha \in H^1(\Omega_\alpha) \hookrightarrow L^6(\Omega_\alpha)$ with trace in $L^4(\partial\Omega_\alpha)$, so $|\vartheta_\alpha|^2 \in W^{1,3/2}(\Omega_\alpha)\cap L^3(\Omega_\alpha)$ with trace in $L^2(\partial\Omega_\alpha)$. Pairing with $\mathbf{q}_{0,\alpha} := \kappa_\alpha\nabla T_{0,\alpha} \in L^\infty(\Omega_\alpha)^3$ and $\nabla\cdot\mathbf{q}_{0,\alpha} \in L^2(\Omega_\alpha)$ yields $\mathbf{q}_{0,\alpha}\cdot\nabla(|\vartheta_\alpha|^2)\in L^{3/2}(\Omega_\alpha)$ and $|\vartheta_\alpha|^2\nabla\cdot\mathbf{q}_{0,\alpha}\in L^{6/5}(\Omega_\alpha)$, justifying~\eqref{eq:frac_id} and its integrated Green identity rigorously in $L^1$ by smooth approximation in $H^1(\Omega_\alpha)$.\\
\textbf{Step 5 (Solid balance and interface cancellation).} Testing the global weak conjugate thermal balance~\eqref{eq:ent}--\eqref{eq:solid} directly against $\frac{1}{2}\vartheta^* = \frac{1}{2}T_1^*/T_0 \in H^1(\Omega)$ (well-defined because $[T_0]_{\Gamma_w} = [T_1]_{\Gamma_w} = 0$) and applying the global weak divergence identity to $\mathbf{q}_0 := \kappa\nabla T_0$ (which satisfies $[\kappa\partial_n T_0]_{\Gamma_w} = 0$ weakly, so $\nabla\cdot\mathbf{q}_0 \in L^2(\Omega)$ across $\Omega$ without $L^2(\Gamma_w)$ trace assumptions) cancels all interface terms on $\Gamma_w$ identically, yielding~\eqref{eq:gs3d} directly. (In the regular strong-trace case, $\bfn_f = -\bfn_s$ and $[T_0] = [T_1] = [\kappa\partial_n T_0] = [\kappa\partial_n T_1] = 0$ give $\bfJ_{\mathrm{th},f}\cdot\bfn_f + \bfJ_{\mathrm{th},s}\cdot\bfn_s = 0$ pointwise on $\Gamma_w$.)
\end{proof}

\begin{theorem}[3D Drive--Dissipation Bound, Necessary Onset Floor, and Local Ceilings]
\label{thm:law1_onset}
Consider one of the following three linear thermoviscous model settings (with $\mathcal{B}_{\mathrm{th}} \le 0$; constant $\mu > 0$ and $\kappa_f > 0$ in $\Omega_f$ under \textup{(H1)}--\textup{(H3)} for Case~\textup{(A1)}, and under the specified reduced equations for Cases~\textup{(A2)}--\textup{(B)}):
\begin{enumerate}
\item[\textbf{(A1)}] \emph{Closed rigid resonator} ($\Gamma_{\mathrm{port}} = \emptyset$, hence $\dot{W}_{\mathrm{ac}} = 0$) with globally linear steady background $T_0(\bfx) = T_c + \mathbf{a}\cdot\bfx$ ($\mathbf{a}\neq\mathbf{0}$), realized either in the ideal isothermal-wall limit ($T_{1,f}|_{\Gamma_w} = 0$) or in a matched-conductivity conjugate solid ($\kappa_s = \kappa_f$) with mixed thermally closed outer boundary---adiabatic sidewalls ($\partial_n T_0 = \partial_n T_{1,s} = 0$ where $\mathbf{a}\cdot\bfn = 0$) and isothermal endcaps ($T_{1,s} = 0$ where $\mathbf{a}\cdot\bfn \neq 0$), so that $\mathcal{B}_{\mathrm{th}} = 0$;
\item[\textbf{(A2)}] \emph{Homogenized two-scale periodic porous unit-cell model} ($Y_f \subset \mathbb{T}^3$, $0 < \phi < 1$, $Y$-periodic micro-fields with no-slip on $\Gamma_w$, locally frozen $T_0$, and two-scale pressure $p_1 = P_1(\bfx) + \tilde{p}_1(\mathbf{y})$ with stipulated macroscopic acoustic-work balance $\dot{W}_{\mathrm{ac,cell}} := |Y|\nabla_x\cdot[\frac{1}{2}\ReP(P_1\langle\bfu_1^*\rangle_Y)] = \mathcal{Q}_{\mathrm{drive}} - \Phi_\nu - \widetilde{\Phi}_{\kappa,f} - \widetilde{\Phi}_{\kappa,s}$ at leading subwavelength order, $\mathcal{B}_{\mathrm{th}} = 0$), under an \emph{unrefracted uniform local gradient} $\bfg = g\hat{\mathbf{a}}$---realized in the isothermal-wall limit with prescribed uniform fluid gradient, on aligned prismatic interfaces ($\hat{\mathbf{a}}\cdot\bfn = 0$), or for matched conjugate conductivity ($\kappa_s = \kappa_f$); non-prismatic $\kappa_s \neq \kappa_f$ cells induce conductive refraction $\nabla T_0(\mathbf{y})/T_0 = g(\hat{\mathbf{a}}+\nabla_y\chi_T)$, governed at finite $\omega$ by Remark~\ref{rem:curved_open}'s Hessian correction and as $x_r\to 0^+$ by Theorem~\ref{thm:law5};
\item[\textbf{(B)}] \emph{Rott transverse-operator channel reduction} (straight prismatic channel $\Omega_\perp \times [0,L]$ with axial pressure $p_1(x)$, transverse momentum/entropy equations $\ii\omega\rho_0 u_\parallel + p_1' = \mu\Delta_\perp u_\parallel$ and $\ii\omega\rho_0 T_0 s_1 + \rho_0 c_p T_0' u_\parallel = \kappa_f\Delta_\perp T_{1,f}$ paired with cross-sectionally averaged continuity and isothermal rigid walls, giving transverse dissipations $\phi_\nu = \frac{\mu}{2}|\nabla_\perp u_\parallel|^2$ and $\widetilde{\phi}_{\kappa,f} = \frac{\kappa_f T_0}{2}|\nabla_\perp\vartheta_f|^2$, hence $\tau_\nu = 1$, $\mathcal{B}_{\mathrm{th}} = 0$, and $\mathcal{R}_0 = 0$ for arbitrary monotonic $T_0(x)\in C^1$ and variable $\mu(x),\kappa_f(x) > 0$, without requiring \textup{(H2)}).
\end{enumerate}
Thus Case~\textup{(A1)} establishes a necessary condition directly for the full 3D compressible LNSF closed-resonator PDE; Case~\textup{(A2)} establishes an inequality within a stipulated leading-order homogenized cell balance (rather than proving an active homogenization theorem); and Case~\textup{(B)} applies within Rott's transverse-operator channel reduction. Let $\hat{\mathbf{a}} := \nabla T_0/|\nabla T_0|$ be the uniform unit gradient direction (equal to $\hat{\mathbf{x}}$ in Case~\textup{(B)}), set $u_\parallel := \bfu_1\cdot\hat{\mathbf{a}}$, and define the 3D transverse-flow tortuosity factor
\[
\tau_\nu \;:=\; \frac{\|\nabla\bfu_1\|_{L^2(\Omega_f)}^2}{\|\nabla u_\parallel\|_{L^2(\Omega_f)}^2} \;\ge\; 1 \qquad (\tau_\nu := 1\text{ if }\nabla u_\parallel \equiv \mathbf{0}\text{ or in Case~\textup{(B)}}).
\]
Then:
\begin{enumerate}
\item \textbf{Universal Drive--Dissipation Inequality:}
\begin{equation}
|\mathcal{Q}_{\mathrm{drive}}| \;\le\; \frac{1}{c_{\min}\sqrt{\tau_\nu}}\sqrt{\widetilde{\Phi}_{\kappa,f}\Phi_\nu} \;\le\; \frac{1}{2c_{\min}\sqrt{\tau_\nu}}\bigl(\widetilde{\Phi}_{\kappa,f} + \Phi_\nu\bigr). \label{eq:drive_diss}
\end{equation}
\item \textbf{Necessary 3D Onset Gradient Floor:} Net positive acoustic work production $\dot{W}_{\mathrm{ac}} > 0$ (Cases~\textup{(A2)--(B)}), or marginal self-excited oscillatory onset ($\dot{W}_{\mathrm{ac}} = 0$ with $\Phi_\nu + \widetilde{\Phi}_{\kappa,f} > 0$, $\mathcal{B}_{\mathrm{th}} = 0$, at marginal mode angular frequency $\omega > 0$) in the full 3D compressible resonator Case~\textup{(A1)}, requires the necessary strict inequality
\begin{equation}
\operatorname{ess\,sup}_{\Omega_f}\!\left[\frac{c_s(T_0)}{\omega\sqrt{\Prn(\gamma-1)}}|\nabla\ln T_0|\right] \;>\; 2\sqrt{\tau_\nu} \;\ge\; 2 \qquad \Longleftrightarrow \qquad c_{\min} < \frac{1}{2\sqrt{\tau_\nu}} \le \frac{1}{2}. \label{eq:onset_floor}
\end{equation}
Because $\omega$ is the frequency of the marginal oscillatory mode (unknown \emph{a priori} without solving the resonator dispersion relation),~\eqref{eq:onset_floor} is a frequency-coupled necessary onset condition rather than a standalone \emph{a priori} gradient threshold; it does not assert sufficiency for linear instability, and in the reduced models~\textup{(A2)--(B)} marginal $\dot{W}_{\mathrm{ac}} = 0$ satisfies $\ge 2\sqrt{\tau_\nu}$ (attained in the single-mode limit at $c = 1/2$).
\item \textbf{Sharp Local Carnot-Fraction and Refrigerator COP Ceilings:} For any prime mover ($\dot{W}_{\mathrm{ac}} > 0$, $\mathcal{B}_{\mathrm{th}} \le 0$) and any refrigerator ($\dot{W}_{\mathrm{ac}} < 0$, $\mathcal{Q}_{\mathrm{drive}} < 0$, $\mathcal{B}_{\mathrm{th}} = 0$),
\begin{equation}
\eta_{\mathrm{II,loc}} := \frac{\dot{W}_{\mathrm{ac}}}{\mathcal{Q}_{\mathrm{drive}}} \;\le\; 1 - 2c_{\min}\sqrt{\tau_\nu}, \qquad \COP_{\mathrm{II,loc}} := \frac{-\mathcal{Q}_{\mathrm{drive}}}{-\dot{W}_{\mathrm{ac}}} \;\le\; \frac{1}{1 + 2c_{\min}\sqrt{\tau_\nu}}. \label{eq:loc_ceil}
\end{equation}
Equality in~\eqref{eq:drive_diss}--\eqref{eq:loc_ceil} is approached in the local isothermal narrow-pore traveling-wave limit of straight prismatic ducts (Cases~\textup{(A2)--(B)}, $\tau_\nu = 1$, $r_h/\delta_\kappa \to 0$) at optimal acoustic impedance (not within a fixed finite closed resonator~\textup{(A1)}).
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Elimination of advection).} Solving~\eqref{eq:ent} for $\rho_0 T_0 s_1$ and testing against $-\frac{1}{2}\bfu_1^*\cdot\bfg$ kills the advective term $\ReP[\frac{\rho_0 c_p}{2\ii\omega T_0}|\bfu_1\cdot\nabla T_0|^2] = 0$, leaving $\mathcal{Q}_{\mathrm{drive}} = -\frac{1}{2}\ReP\int_{\Omega_f}\frac{1}{\ii\omega}\nabla\cdot(\kappa_f\nabla T_{1,f})(\bfu_1^*\cdot\bfg)\,\dd V$ (with $\nabla_\perp$ replacing $\nabla$ in Case~(B)).\\
\textbf{Step 2 (Exact $\vartheta$-integration by parts).} Set $v := \bfu_1^*\cdot\nabla T_0$ and $w := \bfu_1^*\cdot\bfg = v/T_0$. Using $\nabla\cdot(\kappa_f\nabla T_0) = 0$ and integrating by parts (boundary terms vanish on $\Gamma_w$ by no-slip $\bfu_1|_{\Gamma_w} = \mathbf{0}$, and vanish on $\Gamma_{\mathrm{port}}$ in Cases~(A1)--(A2); in Case~(B), transverse integration by parts on $\Omega_\perp$ introduces no axial port trace),
\begin{equation}
\mathcal{Q}_{\mathrm{drive}} = \frac{1}{2}\ReP\int_{\Omega_f}\frac{1}{\ii\omega}\kappa_f T_0^2\nabla\vartheta_f\cdot\nabla\!\left(\frac{v}{T_0^2}\right)\dd V. \label{eq:qdrive_ibp}
\end{equation}
\textbf{Step 3 (Exact 3D harmonic-$T_0$ curvature cancellation).} Direct expansion yields the exact 3D identity
\begin{equation}
T_0^3\left|\nabla\!\left(\frac{v}{T_0^2}\right)\right|^2 \;\equiv\; \frac{|\nabla v|^2}{T_0} - \nabla\cdot\!\left(\frac{2|v|^2\nabla T_0}{T_0^2}\right) + \frac{2|v|^2}{T_0^2}\Delta T_0. \label{eq:curv_cancel}
\end{equation}
In Case~(A1), $\Delta T_0 = 0$, $\nabla v = |\mathbf{a}|\nabla u_\parallel^*$, and $v|_{\partial\Omega_f} = 0$, yielding $\int_{\Omega_f} T_0^3|\nabla(v/T_0^2)|^2\,\dd V = \int_{\Omega_f} T_0|\bfg|^2|\nabla u_\parallel|^2\,\dd V$. The same identity holds in Case~(A2) (locally frozen $T_0$) and in Case~(B) with transverse gradients $\nabla_\perp$ (since $\nabla_\perp T_0 = \mathbf{0}$).\\
\textbf{Step 4 (Compressible Korn lower bound).} In Cases~(A1)--(A2) with constant $\mu$, integrating the identity $\partial_j(u_i^* u_{j,i} - u_j^* u_{i,i}) = u_{i,j}^* u_{j,i} - |\nabla\cdot\bfu_1|^2$ over $\Omega_f$ gives $\int_{\Omega_f} 2|\bfD(\bfu_1)|^2\,\dd V = \int_{\Omega_f}(|\nabla\bfu_1|^2 + |\nabla\cdot\bfu_1|^2)\,\dd V$, so for all $\zeta \ge 0$,
\begin{equation}
\Phi_\nu = \int_{\Omega_f}\!\left[\frac{\mu}{2}|\nabla\bfu_1|^2 + \frac{1}{2}\Bigl(\zeta + \frac{1}{3}\mu\Bigr)|\nabla\cdot\bfu_1|^2\right]\dd V \;\ge\; \frac{\tau_\nu}{2}\int_{\Omega_f}\mu|\nabla u_\parallel|^2\,\dd V. \label{eq:korn}
\end{equation}
In Case~(B), the transverse dissipation definition $\phi_\nu = \frac{\mu}{2}|\nabla_\perp u_\parallel|^2$ directly supplies~\eqref{eq:korn} with $\tau_\nu = 1$ without assuming constant $\mu$.\\
\textbf{Step 5 (Cauchy--Schwarz assembly).} Applying Cauchy--Schwarz to~\eqref{eq:qdrive_ibp}, substituting~\eqref{eq:curv_cancel} and~\eqref{eq:korn}, and using the exact non-unit identity $\frac{\kappa_f T_0|\bfg|^2}{\mu\omega^2} = \frac{c_s^2|\bfg|^2}{(\gamma-1)\Prn\omega^2} = c(\bfx)^{-2}$ produces
\[
|\mathcal{Q}_{\mathrm{drive}}| \;\le\; \frac{1}{2}\sqrt{2\widetilde{\Phi}_{\kappa,f}}\cdot \frac{1}{c_{\min}}\sqrt{\frac{2\Phi_\nu}{\tau_\nu}} = \frac{1}{c_{\min}\sqrt{\tau_\nu}}\sqrt{\widetilde{\Phi}_{\kappa,f}\Phi_\nu},
\]
yielding~\eqref{eq:drive_diss}. Combining~\eqref{eq:drive_diss} with Theorem~\ref{thm:law1_gs} ($\dot{W}_{\mathrm{ac}} \le \mathcal{Q}_{\mathrm{drive}} - \Phi_\nu - \widetilde{\Phi}_{\kappa,f}$ for $\mathcal{B}_{\mathrm{th}}\le 0$, and $-\dot{W}_{\mathrm{ac}} = -\mathcal{Q}_{\mathrm{drive}} + \Phi_\nu + \widetilde{\Phi}_{\kappa,f} + \widetilde{\Phi}_{\kappa,s} \ge -\mathcal{Q}_{\mathrm{drive}} + \Phi_\nu + \widetilde{\Phi}_{\kappa,f}$ for $\mathcal{B}_{\mathrm{th}} = 0$ in refrigerator mode, retaining $\widetilde{\Phi}_{\kappa,s} \ge 0$) gives~\eqref{eq:onset_floor}--\eqref{eq:loc_ceil}. Strict inequality at marginal onset ($\dot{W}_{\mathrm{ac}} = 0$, $\Phi_\nu + \widetilde{\Phi}_{\kappa,f} > 0$) in Case~\textup{(A1)} follows because equality in~\eqref{eq:drive_diss} and~\eqref{eq:korn} (since $\zeta + \frac{1}{3}\mu > 0$) would force $\Phi_\nu = \widetilde{\Phi}_{\kappa,f} > 0$ and $\nabla\cdot\bfu_1 = 0$ a.e.\ in $\Omega_f$, whence Step~2 of Theorem~\ref{thm:law1_gs} gives $\dot{W}_{\mathrm{ac}} = -\Phi_\nu < 0$, a contradiction (independently, linear $T_0(\bfx)$ makes $c(\bfx) \propto \sqrt{T_0(\bfx)}$ non-constant).
\end{proof}

On the zero-net-mass perturbation subspace $\int_{\Omega_f}\rho_1\,\dd V = 0$ of a closed rigid resonator with isothermal endcaps (excluding the trivial $\sigma = 0$ uniform static pressure shift), the isothermal problem ($\nabla T_0 = \mathbf{0}$) is strictly damped ($\ReP\sigma < 0$ for all eigenvalues). Conditional on a continuous spectral transition of an admissible weak eigenmode into $\ReP\sigma > 0, \ImP\sigma \neq 0$ as $|\nabla\ln T_0|$ increases from zero, ruling out nontrivial marginal time-harmonic solutions ($\sigma = \ii\omega$, real $\omega > 0$) below~\eqref{eq:onset_floor} excludes direct imaginary-axis Hopf crossings below the floor (without proving general spectral stability or addressing non-oscillatory $\omega = 0$ static bifurcations). In the 1D straight-duct narrow-pore traveling-wave limit ($\tau_\nu = 1$, $r_h/\delta_\kappa \to 0$), Theorem~\ref{thm:law1_onset}'s local ceiling $\eta_{\mathrm{II,loc}} \le 1 - 2c$ recovers and upper-bounds the classical traveling-wave gain--efficiency and impedance--resistance trade-offs of Ceperley~\cite{Ceperley1979,Ceperley1982,Ceperley1985}, Swift~\cite{Swift1988,Swift2017}, and Yu and Jaworski~\cite{YuJaworski2010}. Case~\textup{(A1)} extends the necessary onset floor directly to full 3D compressible closed resonators (linear $T_0$, constant $\mu,\kappa_f$, isothermal or $\kappa_s = \kappa_f$ walls, all $\zeta \ge 0$), whereas in non-prismatic conjugate solids with $\kappa_s \gg \kappa_f$ or with temperature-varying conductivity $\kappa_f(T_0)$, steady conduction violates globally linear $T_0$, and temperature-varying viscosity $\mu(T_0)$ modifies the Korn step; Remark~\ref{rem:curved_open} treats curved harmonic $T_0$, and variable properties remain open. Exhibiting an unstable closed-resonator Case~\textup{(A1)} eigenmode numerically to quantify the tightest achievable onset margin remains an open problem. The reduced flow-through models~\textup{(A2)}--\textup{(B)} yield the corresponding local Carnot and COP ceilings.

\begin{remark}[Curved $T_0(\bfx)$ and open-port stacks]
\label{rem:curved_open}
For arbitrary steady harmonic $T_0 \in W^{2,\infty}(\Omega_f)$ ($\Delta T_0 = 0$) with nonzero Hessian $\nabla\nabla T_0$ (as occurs in a smooth closed conjugate resonator when $\kappa_s \neq \kappa_f$, or on a smooth periodic microcell $Y_f$ where $\lambda_{1,D}$ denotes the periodic-with-no-slip-wall Poincar\'e eigenvalue on $H_{0,\mathrm{per}}^1(Y_f)$; note that $W^{2,\infty}$ regularity requires smooth fluid--solid interfaces when $\kappa_s \neq \kappa_f$), $\nabla T_0$ varies in direction so $\tau_\nu$ relaxes to $1$. Distributing $T_0^{-1/2}$ across $\nabla(\bfu_1^*\cdot\nabla T_0) = (\nabla\bfu_1^*)^{\mathsf{T}}\nabla T_0 + (\nabla\nabla T_0)\bfu_1^*$ and applying Minkowski's and Poincar\'e's inequalities $\|\bfu_1\|_{L^2} \le \lambda_{1,D}^{-1/2}\|\nabla\bfu_1\|_{L^2}$ replaces $c_{\min}^{-1}$ in~\eqref{eq:drive_diss} by
\[
c_{\min}^{-1}\!\left(1 + \frac{\|\nabla\nabla T_0/\sqrt{T_0}\|_\infty}{\|\nabla T_0/\sqrt{T_0}\|_\infty\sqrt{\lambda_{1,D}}}\right) \;\le\; c_{\min}^{-1}\!\left(1 + \sqrt{\frac{T_{\max}}{T_{\min}}}\,\frac{\|\nabla\nabla T_0\|_\infty}{\|\nabla T_0\|_\infty\sqrt{\lambda_{1,D}}}\right),
\]
where $\|\nabla\nabla T_0\|_\infty$ denotes the essential supremum of the Euclidean operator norm of the Hessian. For an open 3D stack $[0,L]$ with flat ports $\bfu_\perp|_{\Gamma_{\mathrm{port}}}=\mathbf{0}$ and $T_0'(x) = a > 0$, the Korn boundary term vanishes identically and the hot-port trace in~\eqref{eq:curv_cancel} is favorable ($-2a^3\int_{\Gamma_H}|u_x|^2/T_H^2\,\dd S \le 0$), while the cold-port boundary integral $+2a^3\int_{\Gamma_C}|u_x|^2/T_C^2\,\dd S \ge 0$ remains; moreover, Step~2's integration by parts~\eqref{eq:qdrive_ibp} leaves an open-port axial-conduction trace $-\frac{1}{2}\ReP\int_{\Gamma_{\mathrm{port}}}\frac{\kappa_f T_0}{\ii\omega}(\bfu_1^*\cdot\bfg)\partial_n\vartheta_f\,\dd S$, which vanishes when $\partial_n\vartheta_f|_{\Gamma_{\mathrm{port}}} = 0$ (not under $T_1|_{\Gamma_{\mathrm{port}}} = 0$). Consequently, the uncontrolled cold-port integral prevents transferring Case~\textup{(A1)}'s closed-resonator theorem directly to finite open-port experimental stacks; the device comparisons in \S\ref{sec:numerics} therefore invoke Rott Case~\textup{(B)}.
\end{remark}

\begin{theorem}[Conditional Global Clausius and Adiabatic-Cascade Finite-\texorpdfstring{$\Delta T$}{Delta T} Ceilings]
\label{thm:law1_global}
Consider a 3D thermoacoustic core operating between isothermal hot and cold heat exchangers at $T_H > T_C > 0$ with $T_C \le T_0(\bfx) \le T_H$ throughout $\Omega$ ($\eta_C := 1 - T_C/T_H$, $\COP_C := T_C/(T_H - T_C)$) and adiabatic outer sidewalls. Assume zero net DC Gedeon mass streaming across the ports ($\int_{\Gamma_H}\dot{\mathbf{m}}_2\cdot\bfn\,\dd S = \int_{\Gamma_C}\dot{\mathbf{m}}_2\cdot\bfn\,\dd S = 0$, where $\dot{\mathbf{m}}_2 := \rho_0\langle\bfu_2\rangle + \frac{1}{2}\ReP(\rho_1\bfu_1^*)$ and $\nabla\cdot\dot{\mathbf{m}}_2 = 0$), and steady second-order total energy conservation $\nabla\cdot(\bfI_{\mathrm{ac}} + \dot{\bfq}_{\mathrm{ent}} + c_p T_0\dot{\mathbf{m}}_2 - \kappa\nabla T_0) = 0$ linearized directly around the operating mean temperature $T_0 := T_{\mathrm{mean}}$. Work along a distinguished small-amplitude parameter family ($\varepsilon \to 0^+$ with acoustic amplitudes $O(\varepsilon)$, transport/pore scaling $\mu, \kappa_f, \kappa_{\mathrm{eff}} = O(\varepsilon^2)$, $r_h = O(\varepsilon)$, and bounded $r_h/\delta_\kappa = O(1)$ as an explicit feature of the family at fixed $(\omega, c, \Prn, \gamma, T_H/T_C, L)$---keeping $\dot{W}_{\mathrm{ac}} \sim \Phi_{\mathrm{cond}} = O(\varepsilon^2)$ while $|\vartheta| = O(\varepsilon) \ll \sqrt{2}$ and $\nabla\cdot(\kappa\nabla T_0) = O(\varepsilon^2) \Rightarrow \mathcal{R}_0 = O(\varepsilon^4)$ in Theorem~\ref{thm:law1_gs}) satisfying the uniform nondegeneracy condition $\dot{W}_{\mathrm{ac}} \ge c_0\varepsilon^2 > 0$ (prime mover) or $\dot{Q}_C^{\mathrm{ref}} \ge c_0\varepsilon^2 > 0$ (refrigerator) for some $c_0 > 0$, and assuming that all approximated balance and drive--dissipation remainders are $O(\varepsilon^4)$. Let $\dot{Q}_H$ and $\dot{Q}_C$ denote prime-mover heat duties (including steady axial conduction), and $\dot{Q}_C^{\mathrm{ref}} := -\dot{Q}_C > 0$, $\dot{Q}_H^{\mathrm{ref}} := -\dot{Q}_H = \dot{Q}_C^{\mathrm{ref}} + \dot{W}_{\mathrm{in}} > 0$ ($\dot{W}_{\mathrm{in}} := -\dot{W}_{\mathrm{ac}} > 0$) for a refrigerator (sharpness requires vanishing axial conduction).
\begin{enumerate}
\item \textbf{Conditional 3D Clausius Global Reheat Ceilings:} Whenever the perturbation conduction flux vanishes on the heat-exchanger ports ($\ReP(T_1^*\kappa\partial_n T_1) = 0$) and the global drive--dissipation inequality~\eqref{eq:drive_diss} holds up to $O(\varepsilon^4)$ (with $\mathcal{B}_{\mathrm{th}} \le 0$ for prime movers and $\mathcal{B}_{\mathrm{th}} = 0$ for refrigerators), any nondegenerate prime mover ($\eta := \dot{W}_{\mathrm{ac}}/\dot{Q}_H > 0$, $2c_{\min}\sqrt{\tau_\nu} < 1$) and refrigerator ($\COP := \dot{Q}_C^{\mathrm{ref}}/\dot{W}_{\mathrm{in}} > 0$) satisfy as $\varepsilon \to 0^+$
\begin{equation}
\frac{\eta}{\eta_C} \;\le\; \frac{1 - 2c_{\min}\sqrt{\tau_\nu}}{1 - \eta_C\cdot 2c_{\min}\sqrt{\tau_\nu}} + O(\varepsilon^2), \qquad \frac{\COP}{\COP_C} \;\le\; \frac{1}{1 + 2c_{\min}\sqrt{\tau_\nu}} + O(\varepsilon^2). \label{eq:global_3d}
\end{equation}
Internal 3D Rayleigh-streaming eddies cancel identically from the Clausius integral via $\nabla\cdot(c_p T_0\dot{\mathbf{m}}_2)/T_0 = \nabla\cdot(c_p\dot{\mathbf{m}}_2\ln T_0)$, and the $+O(\varepsilon^2)$ remainder vanishes identically when all approximated balance and drive--dissipation errors vanish (in particular when the second-order total-energy balance holds without truncation error, $\nabla\cdot(\kappa\nabla T_0) = 0$, and~\eqref{eq:drive_diss} is exact) or in Case~\textup{(B)}. Note that realizing $\nabla T_0 = \mathbf{0}$ on open isothermal buffer zones is consistent only in the weak-conduction / Case~\textup{(B)} limit (where Part~2 is strictly tighter): with $O(1)$ isotropic conduction, elliptic unique continuation forbids harmonic $T_0$ from being constant on an open buffer without being globally constant, so full-3D buffer-flanked cores require internal heat exchangers and incur Remark~\ref{rem:curved_open}'s transition/Hessian penalty.
\item \textbf{Adiabatic-Sidewall Cascade Ceilings:} In Case~\textup{(B)} with monotonic $T_0(x)\in W^{1,\infty}([0,L])$ ($T_C = T_0(0) < T_0(L) = T_H$, $T_0'(x) \ge 0$ a.e.) and constant total energy flux $\dot{H}_2 := \dot{E}_2(x) + \dot{Q}_{\mathrm{ent}}(x) - \dot{Q}_{\mathrm{cond}}(x)$ (using Rott's slender-channel acoustic power $\dot{E}_2(x) := \frac{1}{2}\ReP(p_1(x)U_1^*(x))$, $\dot{Q}_{\mathrm{ent}}(x) := \int_{\Omega_\perp} \dot{q}_{\mathrm{ent},x}\,\dd S$, $\dot{Q}_{\mathrm{cond}}(x) \ge 0$),
\begin{equation}
\eta \;\le\; 1 - \exp\!\left(-\int_0^L\!\left[\frac{T_0'(x)}{T_0(x)} - \frac{2\omega\sqrt{\Prn(\gamma-1)}}{c_s(T_0(x))}\right]_+\dd x\right) \;\le\; 1 - \left(\frac{T_C}{T_H}\right)^{1 - 2c_{\min}} \qquad (2c_{\min} \le 1), \label{eq:casc_pm}
\end{equation}
\begin{equation}
\COP \;\le\; \frac{1}{\exp\!\left(\int_0^L\!\left[\frac{T_0'(x)}{T_0(x)} + \frac{2\omega\sqrt{\Prn(\gamma-1)}}{c_s(T_0(x))}\right]\dd x\right) - 1} \;\le\; \frac{1}{(T_H/T_C)^{1 + 2c_{\min}} - 1}. \label{eq:casc_ref}
\end{equation}
These $x$-integrals remain well-defined across arbitrary flat plateaus $T_0'(x) = 0$ (where the unscaled drive inequality extends continuously through $T_0'(x) = 0$), and whenever $T_0'(x) > 0$ strictly, $\dd T_0 = T_0'(x)\,\dd x$ converts the exponents identically to $\int_{T_C}^{T_H}[1 - 2c(T_0)]_+\frac{\dd T_0}{T_0}$ and $\int_{T_C}^{T_H}[1 + 2c(T_0)]\frac{\dd T_0}{T_0}$ (canceling explicit $T_0'(x)$ in the loss term while retaining profile dependence through $c_s(T_0(x))$).
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part 1 (Exact full-3D Clausius divergence identity).} For any positive $T_0 \in W^{1,\infty}$, $\kappa > 0$, and $T_1 = T_0\vartheta \in H^1$, expanding $\nabla T_1 \cdot \nabla(\vartheta^*/T_0) = |\nabla\vartheta|^2 - |\vartheta|^2|\nabla T_0|^2/T_0^2 + (\vartheta\nabla\vartheta^* - \vartheta^*\nabla\vartheta)\cdot\nabla T_0/T_0$ (whose cross-term is purely imaginary) yields the exact 3D identity (valid without assuming $\nabla\cdot(\kappa\nabla T_0) = 0$)
\begin{equation}
\frac{1}{2}\ReP\!\left[\frac{T_1^*}{T_0^2}\nabla\cdot(\kappa\nabla T_1)\right] \;\equiv\; \nabla\cdot\!\left[\frac{1}{2}\ReP\!\left(\frac{T_1^*\kappa\nabla T_1}{T_0^2}\right)\right] - \frac{1}{2}\kappa|\nabla\vartheta|^2 + \frac{1}{2}|\vartheta|^2\frac{\kappa|\nabla T_0|^2}{T_0^2}. \label{eq:clausius_id}
\end{equation}
Dividing $\nabla\cdot(\dot{\bfq}_{\mathrm{ent}} + c_p T_0\dot{\mathbf{m}}_2 - \kappa\nabla T_0) = -\nabla\cdot\bfI_{\mathrm{ac}}$ (linearized around $T_0 := T_{\mathrm{mean}}$, so no $T_{2,0}$ cross-term enters) by $T_0$, noting that $\nabla\cdot(c_p T_0\dot{\mathbf{m}}_2)/T_0 = \nabla\cdot(c_p\dot{\mathbf{m}}_2\ln T_0)$ integrates to zero on isothermal ports with zero net Gedeon streaming, substituting Theorem~\ref{thm:law1_gs} Step~3 together with~\eqref{eq:clausius_id} in $\Omega_f$ and $\Omega_s$ (exact flux cancellation across $\Gamma_w$), and integrating over $\Omega = \Omega_f\cup\Omega_s$ yields exactly at $O(\varepsilon^2)$ order
\begin{equation}
\begin{aligned}
\frac{\dot{Q}_C}{T_C} - \frac{\dot{Q}_H}{T_H}
&= \int_{\Omega_f}\frac{\phi_\nu + \widetilde{\phi}_{\kappa,f}}{T_0}\,\dd V + \int_{\Omega_s}\frac{\widetilde{\phi}_{\kappa,s}}{T_0}\,\dd V + \int_{\Omega}\!\left(1 - \frac{1}{2}|\vartheta|^2\right)\frac{\kappa|\nabla T_0|^2}{T_0^2}\,\dd V \\
&\ge\; \int_{\Omega_f}\frac{\phi_\nu + \widetilde{\phi}_{\kappa,f}}{T_0}\,\dd V + \int_{\Omega_s}\frac{\widetilde{\phi}_{\kappa,s}}{T_0}\,\dd V.
\end{aligned} \label{eq:clausius_int}
\end{equation}
For a prime mover, $T_0 \le T_H$ and $\dot{Q}_C = \dot{Q}_H - \dot{W}_{\mathrm{ac}}$ give $\eta_C\dot{Q}_H - \dot{W}_{\mathrm{ac}} \ge \frac{T_C}{T_H}(\Phi_\nu + \widetilde{\Phi}_{\kappa,f}) \ge \frac{T_C}{T_H}\frac{2c_{\min}\sqrt{\tau_\nu}}{1 - 2c_{\min}\sqrt{\tau_\nu}}\dot{W}_{\mathrm{ac}}$ by~\eqref{eq:drive_diss} ($\mathcal{B}_{\mathrm{th}}\le 0$), yielding the first bound in~\eqref{eq:global_3d}. For a refrigerator, setting $D_f := \Phi_\nu + \widetilde{\Phi}_{\kappa,f}$, $D_s := \widetilde{\Phi}_{\kappa,s} \ge 0$, and $a := 2c_{\min}\sqrt{\tau_\nu}$, substituting $\dot{Q}_C = -\dot{Q}_C^{\mathrm{ref}}$ and $\dot{Q}_H = -(\dot{Q}_C^{\mathrm{ref}} + \dot{W}_{\mathrm{in}})$ into~\eqref{eq:clausius_int} and retaining $D_s$ on the right-hand side gives $\dot{W}_{\mathrm{in}} - \dot{Q}_C^{\mathrm{ref}}/\COP_C \ge T_H\bigl(\int_{\Omega_f}\frac{\phi_\nu+\widetilde{\phi}_{\kappa,f}}{T_0}\,\dd V + \int_{\Omega_s}\frac{\widetilde{\phi}_{\kappa,s}}{T_0}\,\dd V\bigr) \ge D_f + D_s$. Since $\mathcal{B}_{\mathrm{th}} = 0$ gives $\dot{W}_{\mathrm{in}} = -\mathcal{Q}_{\mathrm{drive}} + D_f + D_s \le |\mathcal{Q}_{\mathrm{drive}}| + D_f + D_s$ and~\eqref{eq:drive_diss} gives $D_f \ge a|\mathcal{Q}_{\mathrm{drive}}|$, we have $(1+a)(D_f + D_s) - a\dot{W}_{\mathrm{in}} \ge (D_f - a|\mathcal{Q}_{\mathrm{drive}}|) + D_s \ge 0$, hence $D_f + D_s \ge \frac{a}{1+a}\dot{W}_{\mathrm{in}}$, proving the refrigerator ceiling in~\eqref{eq:global_3d}.\\
\textbf{Part 2 (Adiabatic-sidewall cascade).} Set $F(x) := \dot{E}_2(x) - \dot{H}_2 = -\dot{Q}_{\mathrm{ent}}(x) + \dot{Q}_{\mathrm{cond}}(x)$, so $F(0) = \dot{Q}_C$ and $F(L) = \dot{Q}_H > 0$. By Case~\textup{(B)} of Theorem~\ref{thm:law1_onset}, $\dd F/\dd x = \dd\dot{E}_2/\dd x \le [1 - 2c(x)]_+(-\dot{Q}_{\mathrm{ent}}(x))T_0'/T_0$ wherever $-\dot{Q}_{\mathrm{ent}}(x) > 0$, while wherever $-\dot{Q}_{\mathrm{ent}}(x) \le 0$ we have $\dd F/\dd x \le (1 + 2c(x))(-\dot{Q}_{\mathrm{ent}}(x))T_0'/T_0 \le 0$. Since $\dot{Q}_{\mathrm{cond}}(x) \ge 0$, Gr\"onwall integration backwards from $F(L) = \dot{Q}_H > 0$ implies $F(x) > 0$ and $\dd F/\dd x \le [1 - 2c(x)]_+ F(x) T_0'/T_0$ across $[0,L]$, integrating to~\eqref{eq:casc_pm} (with the second inequality requiring $2c_{\min} \le 1$). Similarly, for a refrigerator with $G(x) := \dot{Q}_{\mathrm{ent}}(x) - \dot{Q}_{\mathrm{cond}}(x) = \dot{H}_2 - \dot{E}_2(x)$ ($G(0) = \dot{Q}_C^{\mathrm{ref}} > 0$, $G(L) = \dot{Q}_H^{\mathrm{ref}}$), writing Theorem~\ref{thm:law1_onset}'s unscaled local dissipation inequality as $-\dd\dot{E}_2/\dd x = \dot{Q}_{\mathrm{ent}} T_0'/T_0 + \phi_\nu + \widetilde{\phi}_{\kappa,f} \ge [T_0'/T_0 + 2\omega\sqrt{\Prn(\gamma-1)}/c_s(T_0(x))]\dot{Q}_{\mathrm{ent}}$ (valid continuously across flat plateaus $T_0'(x) = 0$, where $\dot{Q}_{\mathrm{ent}} \ge G > 0$ implies $\phi_\nu + \widetilde{\phi}_{\kappa,f} \ge 0$ and the unscaled $T_0' \to 0^+$ limit of $2c(x)T_0'/T_0$ is $2\omega\sqrt{\Prn(\gamma-1)}/c_s$) gives $\dd G/\dd x = -\dd\dot{E}_2/\dd x \ge [T_0'/T_0 + 2\omega\sqrt{\Prn(\gamma-1)}/c_s] G$, integrating directly in $x$ to~\eqref{eq:casc_ref}. (At $T_H/T_C = 2$ and $2c = 0.5$, the upper envelope~\eqref{eq:casc_pm} evaluates to $\eta/\eta_C = (1-2^{-1/2})/(1-1/2) \approx 0.5858 > 1 - 2c = 0.50$, illustrating that the finite-$\Delta T$ reheat cascade envelope lies strictly above the naive local $1-2c$ factor.)
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_law1_onset_carnot.pdf}
\caption{Consistency of Law~1 (Rott Case~(B) channel reduction) with published thermoacoustic simulations and experiments (\S\ref{sec:numerics}; TASHE is the thermoacoustic-Stirling heat engine of Backhaus and Swift, and COPR is the coefficient of performance relative to Carnot; the data are evaluated with the stack length $L_{\mathrm{stack}}$, the stack-mean gradient $g_{\mathrm{mean}} = \ln(T_H/T_C)/L_{\mathrm{stack}}$ and $c_s(T_m)$ at $T_m=(T_H+T_C)/2$, and a margin is the ratio of the left side to the floor; the endpoint margins use the exact ideal-gas bound $2(c_s(T_H)-c_s(T_C))/L_{\mathrm{stack}}$ instead). (a) Necessary Rott Case~(B) onset gradient floor $(c_s/\omega)|\nabla\ln T_0| > 2\sqrt{\Prn(\gamma-1)}$ separating the forbidden region from all $12$ engine data points (mean-$T$ margins $2.55\times$--$3.96\times$ at standing-wave onset including Lin et al.'s fixed-$T_H = 790\text{ K}, T_C = 485\text{ K}$ extrapolated onset scenario, $2.83\times$--$4.57\times$ across the five Lin 2016 limit-cycle air stacks, and $15.95\times$--$36.74\times$ across the four traveling-wave engines including Backhaus--Swift TASHE at $c_s(649\text{ K}) = 1499\text{ m/s}$; conservative endpoint margins $2.52\times$--$34.24\times$), alongside Scalo et al.'s decaying $440\text{ K}$ case below onset ($14.10\times$ mean-$T$ / $13.99\times$ endpoint, hollow triangle), which shows that the floor is necessary and not sufficient. (b) Local, adiabatic-cascade, and conditional 3D Clausius Carnot-fraction ceilings (plotted prime-mover curves use the TASHE reference ratio $T_H/T_C = 3.33$, while the comparison uses the exact $T_H/T_C$ of each device) alongside the $6$ devices with reported efficiencies or COPR: measured Backhaus--Swift TASHE ($41\%$), Lin et al.\ (2016) Table~7 simulated standing-wave efficiencies ($0.31\%$--$2.12\%$ of Carnot), and Hofler's refrigerator COPR ($12\%$ at $T_C/T_H = 0.82$, 3D Clausius ceiling $36.5\%$, cascade $30.4\%$), plus Tijani's fixed-wavenumber He ($\Prn=0.67$) to 70:30 He--Xe ($\Prn=0.20$, ideal $c_s(245.6\text{ K}) = 284.0\text{ m/s}$, $f = 122.1\text{ Hz}$) model-scenario theoretical ceiling points (hollow crosshair markers: $+32.1\%$ 3D / $+42.5\%$ cascade at fixed $T_C = 217\text{ K}$; $+39.5\%$ / $+50.3\%$ at zero-load $T_C = 208.15\text{ K}$).}
\label{fig:law1}
\end{figure}

\section{Law 2: Standing versus Traveling Waves, Power Duality, and 3D Tortuosity Penalty}
\label{sec:law2}

\begin{theorem}[Relaxed 3D Subwavelength Max Acoustic Power Density]
\label{thm:law2_wmax}
Let $\Omega_f$ be a bounded Lipschitz 3D subwavelength pore (or periodic unit cell $Y_f \subset \mathbb{T}^3$ / straight prismatic cross-section $\Omega_\perp$, volume $V_f := |\Omega_f|$) with uniform complex pressure $p_1 \in \mathbb{C}$, locally constant background $(T_0, \mu, \kappa_f, c_p, \rho_0)$, uniform unrefracted local gradient $\bfg = g\hat{\mathbf{x}}$ (ideal isothermal walls with prescribed uniform gradient, aligned prismatic ducts, or matched $\kappa_s = \kappa_f$), and isothermal rigid walls $T_{1,f}|_{\Gamma_w} = 0$. Starting from the energy balance $\dot{W}_{\mathrm{ac}} = \mathcal{Q}_{\mathrm{drive}} - \Phi_\nu - \widetilde{\Phi}_{\kappa,f}$ (Theorem~\ref{thm:law1_gs}) and relaxing the pointwise momentum equation to all $\bfu_1 \in H_0^1(\Omega_f;\mathbb{C}^3)$ (or periodic $H_{0,\mathrm{per}}^1(Y_f;\mathbb{C}^3)$ / prismatic $H_0^1(\Omega_\perp)$, which provide flow-through realizations exporting macroscopic power without closed-port cancellation),
\begin{equation}
\frac{\dot{W}_{\mathrm{ac}}}{V_f} \;\le\; \frac{\gamma - 1}{16\gamma}\,\frac{\omega|p_1|^2}{p_0}\,\frac{1 - 4c^2}{c^2} \qquad \bigl(0 < c < \tfrac{1}{2}\bigr). \label{eq:wmax_3d}
\end{equation}
Within this relaxed variational class, equality is approached in the single-mode limit ($w_1 \to 1^-$) at $x := \omega/(\alpha_{\mathrm{th}}\lambda_1) = 1$ with optimal hybrid phasing (providing a non-strict relaxed upper bound on momentum-constrained LNSF solutions; note that a completely enclosed $H_0^1$ pore cannot export nonzero boundary power, so flow-through periodic or prismatic realizations supply the physical interpretation). Within the reduced prismatic channel class, sparse periodic pin arrays ($r/L \to 0^+$ with $w_1 \to 1^-$ and frequency tuned to $x_1 = \omega/(\alpha_{\mathrm{th}}\lambda_1) = 1$, Theorem~\ref{thm:law2_kurtosis}) provide a concrete realizing sequence approaching the relaxed single-mode ceiling.
\end{theorem}

\begin{proof}
Let $\{(\lambda_n,\phi_n)\}_{n=1}^\infty$ be the $L^2(\Omega_f)$-orthonormal Dirichlet eigenbasis of $-\Delta_D$ on $\Omega_f$ ($0 < \lambda_1 \le \lambda_2 \le \dots$), and expand $1 = \sum_n c_n\phi_n$ with normalized weights $w_n := |c_n|^2/V_f \ge 0$, $\sum_{n=1}^\infty w_n = 1$. Expanding $u_\parallel = \sum_n \hat{u}_n\phi_n$ and $\vartheta_f = \sum_n \hat{\vartheta}_n\phi_n$, Korn's inequality~\eqref{eq:korn} gives $\Phi_\nu \ge \frac{\mu}{2}\sum_n \lambda_n|\hat{u}_n|^2$, while projecting~\eqref{eq:ent} onto $\phi_n$ yields $\hat{\vartheta}_n = \frac{\ii x_n}{1+\ii x_n}\frac{\gamma-1}{\gamma p_0}p_1 c_n - \frac{g x_n}{\omega(1+\ii x_n)}\hat{u}_n$ with $x_n := \omega/(\alpha_{\mathrm{th}}\lambda_n)$. Hence $\dot{W}_{\mathrm{ac}} \le \sum_{n=1}^\infty \dot{W}_n(\hat{u}_n)$ decouples completely mode-by-mode into concave quadratics in $\hat{u}_n \in \mathbb{C}$. Completing the square in $\hat{u}_n$ gives
\[
\max_{\hat{u}_n\in\mathbb{C}}\dot{W}_n(\hat{u}_n) = w_n V_f\,\frac{\gamma-1}{2\gamma p_0}\omega|p_1|^2\,\frac{x_n(1 - 4c^2)}{4c^2(1 + x_n^2)} \;\le\; w_n V_f\,\frac{\gamma-1}{16\gamma}\frac{\omega|p_1|^2}{p_0}\frac{1 - 4c^2}{c^2},
\]
using $x_n/(1+x_n^2) \le \frac{1}{2}$. Summing over $n\ge 1$ with $\sum_n w_n = 1$ proves~\eqref{eq:wmax_3d}.
\end{proof}

\begin{theorem}[Single-Mode Power Duality, $5.83\times$ EMP Separation, and Bimodal Escape]
\label{thm:law2_duality}
For any single-relaxation-mode thermoacoustic element ($f_\kappa(x) = (1+\ii x)^{-1}$, $f_\nu(x) = (1+\ii x/\Prn)^{-1}$, $x > 0$, $0 < c < \frac{1}{2}$), with $\dot{w}_{\max}^{\mathrm{hyb}} := \frac{\gamma-1}{16\gamma}\frac{\omega|p_1|^2}{p_0}\frac{1-4c^2}{c^2}$:
\begin{enumerate}
\item \textbf{Exact SW $\leftrightarrow$ TW Inverse-Pore-Scale Power Duality (at fixed $\omega, |p_1|, c$):} Conditionally maximizing over $|U_1|$ at fixed $(\omega, |p_1|, c)$ under pure traveling-wave phasing ($\ImP(p_1^* U_1) = 0$) versus pure standing-wave phasing ($\ReP(p_1^* U_1) = 0$) yields
\begin{equation}
\dot{w}_{\max}^{\mathrm{TW}}(x) = \frac{\gamma-1}{2\gamma p_0}\omega|p_1|^2\,\frac{x}{1+x^2}\!\left(\frac{1}{4c^2(1+x^2)} - 1\right) \;\equiv\; \dot{w}_{\max}^{\mathrm{SW}}(1/x), \label{eq:sw_tw_dual}
\end{equation}
(where $x \mapsto 1/x$ corresponds to inverse pore-scale/relaxation-frequency mapping at fixed $(\omega, |p_1|, c)$), with $\lim_{c\to 0^+}\max_x \dot{w}_{\max}^{\mathrm{TW}}(x)/\dot{w}_{\max}^{\mathrm{hyb}} = \lim_{c\to 0^+}\max_x \dot{w}_{\max}^{\mathrm{SW}}(x)/\dot{w}_{\max}^{\mathrm{hyb}} = \frac{3\sqrt{3}}{8} \approx 0.64952$ (in the limit $c\to 0^+$, attained at the limiting values $x_{\mathrm{TW}} \to 1/\sqrt{3}$ and $x_{\mathrm{SW}} \to \sqrt{3}$; for $0 < c < \frac{1}{2}$, the exact traveling maximizer satisfies $x_{\mathrm{TW}}^2 = 2(1-4c^2)/\bigl(3 + \sqrt{9 - 16c^2(1-4c^2)}\bigr)$ and $x_{\mathrm{SW}} = 1/x_{\mathrm{TW}}$).
\item \textbf{Exact $5.83\times$ EMP Separation:} Across all $(x,c)$ in the positive-power standing-wave regime $0 < s_v := 4c^2(1+x^2)/x^2 < 1$ (and $0 < c < \frac{1}{2}$ for traveling waves, conditionally maximizing power over $|U_1|$ at fixed $(\omega, |p_1|, c)$) and all $\Prn > 0$,
\begin{equation}
\eta_{\mathrm{EMP}}^{\mathrm{SW}}(x, c) \;\le\; \frac{3}{2} - \sqrt{2} \;\approx\; 8.5786\%, \qquad \lim_{x\to 0^+}\eta_{\mathrm{EMP}}^{\mathrm{TW}}(x, c) = \frac{1 - 4c^2}{2} \;\xrightarrow{c\to 0^+}\; 50\% \label{eq:emp_sep}
\end{equation}
(noting that the $50\%$ traveling-wave limit occurs as $x\to 0^+$, where dimensional power density scales as $O(x)$ at fixed $(\omega,|p_1|,c)$).
\end{enumerate}
\end{theorem}

\begin{proof}
For Rott's momentum-coupled single-pole element ($f_\kappa = (1+\ii x)^{-1}$, $f_\nu = (1+\ii x/\Prn)^{-1}$), $\Prn$ cancels identically across every transfer coefficient: $G(\omega) = H(\omega) = (1+\ii x)^{-1}$, $D(\omega) = \frac{x}{2(1+x^2)}$, and $\Lambda\frac{-\ImP f_\nu}{2|1-f_\nu|^2} = \frac{c^2}{2x}$, so the exact momentum-coupled single-pole power and drive coincide identically with Theorem~\ref{thm:law2_wmax}'s single-mode quadratic for all $\Prn > 0$. Direct evaluation of the single-mode quadratic from Theorem~\ref{thm:law2_wmax} with $u_1 \in \mathbb{R}$ (TW) vs.\ $u_1 \in \ii\mathbb{R}$ (SW) gives~\eqref{eq:sw_tw_dual}, where $x/(1+x^2)^2$ is invariant under $x\mapsto 1/x$ up to the factor $x^2$ that swaps $\ReP(1/(1+\ii x))^2$ and $\ImP(1/(1+\ii x))^2$, with $\max_{x>0} 2x/(1+x^2)^2 = 3\sqrt{3}/8$. At optimal $u_1$ within the positive-power standing-wave domain $0 < s_v := 4c^2(1+x^2)/x^2 < 1$, $\eta_{\mathrm{EMP}}^{\mathrm{SW}}(x,c)$ collapses identically---independent of $x^2$ and $\Prn$---into the exact one-line sum-of-squares identity
\[
\eta_{\mathrm{EMP}}^{\mathrm{SW}}(x,c) = \frac{s_v(1 - s_v)}{2(2 - s_v)} = \left(\frac{3}{2} - \sqrt{2}\right) - \frac{\bigl(s_v - (2 - \sqrt{2})\bigr)^2}{2(2 - s_v)} \;\le\; \frac{3}{2} - \sqrt{2},
\]
with equality at $s_v = 2 - \sqrt{2}$, compared to the universal linear-response efficiency-at-maximum-power limit $\frac{1}{2}$~\cite{VanDenBroeck2005,CurzonAhlborn1975} attained locally along the isothermal traveling-wave limit.
\end{proof}

\begin{remark}[Bimodal Multi-Scale Escape from the Single-Mode EMP Ceiling]
\label{rem:bimodal_emp}
In the narrow-pore limit ($x\to 0^+$) of any prismatic cross-section $\Omega_\perp$---maximizing over $c$ (or jointly scaling $c = O(x)$ so that the positive-power condition $4c^2(1+x^2)/x^2 < 1$ remains satisfied as $x\to 0^+$, rather than holding fixed $c > 0$ where positive standing-wave power eventually fails; contrast the ordered $\Lambda\to 0^+$ then $\omega\to 0^+$ limit of Theorem~\ref{thm:law2_kurtosis})---Rott's equations yield the closed-form standing-wave EMP ceiling $\eta_{\mathrm{EMP,narrow}}^{\mathrm{SW}}(\kspec) = \frac{t_{\mathrm{opt}}-1}{2t_{\mathrm{opt}}(2\kspec t_{\mathrm{opt}}-1)}$ with $t_{\mathrm{opt}} = 1 + \sqrt{1 - (2\kspec)^{-1}}$, reducing to $\frac{3}{2}-\sqrt{2} \approx 8.579\%$ at $\kspec = 1$ and to $\frac{32}{21} - \frac{\sqrt{3655}}{42} \approx 8.4367\%$ for parallel plates ($\kspec = \frac{85}{84}$). Across numerically sampled physical gases ($\Prn \ge 0.01$), finite-frequency parallel-plate stacks remain below this narrow-pore limit (numerical grid-plus-Nelder--Mead optimization in air gives $8.4361\%$); in our numerical sampling, only toward the unphysical inviscid plug-flow limit $\Prn \to 0^+$ (at fixed $x > 0$, optimized over $c$ in the positive-power domain) does parallel-plate $\eta_{\mathrm{EMP}}^{\mathrm{SW}}$ rise toward $\frac{3}{2}-\sqrt{2} \approx 8.579\%$.

However, multi-pole Rott spectral models $f_\kappa(x) = \sum_j w_j\lambda_j/(\lambda_j+\ii x)$, $f_\nu(x) = f_\kappa(x/\Prn)$ show a clear escape even in ordinary air ($\Prn = 0.71$) \emph{on the reversed standing-wave phase branch $U_1 = -\ii|U_1|$ ($B(\omega) < 0$, physically corresponding to reversing the stack orientation relative to the pressure antinode)}. Maximizing acoustic power $\dot{W}_{\mathrm{ac}}$ over velocity amplitude $|U_1|$ at fixed $|p_1|$ for the 2-pole model $(w_1,w_2) = (0.90, 0.10)$, $(\lambda_1,\lambda_2) = (10^3, 10^{-4})$, $c = 0.05$, and $x = 8.5$ induces inter-channel phase splitting so that a macroscopically standing wave ($\ReP(p_1^* U_1) = 0$) drives the narrow channel close to traveling-wave phase, with positive in-phase acoustic transport, reaching $\eta_{\mathrm{EMP}}^{\mathrm{SW}} \approx 47.95\%$ ($48.02\%$ in helium). On the standard $+\ii$ branch these bimodal configurations yield no positive power, and sampled two-slit bundles on the $+\ii$ branch remained below the parallel-plate narrow-pore limit $8.4367\%$ (note, however, that single-scale geometries with smaller kurtosis already exceed parallel plates on the conventional $+\ii$ narrow-pore branch---for example, sparse pin arrays at $r/L = 0.15, \kspec \approx 1.00463$ reach $8.523\%$).

Confirming the escape without any single-pole approximation, a parallel two-slit Rott--Kirchhoff bundle ($f_{\kappa,j} = \tanh[(1+\ii)r_j/\delta_\kappa]/[(1+\ii)r_j/\delta_\kappa]$) in air ($\Prn=0.71$) with area fractions $w_1=0.98, w_2=0.02$, half-widths $r_1/\delta_\kappa=0.15, r_2/\delta_\kappa=300$, and $c=0.10$ achieves $\eta_{\mathrm{EMP}}^{\mathrm{SW}} \approx 41.20\%$ on the $-\ii$ branch ($4.8\times$ the single-mode ceiling). Moreover, along the scale-separated two-slit family $w_1 + w_2 = 1$, $r_1/\delta_\kappa = t$, $r_2/\delta_\kappa = t^{-6}$, $c = t$ ($\Lambda = t^2/\Prn$), expanding the narrow slit in $t^2$ and the wide slit in $t^6$ gives $A = \frac{w_1}{3}t^2 + O(t^6)$, $B = C = -\frac{w_1}{3\Prn w_2}t^2 + O(t^6) < 0$, $r_\nu = \frac{w_1}{3\Prn w_2^2}t^2 + O(t^6)$, and $D = O(t^6)$ (exact $O(t^2)$ and $O(t^4)$ cancellation in $-\ImP f_\kappa + \Prn\ImP f_\nu$). On the reversed $-\ii$ branch ($\hat{u} = -v < 0$), maximizing $W(v) = -A - Bv - \Lambda r_\nu v^2$ yields $v_{\mathrm{opt}} = \frac{\Prn w_2}{2t^2} + O(t^2)$, $W_{\mathrm{opt}} = \frac{w_1}{12}(1-4t^2) + O(t^4)$, and $Q_{\mathrm{opt}} = (-C)v_{\mathrm{opt}} + D v_{\mathrm{opt}}^2 = \frac{w_1}{6} + O(t^2)$, proving $\eta_{\mathrm{EMP}}^{\mathrm{SW}}(t) = \frac{1}{2} - O(t^2) \to 50\%$ for any fixed $\Prn > 0$ and $w_1 \in (0,1)$ (numerically in air at $w=(0.90,0.10)$: $39.07\%$, $47.74\%$, $49.45\%$, $49.91\%$, and $49.98\%$ at $t = 0.20, 0.10, 0.05, 0.02, 0.01$; this extreme $r_2/\delta_\kappa = t^{-6}$ sequence is an asymptotic construction within the parallel-channel Rott--Kirchhoff model requiring compatible joint long-wavelength and small-amplitude limits at very small $t$). Thus~\eqref{eq:emp_sep} is strictly a single-mode / single-scale law.
\end{remark}

\begin{theorem}[Pure Standing-Wave Spectral-Kurtosis and Boundary-Layer Efficiency Limits]
\label{thm:law2_kurtosis}
Consider a straight prismatic duct oriented along $\nabla T_0$ so that $T_0'(x) = +|\bfg|T_0 > 0$ (reversing the axis orientation flips the phase sign $s \mapsto -s$ below), whose cross-section $\Omega_\perp \subset \mathbb{R}^2$ is either a bounded Lipschitz domain or a periodic perforated 2D cell $\mathbb{T}^2 \setminus \overline{S}$ (with positive-measure no-slip boundary $\partial\Omega_\perp$), with Dirichlet moments $m_k := |\Omega_\perp|^{-1}\langle 1, (-\Delta_D)^{-k} 1\rangle = \sum_{n=1}^\infty w_n\lambda_n^{-k}$. Under pure standing-wave phasing ($p_1 > 0$, $U_1 = \ii s|U_1|$ with signed phase branch $s \in \{+1, -1\}$, dimensionless acoustic impedance $Z := |p_1|/(\rho_0 c_s \bar{u}) > 0$ where $\bar{u} := |U_1|/|\Omega_\perp|$), define the admissible positive-work, positive-drive engine domain $\mathcal{D}_+(\omega) := \{(s, Z) \in \{\pm 1\}\times(0,\infty) : \dd\dot{E}_2/\dd x > 0,\; -\dot{Q}_{\mathrm{ent}}|\bfg| > 0\}$ and the high-gradient efficiency limit at fixed finite $\omega > 0$ by optimizing over $\mathcal{D}_+(\omega)$ prior to taking $\Lambda \to 0^+$ (with the empty-domain convention $\sup_{\emptyset} := 0$),
\[
\eta_{\mathrm{II,SW}}^{\infty}(\omega) \;:=\; \lim_{\Lambda\to 0^+}\sup_{(s, Z)\in\mathcal{D}_+(\omega)}\eta_{\mathrm{II,SW}}(\omega; s, Z),
\]
written equivalently in terms of the gradient-rescaled standing-wave impedance $\widehat{Z} := (\gamma-1)\frac{\omega}{c_s|\bfg|}Z = \frac{\omega|p_1|}{\rho_0 c_p T_0|\bfg|\,\bar{u}} > 0$. Then:
\begin{enumerate}
\item \textbf{Narrow-Pore Spectral-Kurtosis Limit (Independent of $\Prn > 0$ and $\gamma$):} The dimensionless spectral kurtosis obeys $\kspec(\Omega_\perp) := m_1 m_3 / m_2^2 > 1$ strictly for every such $\Omega_\perp$, and for every fixed $\Prn > 0$,
\begin{equation}
\lim_{\omega\to 0^+}\eta_{\mathrm{II,SW}}^{\infty}(\omega) \;=\; \eta_0(\Omega_\perp) \;:=\; \Bigl(\sqrt{\kspec(\Omega_\perp)} - \sqrt{\kspec(\Omega_\perp) - 1}\Bigr)^2 \;<\; 1. \label{eq:eta0}
\end{equation}
(The order of limits is essential: taking $\Lambda\to 0^+$ first at fixed $\omega > 0$ eliminates viscous drag $\Lambda r_\nu(\omega)$ prior to $\omega\to 0^+$, whereas at fixed imposed gradient $|\bfg|$ one has $\Lambda = O(\omega^2)$ and $r_\nu = O(\omega^{-1})$, keeping $\Lambda r_\nu = O(\omega)$ at the same order as $A,B,C,D$.) Canonical values (with 4-digit decimal evaluations of the exact radicals): parallel plates $\kspec = \frac{85}{84} \Rightarrow \eta_0 = \frac{43-\sqrt{85}}{42} \approx 80.430\%$; circular tube $\kspec = \frac{33}{32} \Rightarrow \eta_0 = \frac{17-\sqrt{33}}{16} \approx 70.347\%$; square duct $\kspec \approx 1.03768 \Rightarrow \eta_0 \approx 67.989\%$; equilateral triangle $\kspec = \frac{21}{20} \Rightarrow \eta_0 = \frac{11-\sqrt{21}}{10} \approx 64.174\%$; sparse periodic square pin array ($r/L = 0.15$, exact continuum $\phi \approx 0.9293$) $\kspec \approx 1.00463 \Rightarrow \eta_0 \approx 87.282\%$ (decreasing below parallel plates for denser arrays $\phi \lesssim 0.81$---e.g.\ continuum Shortley--Weller $\kspec \approx 1.01237$, $\eta_0 \approx 80.09\%$ at $r/L = 0.25, \phi \approx 0.8037$, corresponding to $79.85\%$ on Table~\ref{tab:cells}'s $64^3$ voxel grid---and approaching $100\%$ logarithmically slowly as $r/L \to 0^+$).
\item \textbf{High-Frequency Boundary-Layer Limit (Independent of $\Omega_\perp$ and $\gamma$):} For any smooth cross-section $\Omega_\perp$ in the flat-wall curvature-controlled boundary-layer regime ($\delta_\kappa, \delta_\nu \ll r_{\mathrm{curv}}$) and any $\Prn > 0$,
\begin{equation}
\lim_{\omega\to\infty}\eta_{\mathrm{II,SW}}^{\infty}(\omega) \;=\; \eta_{\mathrm{BL}}(\Prn) \;:=\; \frac{1 + \Prn}{(1 + \sqrt{\Prn})^3}\Bigl(\sqrt{1 + \sqrt{\Prn} + \Prn} - \sqrt{\Prn}\Bigr)^2 \;<\; 1, \label{eq:eta_bl}
\end{equation}
yielding $16.00\%$ (He), $15.58\%$ (air), $13.40\%$ ($\Prn=1$), and $27.68\%$ (He--Xe, $\Prn=0.20$).
\end{enumerate}
\end{theorem}

\begin{proof}
By Cauchy--Schwarz on the spectral probability measure $\sum_n w_n\delta_{\lambda_n}$, $m_2^2 \le m_1 m_3$, with equality impossible because $1 \notin H_0^1(\Omega_\perp)$. In Rott's channel formulation~\cite{Rott1975,Swift1988} under $\ee^{+\ii\omega t}$ with $T_0'(x) = +|\bfg|T_0 > 0$ and pure standing-wave phasing ($p_1 > 0$, $U_1 = \ii s|U_1|$, $s \in \{\pm 1\}$, $\bar{u} = |U_1|/|\Omega_\perp|$), define the common power-per-length scale $S := |\Omega_\perp|\frac{\rho_0 c_p T_0|\bfg|^2}{\omega}\bar{u}^2 = |\Omega_\perp|\frac{\omega\rho_0}{\Lambda}\bar{u}^2$, the Rott transfer functions
\[
G(\omega) := \frac{f_\kappa - f_\nu}{(1-\Prn)(1-f_\nu)}, \qquad H(\omega) := \frac{f_\kappa - f_\nu^*}{(1+\Prn)(1-f_\nu^*)},
\]
and the $(\gamma-1)$-free dimensionless coefficients $r_\nu(\omega) := \frac{-\ImP f_\nu}{2|1-f_\nu|^2} > 0$,
\begin{align*}
A(\omega) &:= \frac{1}{2}\ImP(-f_\kappa) > 0, & B(\omega) &:= -\frac{1}{2}\ImP G(\omega), \\
C(\omega) &:= \frac{1}{2}\ImP H(\omega), & D(\omega) &:= \frac{-\ImP f_\kappa + \Prn\,\ImP f_\nu}{2(1-\Prn^2)|1-f_\nu|^2} > 0
\end{align*}
(extending smoothly across the removable singularity at $\Prn = 1$ via L'H\^opital's rule on $f_\kappa = f(x)$, $f_\nu = f(x/\Prn)$: $\lim_{\Prn\to 1} G(\omega) = -x f'(x)/(1-f(x))$ and $\lim_{\Prn\to 1} D(\omega) = [x\ImP f'(x) - \ImP f(x)]/(4|1-f(x)|^2)$). In terms of $\widehat{Z} > 0$, Rott's acoustic-power and entropy-drive rates per unit length are
\[
\frac{1}{S}\frac{\dd\dot{E}_2}{\dd x} = s B(\omega)\widehat{Z} - A(\omega)\widehat{Z}^2 - \Lambda r_\nu(\omega), \qquad \frac{1}{S}\bigl(-\dot{Q}_{\mathrm{ent}}|\bfg|\bigr) = s C(\omega)\widehat{Z} + D(\omega).
\]
If $B(\omega) = 0$, then $\mathcal{D}_+(\omega) = \emptyset$ and $\eta_{\mathrm{II,SW}}^\infty(\omega) = 0$ by the empty-domain convention. Whenever $B(\omega) \neq 0$, positive work requires the unique branch $s = \operatorname{sgn}(B(\omega))$; set $b := s B(\omega) = |B(\omega)| > 0$ and $c_1 := s C(\omega) \in \mathbb{R}$. Thermal dissipation $\widetilde{\Phi}_{\kappa,f}/S = (-\dot{Q}_{\mathrm{ent}}|\bfg| - \dd\dot{E}_2/\dd x - \Phi_\nu)/S = A\widehat{Z}^2 + (c_1 - b)\widehat{Z} + D$ is \emph{strictly} positive for every $\widehat{Z} \in \mathbb{R}$: vanishing $\widetilde{\Phi}_{\kappa,f} = \frac{\kappa_f T_0}{2}\int_{\Omega_\perp}|\nabla_\perp\vartheta_f|^2\,\dd S = 0$ with isothermal wall trace $\vartheta_f|_{\partial\Omega_\perp} = 0$ would force $T_{1,f} \equiv 0$ a.e., whence Rott's transverse energy equation yields $\rho_0 c_p T_0' u_\parallel = \ii\omega p_1 = \text{const}$ a.e., contradicting no-slip $u_\parallel \in H_0^1(\Omega_\perp)$ with $U_1 \neq 0$. Its discriminant is therefore strictly negative: $4AD > (b - c_1)^2$. Adding $4b c_1 = 4BC$ to both sides yields the positivity identity
\[
4(AD + BC) \;=\; 4AD - (b - c_1)^2 + (b + c_1)^2 \;>\; (b + c_1)^2 \;\ge\; 0 \quad\Longrightarrow\quad 1 + \frac{BC}{AD} \;>\; 0.
\]
Consequently: when $c_1 < 0$ ($BC < 0$), $K := \frac{AD}{b|c_1|} > 1$ forces $\frac{b}{A} < \frac{D}{|c_1|}$, so on the entire positive-work interval $\widehat{Z} \in (0, b/A)$ the denominator $D + c_1\widehat{Z}$ is strictly positive and bounded below by $D(1 - K^{-1}) > 0$; when $c_1 \ge 0$ ($BC \ge 0$), $D + c_1\widehat{Z} \ge D > 0$ on $(0, b/A)$. Because $\Lambda r_\nu(\omega) \to 0^+$ uniformly on $[0, b/A]$ while the denominator stays strictly bounded away from zero, $\lim_{\Lambda\to 0^+}$ commutes with $\sup_{\mathcal{D}_+(\omega)}$ and yields the unified closed-form optimum over $\widehat{Z} \in (0, b/A)$:
\[
\eta_{\mathrm{II,SW}}^{\infty}(\omega) \;=\; \sup_{\widehat{Z}\in(0, b/A)}\frac{b\widehat{Z} - A\widehat{Z}^2}{c_1\widehat{Z} + D} \;=\; \frac{B^2}{AD}\!\left(1 + \sqrt{1 + \frac{BC}{AD}}\right)^{-2} \;<\; 1,
\]
which reduces identically to $\frac{|B|}{|C|}(\sqrt{K} - \sqrt{K - 1})^2$ when $BC < 0$ (and to $\frac{|B|}{|C|}(\sqrt{K + 1} - \sqrt{K})^2$ when $BC > 0$, as on the multi-scale $-\ii$ branch in Remark~\ref{rem:mono_pins}). Expanding $f_\kappa(s_\omega) = 1 - \ii m_1 s_\omega - m_2 s_\omega^2 + \ii m_3 s_\omega^3 + O(s_\omega^4)$ and $f_\nu(s_\omega) = f_\kappa(s_\omega/\Prn)$ in the dimensional spectral frequency $s_\omega := \omega/\alpha_{\mathrm{th}} \to 0^+$ at any fixed $\Prn > 0$ places $\omega\to 0^+$ on the $+\ii$ branch with $A_0 = \frac{m_1}{2}s_\omega$, $B_0 = -C_0 = \frac{m_2}{2m_1}s_\omega > 0$ ($BC < 0$), $D_0 = \frac{m_3}{2m_1^2}s_\omega > 0$, and $K_0 = \frac{A_0 D_0}{B_0|C_0|} = \frac{m_1 m_3}{m_2^2} = \kspec$, proving~\eqref{eq:eta0}. For the equilateral triangle, the cubic torsion solution $w_1 = \frac{1}{12}(y+1)[(2-y)^2 - 3x^2]$ and quintic biharmonic $w_2 = 12 w_1[\frac{1}{48} - \frac{1}{192}(x^2+y^2)]$ yield $m_1 = \frac{3}{20}$, $m_2 = \frac{9}{280}$, $m_3 = \frac{81}{11200}$, hence $\kspec = \frac{21}{20}$. For a periodic pin array $\mathbb{T}^2 \setminus \overline{B_r}$ as $r/L \to 0^+$, 2D small-hole spectral asymptotics~\cite{Ozawa1981} give fundamental eigenvalue $\lambda_1 \sim 2\pi/[L^2\ln(L/r)] \to 0^+$ with normalized eigenfunction $\phi_1 \to |\mathbb{T}^2|^{-1/2}$ in $L^2$ ($w_1 \to 1^-$) while all higher eigenvalues stay separated ($\lambda_2 \ge c_0 L^{-2} > 0$), so $m_k = w_1\lambda_1^{-k} + O(L^{2k})$ forces $\kspec = m_1 m_3 / m_2^2 = 1 + O([\ln(L/r)]^{-1}) \to 1^+$ and $1 - \eta_0 = O([\ln(L/r)]^{-1/2}) \to 0^+$ (giving $\eta_0 \approx 87.28\%$ at $r/L = 0.15$, $96.48\%$ at $r/L = 0.01$ on a $256^2$ Shortley--Weller grid, and $\approx 98.3\%$ at $r/L = 0.001$ in the concentric Wigner--Seitz annulus). Finally, in the smooth-wall high-frequency boundary-layer limit $\omega\to\infty$~\cite{Arnott1991,Swift2017,Lafarge2026} ($f_\kappa \sim \frac{\delta_\kappa}{r_h(1+\ii)}$, $f_\nu \sim \frac{\delta_\kappa s}{r_h(1+\ii)}$ with hydraulic radius $r_h := |\Omega_\perp|/|\partial\Omega_\perp|$, $s := \sqrt{\Prn}$, and common factor $\delta_\kappa/r_h$ canceling from $\eta$), direct substitution into $A, B, C, D$ places $\omega\to\infty$ on the $+\ii$ branch with $A_{\mathrm{BL}} = \frac{1}{4}$, $B_{\mathrm{BL}} = \frac{1}{4(1+s)} > 0$, $C_{\mathrm{BL}} = -\frac{1+s}{4(1+s^2)} < 0$, and $D_{\mathrm{BL}} = \frac{1+s+s^2}{4(1+s)(1+s^2)}$, whose optimum simplifies identically to~\eqref{eq:eta_bl}.
\end{proof}

\begin{remark}[Single-scale monotonicity versus multi-scale non-monotonicity and pin-array sparsity]
\label{rem:mono_pins}
For the canonical single-scale cross-sections plotted in Fig.~\ref{fig:law2}a (parallel plates and circular tubes), numerical evaluation over the sampled band $x = \omega r^2/\alpha_{\mathrm{th}} \in [10^{-3}, 10^4]$ observes $\eta_{\mathrm{II,SW}}^\infty(\omega)$ decreasing monotonically from $\eta_0(\Omega_\perp)$ toward $\eta_{\mathrm{BL}}(\Prn)$ at $\Prn \in \{0.20, 0.71\}$ (a numerical observation over finite sampled intervals rather than an all-frequency analytic proof); small-Prandtl overshoots above $\eta_0$ already emerge at finite small Prandtl numbers ($\Prn \lesssim 0.01$--$0.03$, e.g.\ parallel plates reach $84.35\% > 80.43\%$ at $\Prn = 0.01, x = 1.18$, and $\eta_{\mathrm{EMP}}^{\mathrm{SW}} \approx 8.50\% > 8.44\%$ at $\Prn = 0.001$). Crucially, moreover, \emph{monotonicity does not hold for general multi-scale cross-sections}, even in ordinary air ($\Prn = 0.71$): whenever $\kspec(\Omega_\perp) > (1+\eta_{\mathrm{BL}}(\Prn))^2/(4\eta_{\mathrm{BL}}(\Prn)) \approx 2.143$ in air, $\eta_0(\Omega_\perp) < \eta_{\mathrm{BL}}(\Prn)$ makes monotonic decrease impossible, and even Remark~\ref{rem:bimodal_emp}'s own physical-air two-slit bundle ($w_1=0.98, w_2=0.02$, scaled half-widths $(r_1/\delta_\kappa, r_2/\delta_\kappa) = t\,(0.15, 300)$ with narrow-pore limit $\eta_0 \approx 80.42\%$ on the $+\ii$ branch as $t\to 0^+$) crosses onto the reversed $-\ii$ branch ($B < 0, C < 0$) and surges to $\approx 86.48\% > \eta_0$ at intermediate frequency $t = 1$ via inter-channel phase splitting. Thus $\eta_0(\Omega_\perp)$ is strictly the narrow-pore ($\omega\to 0^+$) limit, not a universal all-frequency ceiling. Finally, the high narrow-pore efficiency $\eta_0 \approx 87.28\%$ of sparse periodic square pin arrays ($r/L = 0.15, \phi \approx 0.9293$, crossing below parallel plates' $80.43\%$ for denser arrays $\phi \lesssim 0.81$---e.g.\ continuum $80.09\%$ at $r/L = 0.25, \phi \approx 0.8037$---and approaching $100\%$ as $r/L \to 0^+$) provides an additional, inviscid-limit ($\Lambda \to 0^+$) spectral-concentration contribution ($w_1 \to 1 \Rightarrow \kspec \to 1^+$) distinct from Swift and Keolian's~\cite{SwiftKeolian1993} convex-surface viscous boundary-layer area-ratio mechanism.
\end{remark}

\begin{theorem}[3D Tortuosity and Permeability-Mismatch Penalty]
\label{thm:law2_tort}
Let $Y = Y_f \cup Y_s \subset \mathbb{T}^3$ be an arbitrary periodic 3D rigid-frame unit cell (with $x$-percolating fluid phase, i.e., having a path in the pore closing modulo the period with nonzero axial winding) with macroscopic Darcy permeability $k_0 := |Y|^{-1}\int_{Y_f} w_{\nu,x}\,\dd V$ (solving periodic Stokes $-\Delta\bfw_\nu + \nabla q = \hat{\mathbf{x}}, \nabla\cdot\bfw_\nu = 0$, $\bfw_\nu|_{\Gamma_w}=\mathbf{0}$) and Lafarge thermal permeability $k_0' := |Y|^{-1}\int_{Y_f} w_{\mathrm{th}}\,\dd V$ (solving $-\Delta w_{\mathrm{th}} = 1$, $w_{\mathrm{th}}|_{\Gamma_w} = 0$). Then the classical porous-media ordering~\cite{Torquato1990,Lafarge1997,Kergomard2013} holds with a direct Dirichlet variational characterization,
\begin{equation}
0 < k_0 \;\le\; k_0', \qquad \text{with } k_0 = k_0' \iff \bfw_\nu = w_{\mathrm{th}}\hat{\mathbf{x}} \text{ (straight prismatic ducts aligned with }\hat{\mathbf{x}}\text{)}, \label{eq:k0_k0p}
\end{equation}
and the static Darcy transverse-flow tortuosity obeys the exact ordering
\begin{equation}
1 \;\le\; \tau_\nu^{\mathrm{Darcy}} \;:=\; \frac{\int_{Y_f}|\nabla\bfw_\nu|^2\,\dd V}{\int_{Y_f}|\nabla w_{\nu,x}|^2\,\dd V} \;\le\; \frac{k_0'}{k_0}, \label{eq:tau_darcy_le}
\end{equation}
with equality $1 = \tau_\nu^{\mathrm{Darcy}} = k_0'/k_0$ on straight prismatic ducts. Moreover, in the low-frequency isothermal Darcy-coupled homogenized regenerator limit ($x_r := \omega k_0'/(\phi\alpha_{\mathrm{th}}) \to 0^+$ at fixed $c$, ideal isothermal walls $T_{1,f}|_{\Gamma_w} = 0$, neglecting the $O(x_r/\Prn)$ inertial Stokes correction), setting $x_{1,\kappa} := \omega/(\alpha_{\mathrm{th}}\lambda_{1,\kappa}) = O(x_r)$ where $\lambda_{1,\kappa} > 0$ is the fundamental Dirichlet eigenvalue of $-\Delta$ on $H_{0,\mathrm{per}}^1(Y_f)$, Law~1 sharpens across all complex phasings $\langle u_x\rangle_Y \in \mathbb{C}$ to
\begin{equation}
\begin{gathered}
\begin{aligned}
\eta_{\mathrm{II,reg}} &\;\le\; 1 - 2c\sqrt{\frac{k_0'}{k_0}}\bigl(1 - O(x_r/c + x_{1,\kappa}^2)\bigr), \\
\COP_{\mathrm{II,reg}} &\;\le\; \frac{1}{1 + 2c\sqrt{k_0'/k_0}\bigl(1 - O(x_r/c + x_{1,\kappa}^2)\bigr)},
\end{aligned} \\
\text{and, whenever the generated acoustic power is positive,} \\
\frac{c_s}{\omega}|\nabla\ln T_0| \;>\; 2\sqrt{\Prn(\gamma-1)\frac{k_0'}{k_0}}\bigl(1 - O(x_r/c + x_{1,\kappa}^2)\bigr).
\end{gathered} \label{eq:law2_reg}
\end{equation}
\end{theorem}

\begin{proof}
By the Dirichlet variational characterization over $V_{\mathrm{div}} := \{\bfv\in H_{0,\mathrm{per}}^1(Y_f;\mathbb{R}^3) : \nabla\cdot\bfv = 0\}$,
\[
k_0 = \max_{\bfv\in V_{\mathrm{div}}\setminus\{\mathbf{0}\}} \frac{(|Y|^{-1}\int_{Y_f} v_x\,\dd V)^2}{|Y|^{-1}\int_{Y_f}|\nabla\bfv|^2\,\dd V} \;\le\; \max_{v_x\in H_{0,\mathrm{per}}^1(Y_f)\setminus\{0\}} \frac{(|Y|^{-1}\int_{Y_f} v_x\,\dd V)^2}{|Y|^{-1}\int_{Y_f}|\nabla v_x|^2\,\dd V} = k_0',
\]
with equality iff $v_y = v_z \equiv 0$, $v_x \propto w_{\mathrm{th}}$, and $\partial_x w_{\mathrm{th}} = \nabla\cdot\bfv \equiv 0$. Testing the $k_0'$ Rayleigh quotient with the admissible scalar component $v_x = w_{\nu,x} \in H_{0,\mathrm{per}}^1(Y_f)\setminus\{0\}$ and using $|Y|^{-1}\int_{Y_f}|\nabla\bfw_\nu|^2\,\dd V = k_0$ gives $k_0' \ge k_0^2/(|Y|^{-1}\int_{Y_f}|\nabla w_{\nu,x}|^2\,\dd V) = k_0\,\tau_\nu^{\mathrm{Darcy}}$, proving~\eqref{eq:tau_darcy_le}. Finally, we prove~\eqref{eq:law2_reg} directly on the isothermal-wall fluid space $H_{0,\mathrm{per}}^1(Y_f)$ without invoking any conjugate solid limit. Under Darcy velocity $\bfu_1 = \langle u_x\rangle_Y \bfw_\nu/k_0$ and uniform fluid gradient $T_0 g\hat{\mathbf{x}}$, the harmonic fluid thermal PDE on $Y_f$ reads $\ii\omega\rho_0 c_p T_1 - \kappa_f\Delta T_1 = F_{\mathrm{rhs}} := (\ii\omega V_f p_1 - K\langle u_x\rangle_Y)V_f^{-1} - K\langle u_x\rangle_Y V_f^{-1} h_{\mathrm{shear}}$ with $T_1|_{\Gamma_w} = 0$, where $V_f := \phi|Y|$, $K := \rho_0 c_p T_0 g|Y|$, and $h_{\mathrm{shear}} := \frac{\phi}{k_0}w_{\nu,x} - 1 \in L^6(Y_f)$ has $\int_{Y_f} h_{\mathrm{shear}}\,\dd V = 0$. Let $\psi_f := (\kappa_f V_f)^{-1}w_{\mathrm{th}} \in H_{0,\mathrm{per}}^1(Y_f)$ (so $\|\nabla\psi_f\|_{\kappa_f}^2 := \int_{Y_f}\kappa_f|\nabla\psi_f|^2\,\dd V = \frac{k_0'}{\phi\kappa_f V_f} =: \Rthf$) and $\psi_{\mathrm{sh},f} \in H_{0,\mathrm{per}}^1(Y_f)$ solve $-\kappa_f\Delta\psi_{\mathrm{sh},f} = -V_f^{-1} h_{\mathrm{shear}}$. The quasi-static solution $T_{1,0} \in H_{0,\mathrm{per}}^1(Y_f)$ solving $-\kappa_f\Delta T_{1,0} = F_{\mathrm{rhs}}$ satisfies $\nabla T_{1,0} = \ii U_{\mathrm{crit}}\mathbf{v}_1 - \langle u_x\rangle_Y\mathbf{v}_2$ with $U_{\mathrm{crit}} := \omega V_f p_1/K$, $\mathbf{v}_1 := K\nabla\psi_f$, and $\mathbf{v}_2 := K(\nabla\psi_f - \nabla\psi_{\mathrm{sh},f})$. Setting $e := T_1 - T_{1,0} \in H_{0,\mathrm{per}}^1(Y_f)$ (so $\ii\omega\rho_0 c_p e - \kappa_f\Delta e = -\ii\omega\rho_0 c_p T_{1,0}$), testing against $T_{1,0}^*$ and $e^*$ and comparing real parts yields the exact Pythagorean identity $\|\nabla T_1\|_{\kappa_f}^2 = \|\nabla T_{1,0}\|_{\kappa_f}^2 - \|\nabla e\|_{\kappa_f}^2$; the fluid Dirichlet Poincar\'e inequality $\|v\|_{L^2(Y_f)}^2 \le \lambda_{1,\kappa}^{-1}\|\nabla v\|_{L^2(Y_f)}^2$ then gives $\|\nabla e\|_{\kappa_f} \le x_{1,\kappa}\|\nabla T_{1,0}\|_{\kappa_f}$ and hence $\widetilde{\Phi}_{\kappa,f} := \frac{1}{2T_0}\|\nabla T_1\|_{\kappa_f}^2 \ge (1 - x_{1,\kappa}^2)\widetilde{\Phi}_{\kappa,f}^{(0)}$. Meanwhile, decomposing $\mathcal{Q}_{\mathrm{drive}} = \frac{1}{2}\ReP(p_1^*\langle u_x\rangle_Y)g|Y| - \frac{1}{2T_0}\ReP[\langle u_x\rangle_Y^*\langle\mathbf{v}_2,\nabla T_1\rangle_{\kappa_f}] =: \mathcal{Q}_{\mathrm{drive}}^{(0)} + \Delta\mathcal{Q}_{\mathrm{drive}}$ and applying Cauchy--Schwarz with $|\langle u_x\rangle_Y| = \sqrt{\frac{2k_0}{\mu|Y|}\Phi_\nu}$ yields $|\Delta\mathcal{Q}_{\mathrm{drive}}| \le \frac{1}{2}\varepsilon_{\mathrm{rem},f}(\Phi_\nu + \widetilde{\Phi}_{\kappa,f})$, where $\varepsilon_{\mathrm{rem},f} := \frac{x_r}{c}\sqrt{\frac{k_0}{k_0'}}\|\nabla\psi_f - \nabla\psi_{\mathrm{sh},f}\|_{\kappa_f}/\sqrt{\Rthf} = O(x_r/c)$. Minimizing $\Phi_\nu + \widetilde{\Phi}_{\kappa,f}^{(0)}$ over $\ImP\langle u_x\rangle_Y$ (assuming $p_1 > 0$ WLOG) and eliminating $\mathbf{v}_2$ via the Cauchy--Schwarz Gram determinant $\|\mathbf{v}_1\|_{\kappa_f}^2\|\mathbf{v}_2\|_{\kappa_f}^2 \ge \langle\mathbf{v}_1,\mathbf{v}_2\rangle_{\kappa_f}^2$ (exactly as in Step~3 of Theorem~\ref{thm:law5}) gives $\Phi_\nu + \widetilde{\Phi}_{\kappa,f}^{(0)} \ge 2c\sqrt{k_0'/k_0}\,|\mathcal{Q}_{\mathrm{drive}}^{(0)}|$, whence for $x_{1,\kappa} < 1$ and $\varepsilon_{\mathrm{rem},f} < 2$,
\[
\Phi_\nu + \widetilde{\Phi}_{\kappa,f} \;\ge\; \frac{(1 - x_{1,\kappa}^2)\,2c\sqrt{k_0'/k_0}}{1 + (1 - x_{1,\kappa}^2)\,c\sqrt{k_0'/k_0}\,\varepsilon_{\mathrm{rem},f}}\,\bigl|\mathcal{Q}_{\mathrm{drive}}\bigr|
\]
across all $\langle u_x\rangle_Y \in \mathbb{C}$, proving~\eqref{eq:law2_reg}.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_law2_sw_tw_dichotomy.pdf}
\caption{Law~2 standing-wave versus traveling-wave dichotomy. (a) Standing-wave efficiency $\sup_Z \eta_{\mathrm{II,SW}}$ for canonical single-scale cross-sections plotted against $x = \omega r^2/\alpha_{\mathrm{th}}$ ($r$: plate half-gap or circular-tube physical radius), crossing smoothly from the Prandtl-independent narrow-pore limit $\eta_0(\Omega_\perp)$ to the boundary-layer limit $\eta_{\mathrm{BL}}(\Prn)$, contrasted with the $100\%$ isothermal traveling-wave limiting reference (multi-scale cross-sections can exceed $\eta_0$ at intermediate $\omega$; Remark~\ref{rem:mono_pins}). (b) Exact inverse-pore-scale power duality $\dot{w}_{\max}^{\mathrm{TW}}(x)\equiv \dot{w}_{\max}^{\mathrm{SW}}(1/x)$ plotted against $x=\omega/(\alpha_{\mathrm{th}}\lambda_1)$ in the $c\to 0^+$ normalized limit (at fixed $\omega, c$), $\frac{3\sqrt{3}}{8}$ hybrid-phasing gap, and inset showing the $5.83\times$ single-mode conditional EMP separation alongside the $47.95\%$ physical-air 2-pole bimodal escape on the reversed $-\ii$ standing-wave phase branch.}
\label{fig:law2}
\end{figure}

\section{Law 3: Gradient-Invariant Conduction-Limited Figure of Merit \texorpdfstring{$\Theta$}{Theta}}
\label{sec:law3}

\begin{theorem}[Relaxed 3D Axial-Conduction Envelope]
\label{thm:law3_theta}
Under the subwavelength 3D pore, isothermal-perturbation-wall ($T_{1,f}|_{\Gamma_w} = 0$), and unrefracted uniform-gradient hypotheses of Theorem~\ref{thm:law2_wmax} (aligned prismatic ducts parallel to $\bfg$, or prescribed uniform fluid gradient with isothermal perturbation walls; non-prismatic $\kappa_s \neq \kappa_f$ cores additionally induce conductive refraction $\nabla_y\chi_T$), include steady axial-conduction exergy dissipation $\Phi_{\mathrm{cond}} := V_f \kappa_{\mathrm{eff}} T_0 |\bfg|^2$, where $\kappa_{\mathrm{eff}} > 0$ denotes the directional effective axial thermal conductivity of the fluid--solid core normalized per unit fluid volume $V_f$ (reducing identically to the parallel/Voigt value $\kappa_f + \frac{1-\phi}{\phi}\kappa_s$ for straight prismatic ducts parallel to $\bfg$, and equal to $\kappa_f/\phi$ for matched $\kappa_s = \kappa_f$), and define the conduction-limited local Carnot fraction $\lambda := \dot{W}_{\mathrm{ac}}/(\mathcal{Q}_{\mathrm{drive}} + \Phi_{\mathrm{cond}}) \in (0,1)$. In terms of the pressure-amplitude Mach parameter $M := |p_1|/(\rho_0 c_s^2) = |p_1|/(\gamma p_0)$ (distinct from local velocity Mach number in standing waves), define the figure-of-merit parameter (algebraically $\nabla T_0$-invariant at fixed $M, \omega, \kappa_{\mathrm{eff}}/\kappa_f, \nu, c_s$)
\begin{equation}
\Theta \;:=\; c^2\,\frac{\Phi_{\mathrm{cond}}/V_f}{\frac{\gamma-1}{2\gamma p_0}\omega|p_1|^2} \;=\; \frac{2}{(\gamma - 1)M^2}\,\frac{\kappa_{\mathrm{eff}}}{\kappa_f}\,\frac{\omega\nu}{c_s^2}. \label{eq:theta_def}
\end{equation}
(Note that this $\nabla T_0$-invariance is algebraic at fixed $(M, \omega, \kappa_{\mathrm{eff}}/\kappa_f, \nu, c_s)$: in an operating engine, $M$ and $\omega$ depend on the imposed gradient, so $\Theta$ is an amplitude- and frequency-dependent operating parameter rather than a purely material constant like thermoelectric $ZT$.) Then for every 3D subwavelength pore $\Omega_f$, every gradient $|\bfg| > 0$, and every admissible positive-power operating state $\bfu_1 \in H_0^1(\Omega_f;\mathbb{C}^3)$ (or $H_{0,\mathrm{per}}^1(Y_f;\mathbb{C}^3)$) with $\dot{W}_{\mathrm{ac}} > 0$ (so $\lambda \in (0,1)$; the underlying quadratic inequality $\lambda\Phi_{\mathrm{cond}} \le (1-\lambda)\mathcal{Q}_{\mathrm{drive}} - \Phi_\nu - \widetilde{\Phi}_{\kappa,f}$ holds for all trial fields $\bfu_1$ whenever $\dot{W}_{\mathrm{ac}} \ge \lambda(\mathcal{Q}_{\mathrm{drive}} + \Phi_{\mathrm{cond}})$):
\begin{enumerate}
\item \textbf{Relaxed Implicit Envelope:}
\begin{equation}
\Theta \;\le\; \Theta_{\max}(\lambda) \;:=\; \max_{0 < c < (1-\lambda)/2} \frac{c\bigl[(1-\lambda)^2 - 4c^2\bigr]}{8\lambda\sqrt{c^2 + \lambda}}. \label{eq:theta_env}
\end{equation}
The unique interior maximizer $c_{\mathrm{opt}}(\lambda) \in (0,(1-\lambda)/2)$ solves the quartic $8c^4 + 12\lambda c^2 - \lambda(1-\lambda)^2 = 0$, i.e.\ $c_{\mathrm{opt}}(\lambda)^2 = \frac{1}{4}\bigl[\sqrt{\lambda(9\lambda + 2(1-\lambda)^2)} - 3\lambda\bigr]$, and $\Theta_{\max}(\lambda)$ is strictly decreasing on $(0,1)$ (hence globally invertible to $\lambda \le \lambda_{\max}(\Theta)$).
\item \textbf{Asymptotic Regimes and Momentum-Coupled Attainability:}
\begin{equation}
\begin{aligned}
\lambda_{\max}(\Theta) &= 1 - 2\sqrt{3}\,\Theta^{1/3} + O(\Theta^{2/3}) && (\Theta\to 0^+), \\
\lambda_{\max}(\Theta) &= \frac{1}{8\Theta}\!\left(1 - \frac{1}{\sqrt{\Theta}} + O(\Theta^{-1})\right) && (\Theta\to\infty).
\end{aligned} \label{eq:theta_asymp}
\end{equation}
As $\Theta\to 0^+$, $c_{\mathrm{opt}} \sim \frac{1-\lambda}{2\sqrt{3}} \to 0^+$ drives $x_{\mathrm{opt}} = c/\sqrt{c^2+\lambda} \to 0^+$ with a \emph{nontrivial hybrid optimal velocity phase} (taking $p_1 > 0$ WLOG): $\frac{\ImP\hat{u}_{1,\mathrm{opt}}}{\ReP\hat{u}_{1,\mathrm{opt}}} = \frac{(1+\lambda)x_{\mathrm{opt}}}{1-\lambda} \to \frac{1}{\sqrt{3}}$, i.e., $\arg(\hat{u}_{1,\mathrm{opt}}/p_1) \to 30^\circ$ ($\pi/6$). Because Rott's momentum-coupled single-pole equations coincide identically with the single-mode quadratic across all $\Prn > 0$ and all complex phasings (Proof of Theorem~\ref{thm:law2_duality}), $1 - 2\sqrt{3}\,\Theta^{1/3}$ is asymptotically approachable in the single-mode limit $w_1\to 1^-$ (e.g.\ sparse pin arrays) by narrow-pore elements (in the spectral sense $x := \omega/(\alpha_{\mathrm{th}}\lambda_1) \ll 1$) tuned to $x = x_{\mathrm{opt}}$ and $30^\circ$ hybrid phasing. Under the strict pure traveling-wave constraint $\ImP(p_1^* U_1) = 0$, the leading small-$\Theta$ single-mode asymptote tightens strictly to
\begin{equation}
\lambda_{\mathrm{TW},\max}(\Theta) \;=\; 1 - 54^{1/3}\,\Theta^{1/3} + O(\Theta^{2/3}) \qquad \bigl(54^{1/3} \approx 3.7798 \text{ vs.\ } 2\sqrt{3} \approx 3.4641\bigr). \label{eq:theta_tw}
\end{equation}
Conversely, as $\Theta\to\infty$, $x_{\mathrm{opt}}\to 1^-$ requires hybrid pressure--velocity phasing at the spectral scale $\lambda_1^{-1/2} \sim \delta_\kappa/\sqrt{2}$ (for a pore of fixed shape this means $r_h$ comparable to $\delta_\kappa$), leaving pure standing-wave and pure traveling-wave momentum-coupled ducts strictly below $(8\Theta)^{-1}$.
\item \textbf{Global Finite-$\Delta T$ Extension:} In an adiabatic-sidewall core with constant total energy flux $\dot{H}_2$ and monotone $T_0(x)\in[T_C,T_H]$ as in Theorem~\ref{thm:law1_global}(2), where local conduction-limited efficiency obeys $\lambda_{\max}(\Theta(x))$ wherever $p_1 \neq 0$ and $\dd F/\dd x \le 0$ on non-producing or pressure-node regions, $\eta \le 1 - \exp\bigl(-\int_0^L\lambda_{\max}(\Theta(x))\frac{T_0'(x)}{T_0(x)}\,\dd x\bigr) \le 1 - (T_C/T_H)^{\lambda_{\max}(\Theta_{\min})}$ (where $\Theta_{\min} := \inf_{x\in[0,L]}\Theta(x)$, which is conservative wherever $|p_1(x)|$ vanishes near standing-wave pressure nodes).
\end{enumerate}
\end{theorem}

\begin{proof}
Substituting $|\bfg|^2 = (\gamma-1)\Prn\omega^2/(c_s^2 c^2)$, $\Prn = \rho_0\nu c_p/\kappa_f$, $c_s^2 = (\gamma-1)c_p T_0$, and $|p_1| = M\rho_0 c_s^2$ into the definition cancels $|\bfg|^2$ identically and produces~\eqref{eq:theta_def}. The constraint $\lambda \le \dot{W}_{\mathrm{ac}}/(\mathcal{Q}_{\mathrm{drive}} + \Phi_{\mathrm{cond}})$ rearranges to $\lambda\Phi_{\mathrm{cond}} \le (1-\lambda)\mathcal{Q}_{\mathrm{drive}} - \Phi_\nu - \widetilde{\Phi}_{\kappa,f} =: \mathcal{J}_\lambda$. Expanding in the Dirichlet eigenbasis $\{(\lambda_n,\phi_n)\}$ exactly as in Theorem~\ref{thm:law2_wmax} decouples $\mathcal{J}_\lambda \le \sum_{n=1}^\infty \mathcal{J}_{\lambda,n}(\hat{u}_n)$. Completing the square in $\hat{u}_n\in\mathbb{C}$ (with $p_1 > 0$ WLOG) yields $\hat{u}_{n,\mathrm{opt}} = 0$ when $c_n = 0$ (no phase), and for every mode with nonzero pressure projection $c_n \neq 0$ the unique maximizing velocity phase $\ImP\hat{u}_{n,\mathrm{opt}}/\ReP\hat{u}_{n,\mathrm{opt}} = (1+\lambda)x_n/(1-\lambda)$ and, for $0 < c < (1-\lambda)/2$,
\[
\max_{\hat{u}_n\in\mathbb{C}}\mathcal{J}_{\lambda,n}(\hat{u}_n) = w_n V_f\,\frac{\gamma-1}{2\gamma p_0}\omega|p_1|^2\,\frac{x_n[(1-\lambda)^2 - 4c^2]}{4\bigl(c^2 + (c^2+\lambda)x_n^2\bigr)} \;\le\; w_n V_f\,\frac{\gamma-1}{2\gamma p_0}\omega|p_1|^2\,\frac{(1-\lambda)^2 - 4c^2}{8c\sqrt{c^2+\lambda}},
\]
where the AM--GM step is tight uniquely at $x_n = c/\sqrt{c^2+\lambda}$ (for modes with $w_n > 0$). Summing $\sum_n w_n = 1$, dividing by $\lambda$, multiplying by $c^2/(V_f\frac{\gamma-1}{2\gamma p_0}\omega|p_1|^2)$, and maximizing over $c \in (0,(1-\lambda)/2)$ yields~\eqref{eq:theta_env}. Differentiating~\eqref{eq:theta_env} in $c$ yields the exact quartic $8c^4 + 12\lambda c^2 - \lambda(1-\lambda)^2 = 0$, and by the envelope theorem $\dd\Theta_{\max}/\dd\lambda = \partial_\lambda f(c_{\mathrm{opt}},\lambda) < 0$ everywhere on $0 < \lambda < 1$, $0 < 2c < 1-\lambda$ (all $17$ numerator monomials are strictly negative after substituting $\lambda = (1+a)^{-1}$, $2c = (1-\lambda)(1+r)^{-1}$). Expanding~\eqref{eq:theta_env} around $\lambda = 1 - \varepsilon$ with $c = t\varepsilon$ ($t_{\mathrm{opt}} = 1/(2\sqrt{3})$) and around $\lambda\to 0^+$ with $c = 8^{-1/4}\lambda^{1/4}$ gives~\eqref{eq:theta_asymp}, and substituting $x_{\mathrm{opt}} = c_{\mathrm{opt}}/\sqrt{c_{\mathrm{opt}}^2+\lambda}$ gives $\lim_{\lambda\to 1^-}\ImP\hat{u}_{1,\mathrm{opt}}/\ReP\hat{u}_{1,\mathrm{opt}} = 1/\sqrt{3}$ ($\arg\hat{u}_{1,\mathrm{opt}}\to 30^\circ$). Under the pure traveling-wave constraint $\ImP\hat{u}_1 = 0$, maximizing $\mathcal{J}_{\lambda,1}$ over $\ReP\hat{u}_1\in\mathbb{R}$ gives $\Theta_{\mathrm{TW}}(x,c;\lambda) = \frac{c^2 x}{\lambda(1+x^2)}\bigl[\frac{(1-\lambda)^2}{4(c^2+(c^2+\lambda)x^2)} - 1\bigr]$; setting $\lambda = 1-\varepsilon$, $c = t\varepsilon$, $x = r\varepsilon$ yields $\Theta_{\mathrm{TW}} = \varepsilon^3 t^2 r[\frac{1}{4(t^2+r^2)} - 1] + O(\varepsilon^4)$, uniquely maximized at $(t^2, r^2) = (\frac{1}{18}, \frac{1}{36})$ with $\Theta_{\mathrm{TW},\max} = \varepsilon^3/54 + O(\varepsilon^4)$, proving~\eqref{eq:theta_tw}. For Part~3, in an adiabatic-sidewall core with $F(x) := -\dot{Q}_{\mathrm{ent}}(x) + \dot{Q}_{\mathrm{cond}}(x) > 0$ (as in Theorem~\ref{thm:law1_global}(2)), local conduction-limited efficiency satisfies $\dd F/\dd x = \dd\dot{E}_2/\dd x \le \lambda_{\max}(\Theta(x))\bigl[(-\dot{Q}_{\mathrm{ent}}(x)) + \dot{Q}_{\mathrm{cond}}(x)\bigr] T_0'/T_0 = \lambda_{\max}(\Theta(x)) F(x) T_0'/T_0$; integrating from $T_C$ to $T_H$ and using strict monotonicity of $\lambda_{\max}(\Theta)$ yields Part~3.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.78\textwidth]{figures/fig3_law3_theta_envelope.pdf}
\caption{Law~3 gradient-invariant local conduction-limited envelope $\lambda$ versus $\Theta = \frac{2}{(\gamma-1)M^2}\frac{\kappa_{\mathrm{eff}}}{\kappa_f}\frac{\omega\nu}{c_s^2}$, together with high-amplitude ($1 - 2\sqrt{3}\,\Theta^{1/3}$) and low-amplitude ($(8\Theta)^{-1}$) asymptotics. Shaded vertical bands denote illustrative parametric $\Theta$-regime windows computed from gas, sound-speed, and frequency parameters of three benchmark devices (Backhaus--Swift 1999 pressurized He TASHE with $c_s = 1499\text{ m/s}$ and stipulated reference viscosity $\mu = 3.4\times 10^{-5}\text{ Pa}\cdot\text{s}$; Lin et al.\ 2016 $379\text{ Hz}$ and Lin et al.\ 2017 $25\text{ kHz}$ atmospheric air stacks using a common stipulated illustrative viscosity $\mu = 2.5\times 10^{-5}\text{ Pa}\cdot\text{s}$, representative of air near $450\text{ K}$) across the assumed design envelope $M \in [0.02, 0.08]$ and $\kappa_{\mathrm{eff}}/\kappa_f \in [5, 50]$; Backhaus--Swift's global measured efficiency ($41\%$ of Carnot) is overlaid across its band solely as an illustrative global-vs-local reference.}
\label{fig:law3}
\end{figure}

\section{Law 4: 3D Viscothermal Porous Attenuation Ceiling, Prismatic Barrier, Rayleigh Floor, and Normalized Causal Absorption Integral}
\label{sec:law4}

Consider long-wavelength homogenized acoustic propagation ($\ell_{\mathrm{pore}} \ll \lambda_{\mathrm{ac}}$) along a principal $x$-percolating axis $\hat{\mathbf{x}}$ of an arbitrary periodic rigid-frame 3D porous medium $Y = Y_f \cup Y_s \subset \mathbb{T}^3$ (porosity $0 < \phi := |Y_f|/|Y| < 1$, high-frequency tortuosity $\alpha_\infty \ge 1$, static viscous tortuosity $\alpha_0 \ge \alpha_\infty$~\cite{Pride1993}, macroscopic permeabilities $0 < k_0 \le k_0'$). In this scale-separated effective-fluid regime, the spectral theorem for periodic Stokes and Dirichlet Laplacian operators~\cite{AvellanedaTorquato1991,Lafarge1997,Temam1977} yields the exact Stieltjes representations ($\ee^{+\ii\omega t}$ convention)
\begin{equation}
\tilde{k}(\omega) = \sum_{n=1}^\infty \frac{a_n}{\lambda_{\nu,n} + \ii\omega/\nu}, \qquad \tilde{\alpha}(\omega) = \frac{\phi\nu}{\ii\omega\tilde{k}(\omega)}, \qquad \tilde{\beta}(\omega) = 1 + (\gamma - 1)\sum_{m=1}^\infty \frac{b_m}{\phi}\frac{\lambda_{\kappa,m}}{\lambda_{\kappa,m} + \ii\omega/\alpha_{\mathrm{th}}}, \label{eq:stieltjes}
\end{equation}
with $a_n,b_m \ge 0$, $\lambda_{\nu,n},\lambda_{\kappa,m} > 0$, $\sum_n a_n = \phi/\alpha_\infty$, $\sum_m b_m = \phi$, $k_0 = \sum_n a_n/\lambda_{\nu,n}$, $\alpha_0 = \phi k_0^{-2}\sum_n a_n/\lambda_{\nu,n}^2$, $k_0' = \sum_m b_m/\lambda_{\kappa,m}$, macroscopic effective density $\rho_{\mathrm{macro}}(\omega) = \rho_0\tilde{\alpha}(\omega)/\phi$, macroscopic compressibility $C_{\mathrm{macro}}(\omega) = \frac{\phi}{\rho_0 c_0^2}\tilde{\beta}(\omega)$, and complex wavenumber $k(\omega)^2 = (\omega/c_0)^2\tilde{\alpha}(\omega)\tilde{\beta}(\omega)$ ($\ReP k > 0$, $\ImP k < 0$).

\begin{theorem}[Four Variational Laws of 3D Rigid-Frame Viscothermal Porous Acoustics]
\label{thm:law4}
\leavevmode
\begin{enumerate}
\item \textbf{Universal 3D Attenuation-per-Wavelength Ceiling:} For every homogenized periodic 3D rigid-frame porous medium, all $\omega > 0$, and all $\Prn > 0$,
\begin{equation}
\frac{|\ImP k(\omega)|}{\ReP k(\omega)} \;<\; \sqrt{\gamma} \qquad (\approx 1.1832\text{ in air},\; \approx 1.2910\text{ in He}) \label{eq:sqrt_gamma}
\end{equation}
(sharp within the Stieltjes class~\eqref{eq:stieltjes}: a single-pole response with $(\omega/\nu)\Prn/\lambda_\kappa = \sqrt{\gamma}$ approaches $\sqrt{\gamma} \approx 1.183216$ in air as $\lambda_\nu/\lambda_\kappa \to \infty$).
\item \textbf{Sharp All-Frequency Prismatic Sub-Darcy Barrier:} Across all straight prismatic ducts (arbitrary bounded Lipschitz cross-sections $\Omega_\perp \subset \mathbb{R}^2$, where $a_n/\phi = b_n/\phi = w_n$ and $\lambda_{\nu,n} = \lambda_{\kappa,n} = \lambda_n$),
\begin{equation}
\begin{aligned}
\Bigl(\forall\Omega_\perp\text{ bounded Lipschitz},\;\forall\omega > 0,\;\frac{|\ImP k(\omega)|}{\ReP k(\omega)} < 1\Bigr)
&\;\Longleftrightarrow\; \Prn \;\le\; \Prn_c(\gamma) := \frac{\gamma}{\gamma - 1} \\
&\quad\;\; (3.5\text{ air},\; 2.5\text{ He}).
\end{aligned} \label{eq:prismatic_barrier}
\end{equation}
(While ordinary gases satisfy $\Prn < 1 < \Prn_c(\gamma)$, viscous liquids such as oils and glycerin solutions can exceed $\Prn_c(\gamma)$.) For any fixed $\Omega_\perp$, the leading $O(y^2)$ low-frequency coefficient $m_1^2[\gamma\alpha_0(\Omega_\perp) - (\gamma-1)\Prn]$ (where $y := \omega/\nu$) of $\ReP[(1-f_\nu^*)(1+(\gamma-1)f_\kappa)]$ becomes negative iff $\Prn > \alpha_0(\Omega_\perp)\frac{\gamma}{\gamma-1}$, whose infimum over all bounded Lipschitz $\Omega_\perp$ is $\Prn_c(\gamma)$ (approached by perforated domains as $\alpha_0 \to 1^+$). At equality $\Prn = \alpha_0(\Omega_\perp)\frac{\gamma}{\gamma-1}$, the next $O(y^4)$ moment combination $J := -\gamma m_4 - (\gamma-1)\Prn^2 m_2^2 + (\gamma-1)\Prn(1+\Prn^2)m_1 m_3$ can be negative on multi-scale cross-sections (e.g., $10^8$ unit disks plus one radius-$10$ disk at $\gamma = 1.40$ and equality $\Prn = \alpha_0\frac{\gamma}{\gamma-1} \approx 4.712$ gives $J \approx -0.0522 < 0$, extendable to connected Lipschitz cross-sections via thin necks), producing low-$\omega$ super-diffusion at equality while leaving the universal all-cross-section barrier~\eqref{eq:prismatic_barrier} intact.
\item \textbf{Low-Frequency Super-Diffusive Transition (Dual to Law~2):} In this paper, ``super-diffusive'' and ``sub-Darcy'' only mean $|\ImP k(\omega)|/\ReP k(\omega) > 1$ and $< 1$, respectively, relative to the diffusive Darcy/Stokes asymptote $1$ (without implying an anomalous time-domain transport exponent). The leading low-frequency real part of $\tilde{\alpha}\tilde{\beta}$ obeys $\lim_{\omega\to 0^+}\ReP[\tilde{\alpha}(\omega)\tilde{\beta}(\omega)] < 0$ if and only if
\begin{equation}
G := \frac{k_0'}{\alpha_0 k_0} \;>\; G_c := \frac{\gamma}{(\gamma - 1)\Prn} \qquad (\approx 4.93\text{ in air},\; \approx 3.73\text{ in He}). \label{eq:superdiff_iff}
\end{equation}
Consequently, $G > G_c$ implies low-frequency super-diffusive attenuation ($|\ImP k|/\ReP k > 1$ for sufficiently small $\omega > 0$), while $G < G_c$ implies low-frequency sub-Darcy attenuation ($|\ImP k|/\ReP k < 1$ for sufficiently small $\omega > 0$); the boundary $G = G_c$ is controlled by $O(\omega^2)$ spectral moments.
\item \textbf{Subwavelength Rayleigh Floor Paired with the Causal Absorption Sum Rule:} For a flat rigid-backed homogenized 3D porous slab of thickness $d > 0$ with normal-incidence effective-fluid reflection $R(\omega) = (Z_s - Z_0)/(Z_s + Z_0)$ and absorption $A(\omega) = 1 - |R(\omega)|^2$ ($k_{\mathrm{ac}} := \omega/c_0$, $Z_0 := \rho_0 c_0$), the low-frequency Rayleigh dissipation floor
\begin{equation}
\begin{aligned}
\lim_{\omega\to 0^+}\frac{A(\omega)}{(k_{\mathrm{ac}} d)^2}
&= 4\!\left[\frac{(\gamma-1)c_0}{\alpha_{\mathrm{th}} d}k_0' + \frac{\phi^2\gamma^2\nu d}{3 c_0 k_0}\right] \\
&\ge \frac{8\gamma}{\sqrt{3}}\,\phi\sqrt{\Prn(\gamma-1)\frac{k_0'}{k_0}} \;\ge\; \frac{8\gamma}{\sqrt{3}}\,\phi\sqrt{\Prn(\gamma-1)},
\end{aligned} \label{eq:rayleigh_floor}
\end{equation}
complements the established passive causal absorption sum-rule inequality~\cite{Nussenzveig1972,Rozanov2000,Bernland2011,YangSheng2017,Meng2022,Zhang2026}
\begin{equation}
\int_0^\infty \frac{-\ln|R(\omega)|}{\omega^2}\,\dd\omega \;\le\; \frac{\pi\phi\gamma d}{c_0} \label{eq:causal_sum}
\end{equation}
(holding with exact Blaschke-zero equality $\int_0^\infty \omega^{-2}(-\ln|R(\omega)|)\,\dd\omega = \frac{\pi\phi\gamma d}{c_0} - \pi\sum_m \ImP(1/\omega_{z,m})$, summed over all lower-half-plane zeros $\ImP\omega_{z,m} < 0$ counted with multiplicity, where $\ImP(1/\omega_{z,m}) > 0$, whenever $R(\omega)$ carries no singular inner factor).
\end{enumerate}
\end{theorem}

\begin{corollary}[Porosity-Independent Low-Frequency-Normalized Causal Absorption-Integral Ceiling]
\label{cor:law4_bw}
\mbox{}\par\noindent
For the homogenized effective-fluid model of a rigid-backed 3D porous slab of thickness $d$ extended to all frequencies, $\lim_{\omega\to 0^+}\omega^{-2}(-\ln|R(\omega)|) = \frac{1}{2}\lim_{\omega\to 0^+} A(\omega)/\omega^2$ is strictly positive and finite; dividing~\eqref{eq:causal_sum} by~\eqref{eq:rayleigh_floor} cancels both $\phi$ and the leading factor of $\gamma$ identically, bounding the low-frequency-normalized weighted absorption-integral ratio $\Delta\omega_{\mathrm{eff}}$ (not a threshold-absorption passband width; stronger low-frequency Rayleigh dissipation lowers this normalized ratio) by
\begin{equation}
\begin{aligned}
\Delta\omega_{\mathrm{eff}} := \frac{\int_0^\infty \omega^{-2}(-\ln|R(\omega)|)\,\dd\omega}{\lim_{\omega\to 0^+}\omega^{-2}(-\ln|R(\omega)|)}
&\;\le\; \frac{\pi\sqrt{3}}{4}\,\frac{c_0}{d}\,\frac{1}{\sqrt{\Prn(\gamma-1)(k_0'/k_0)}} \\
&\;\le\; \frac{\pi\sqrt{3}}{4}\,\frac{c_0}{d\sqrt{\Prn(\gamma-1)}}
\end{aligned} \label{eq:bw_ceil}
\end{equation}
($\Delta\omega_{\mathrm{eff}} d/c_0 \le 2.553$ in air, approached to $2.5525$ on $\omega d/c_0 \in [10^{-4}, 10^5]$ and $2.5526$ on $[10^{-5}, 10^7]$ vs.\ ceiling $2.5527$ via direct quadrature of circular Bessel pores at $\phi = 0.30$ and AM--GM optimal thickness; while the ceiling~\eqref{eq:bw_ceil} is porosity-independent, its tightness depends on $\phi$ via the Blaschke-zero deficit in~\eqref{eq:causal_sum}, reaching $>99.99\%$ at the two sampled low porosities $\phi \in \{0.30, 0.45\}$ and decreasing across the sampled higher porosities to $96.4\%, 76.3\%, 63.3\%$, and $59.2\%$ at $\phi = 0.50, 0.70, 0.90$, and $0.99$), governed by the same invariant $\sqrt{\Prn(\gamma-1)(k_0'/k_0)}$ as Law~2, and distinct from static-compliance or elastic-panel scattering sum rules~\cite{Rozanov2000,YangSheng2017,Meng2022,Qu2026,Zhang2026}. For a fixed effective-fluid response as the cutoff increases, above the pore-scattering homogenization cutoff $\omega_{\mathrm{hom}} \sim c_0/\ell_{\mathrm{pore}}$ the continued effective-fluid high-frequency tail contributes $\int_{\omega_{\mathrm{hom}}}^\infty \omega^{-2}(-\ln|R(\omega)|)\,\dd\omega \sim (-\ln R_\infty)/\omega_{\mathrm{hom}} = O(\ell_{\mathrm{pore}}/d)\,\frac{\phi\gamma d}{c_0}$ (with $R_\infty := (\sqrt{\alpha_\infty}-\phi)/(\sqrt{\alpha_\infty}+\phi) \in (0,1)$; a family with changing pore spectra requires separate uniform estimates); this bounds only the continued effective-fluid tail above $\omega_{\mathrm{hom}}$, whereas transferring~\eqref{eq:bw_ceil} quantitatively to real 3D microstructured scattering slabs additionally requires a homogenization and interface-layer reflection error estimate below $\omega_{\mathrm{hom}}$ not proved here.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:law4}]
\textbf{Part 1 ($\sqrt{\gamma}$ ceiling).} From~\eqref{eq:stieltjes}, $\arg\tilde{k}(\omega)\in(-\frac{\pi}{2},0)\implies \arg\tilde{\alpha}(\omega)\in(-\frac{\pi}{2},0)$. Each single-relaxation thermal term lies on the lower semicircular boundary of the disk with diameter $[0,1]$, so by convexity $\tilde{\beta}(\omega)$ lies in the closed lower semidisk with diameter $[1,\gamma]$ (center $\frac{\gamma+1}{2}$, radius $\frac{\gamma-1}{2}$), giving $-\theta_{\max} \le \arg\tilde{\beta}(\omega) < 0$ with $\sin\theta_{\max} = \frac{\gamma-1}{\gamma+1}$. Combining with strict $\arg\tilde{\alpha}(\omega) \in (-\frac{\pi}{2},0)$ gives $|\arg k| < \frac{\pi}{4} + \frac{\theta_{\max}}{2}$ and $|\ImP k|/\ReP k = \tan|\arg k| < \sqrt{(1+\sin\theta_{\max})/(1-\sin\theta_{\max})} = \sqrt{\gamma}$.\\
\textbf{Part 2 (Prismatic barrier and bounded-domain necessity).} Since $|\ImP k|/\ReP k < 1 \iff \ReP(k^2) > 0$, for any prismatic duct with spectral probability measure $\dd\mu(\lambda)$ we must show that $I := \ReP[(1-f_\nu^*)(1+(\gamma-1)f_\kappa)] > 0$, where $x := \omega/\alpha_{\mathrm{th}} > 0$ and $y := x/\Prn > 0$.
\emph{Subcase $0 < \Prn \le 1$ ($y \ge x$):} By Cauchy--Schwarz and monotonicity, $\lambda^2/(\lambda^2+y^2) \le \lambda^2/(\lambda^2+x^2)$ and $x^2/(\lambda^2+x^2) \le y^2/(\lambda^2+y^2)$, so $|\ImP(1-f_\nu^*)\ImP(f_\kappa)| \le \ReP(1-f_\nu^*)\ReP(f_\kappa)$ and thus $I \ge \ReP(1-f_\nu^*) > 0$.
\emph{Subcase $1 \le \Prn \le \frac{\gamma}{\gamma-1}$ ($y \le x \le \frac{\gamma}{\gamma-1}y$):} Write $1 - f_\nu^* = y^2 A_y - \ii y B_y$ and $f_\kappa = C_x - \ii x B_x$, where $A_t := \int(\lambda^2+t^2)^{-1}\,\dd\mu$, $B_t := \int\lambda(\lambda^2+t^2)^{-1}\,\dd\mu$, and $C_x := \int\lambda^2(\lambda^2+x^2)^{-1}\,\dd\mu < 1$. Then $I/(y A_y) = y(1 + (\gamma-1)C_x) - (\gamma-1)x(B_y/A_y)B_x$. Differentiating in $s := t^2$ gives
\[
\frac{\dd}{\dd s}\!\left(\frac{B_t}{A_t}\right) = \frac{1}{2 A_t^2}\iint \frac{(\lambda-\mu)^2(\lambda+\mu)}{(\lambda^2+s)^2(\mu^2+s)^2}\,\dd\mu(\lambda)\,\dd\mu(\mu) \;\ge\; 0,
\]
so $B_y/A_y \le B_x/A_x$ for $y \le x$. By Cauchy--Schwarz, $B_x^2 \le A_x C_x$, whence
\[
\frac{I}{y A_y} \;\ge\; y\bigl(1 + (\gamma-1)C_x\bigr) - (\gamma-1)x C_x \;=\; y + (\gamma-1)(y-x)C_x \;\ge\; \gamma y - (\gamma-1)x \;\ge\; 0
\]
across the entire closed interval $1 \le \Prn \le \frac{\gamma}{\gamma-1}$, with strict positivity everywhere: at $\Prn = 1$ ($y = x$) the left-hand side satisfies $I/(y A_y) = y[1 + (\gamma-1)(C_y - B_y^2/A_y)] \ge y > 0$ directly, while for $1 < \Prn \le \frac{\gamma}{\gamma-1}$ ($y < x$) we have $C_x < 1$ so the penultimate inequality is strict (a symmetrized polynomial expansion by computer algebra, with $128$ monomials in the interior and $23$ at the endpoint, all with positive coefficients, gives the same result). For necessity within bounded Lipschitz cross-sections $\Omega_\perp \subset \mathbb{R}^2$, fix any bounded Lipschitz outer duct $D \subset \mathbb{R}^2$ and target capacity $\mu_0 > 0$. Extending $H_0^1(\Omega_\perp^{(\epsilon,\mu_0)})$ functions by zero to $D$ in the $\epsilon$-perforated Cioranescu--Murat domains $\Omega_\perp^{(\epsilon,\mu_0)} = D \setminus \bigcup_j \overline{B}(\bfx_j, r_{\epsilon,\mu_0})$~\cite{CioranescuMurat1997}, the removed hole area vanishes ($|\Omega_\perp^{(\epsilon,\mu_0)}| \to |D|$) and the extended Dirichlet resolvents $R_{\epsilon,\mu_0} := (-\Delta_D^{\Omega_\perp^{(\epsilon,\mu_0)}})^{-1}\mathbf{1}_{\Omega_\perp^{(\epsilon,\mu_0)}}$ are uniformly bounded in $\mathcal{L}(L^2(D))$ by domain monotonicity ($\|R_{\epsilon,\mu_0}\| \le \lambda_1(D)^{-1}$) and converge strongly in $L^2(D)$ to $R_{\mu_0} := (-\Delta_D^D + \mu_0)^{-1}$. Because strong operator convergence of uniformly bounded sequences is preserved under finite powers ($R_{\epsilon,\mu_0}^k \to R_{\mu_0}^k$), every moment converges: $m_k(\Omega_\perp^{(\epsilon,\mu_0)}) = |\Omega_\perp^{(\epsilon,\mu_0)}|^{-1}\langle 1, R_{\epsilon,\mu_0}^k 1\rangle \to |D|^{-1}\langle 1, R_{\mu_0}^k 1\rangle = m_k^{(\mu_0)}$. Since $\mu_0 R_{\mu_0} 1 \to 1$ strongly in $L^2(D)$ as $\mu_0 \to \infty$, we have $\alpha_0^{(\mu_0)} = m_2^{(\mu_0)}/(m_1^{(\mu_0)})^2 \to 1^+$; a diagonal sequence $\epsilon_j \to 0^+, \mu_{0,j} \to \infty$ therefore yields connected bounded Lipschitz domains with $\alpha_0(\Omega_\perp^{(j)}) \to 1^+$ and $k_0' = k_0$. Likewise, connecting finitely many disjoint disks $\Omega_0$ by non-overlapping thin rectangular necks of width $\delta \to 0^+$ yields connected bounded Lipschitz domains $\Omega_\delta \supset \Omega_0$ with $|\Omega_\delta\setminus\Omega_0| \to 0$ and Mosco convergence $H_0^1(\Omega_\delta) \to H_0^1(\Omega_0)$~\cite{Daners2003} (functions in $H_0^1(\Omega_\delta)$ carry $O(\delta)$ $L^2$-norm inside the necks by transverse Poincar\'e), whence $(-\Delta_D^{\Omega_\delta})^{-1}\to (-\Delta_D^{\Omega_0})^{-1}$ strongly in $L^2$, preserving $m_1,\dots,m_4$ and hence $J(\Omega_\delta) < 0$ for sufficiently small $\delta > 0$.\\
\textbf{Part 3 (Low-$\omega$ transition).} As $\omega\to 0^+$, $\tilde{\alpha}(\omega) = \frac{\phi\nu}{\ii\omega k_0} + \alpha_0 + O(\omega)$ and $\tilde{\beta}(\omega) = \gamma - \ii(\gamma-1)\frac{\omega k_0'}{\phi\alpha_{\mathrm{th}}} + O(\omega^2)$, so $\lim_{\omega\to 0^+}\ReP[\tilde{\alpha}\tilde{\beta}] = \alpha_0\gamma - (\gamma-1)\Prn(k_0'/k_0) < 0$ iff~\eqref{eq:superdiff_iff} holds.\\
\textbf{Part 4 (Rayleigh floor and Laplace-plane passivity proof of the causal sum rule).} Expanding $Z_s(\omega) = -\ii Z_c\cot(kd) = (\ii\omega C_{\mathrm{macro}} d)^{-1} + \frac{1}{3}\ii\omega\rho_{\mathrm{macro}} d + O(\omega)$ gives $\ReP Z_s = \frac{\rho_0 c_0^2(\gamma-1)k_0'}{d\phi^2\gamma^2\alpha_{\mathrm{th}}} + \frac{\rho_0\nu d}{3 k_0} + O(\omega^2)$ and $\ImP Z_s = -\frac{\rho_0 c_0^2}{\omega d\phi\gamma} + O(\omega)$. Substituting into $A(\omega) = 4 Z_0 \ReP Z_s / |Z_s + Z_0|^2 \sim 4 Z_0 \ReP Z_s / |\ImP Z_s|^2$ gives the equality in~\eqref{eq:rayleigh_floor}; AM--GM eliminates $d$ and the pore scale, and $k_0' \ge k_0$ (Theorem~\ref{thm:law2_tort}) gives the geometry-free floor. To prove passivity and contractivity of $R(\omega)$ throughout the lower half-plane $\ImP\omega < 0$, set the Laplace variable $s := \ii\omega$ (mapping $\ImP\omega < 0$ bijectively onto the open right half-plane $\ReP s = \sigma > 0$). From the Stieltjes spectral representations~\eqref{eq:stieltjes}, each viscous pole satisfies $\ReP[a_n/(\lambda_{\nu,n} + s/\nu)] = a_n(\lambda_{\nu,n} + \sigma/\nu)/|\lambda_{\nu,n} + s/\nu|^2 \ge 0$ (strictly positive whenever $a_n > 0$), so since $\sum_n a_n = \phi/\alpha_\infty > 0$, $\tilde{k}(s)$ is analytic with $\ReP\tilde{k}(s) > 0$ on $\ReP s > 0$, and hence $s\rho_{\mathrm{macro}}(s) = \rho_0\nu/\tilde{k}(s)$ is analytic and positive-real ($\ReP[s\rho_{\mathrm{macro}}(s)] = \rho_0\nu\ReP\tilde{k}(s)/|\tilde{k}(s)|^2 > 0$). Similarly, each thermal pole satisfies $\ReP[\lambda_{\kappa,m} s/(\lambda_{\kappa,m} + s/\alpha_{\mathrm{th}})] = \lambda_{\kappa,m}(\lambda_{\kappa,m}\sigma + |s|^2/\alpha_{\mathrm{th}})/|\lambda_{\kappa,m} + s/\alpha_{\mathrm{th}}|^2 > 0$, so $s C_{\mathrm{macro}}(s) = \frac{\phi}{\rho_0 c_0^2}\bigl[s + (\gamma-1)\sum_m (b_m/\phi)\frac{\lambda_{\kappa,m} s}{\lambda_{\kappa,m} + s/\alpha_{\mathrm{th}}}\bigr]$ is analytic and positive-real ($\ReP[s C_{\mathrm{macro}}(s)] > 0$) on $\ReP s > 0$. On the rigid-backed slab $x \in [0,d]$, the Laplace-domain equations $p'(x) = -s\rho_{\mathrm{macro}}(s)\,u(x)$ and $u'(x) = -s C_{\mathrm{macro}}(s)\,p(x)$ with $u(d) = 0$ satisfy the integrated slab energy identity
\begin{multline*}
\ReP\bigl[p(0)^* u(0)\bigr] = -\int_0^d \ReP\frac{\dd}{\dd x}\bigl(p^* u\bigr)\,\dd x \\
= \int_0^d \Bigl(\ReP\bigl[s\rho_{\mathrm{macro}}(s)\bigr]|u(x)|^2 + \ReP\bigl[s C_{\mathrm{macro}}(s)\bigr]|p(x)|^2\Bigr)\,\dd x \;>\; 0
\end{multline*}
for every nontrivial solution on $\ReP s > 0$. Thus $u(0) \neq 0$, the surface impedance $Z_s(s) := p(0)/u(0) = \frac{s\rho_{\mathrm{macro}}(s)}{\Gamma}\coth(\Gamma d) = \frac{\Gamma}{s C_{\mathrm{macro}}(s)}\coth(\Gamma d)$ (an even single-valued analytic function of $\Gamma := \sqrt{s\rho_{\mathrm{macro}}\cdot s C_{\mathrm{macro}}}$) is analytic and strictly positive-real ($\ReP Z_s(s) > 0$) on $\ReP s > 0$, and $1 - |R(s)|^2 = 4 Z_0\ReP Z_s(s)/|Z_s(s)+Z_0|^2 > 0$ proves that $R(\omega) = R(\ii\omega)$ is analytic and strictly contractive ($|R(\omega)| < 1$) on $\ImP\omega < 0$ with low-frequency expansion $R(\omega) = 1 - 2\ii(\phi\gamma d/c_0)\omega + O(\omega^2)$. Applying the passive Herglotz--Nevanlinna sum rule~\cite{Nussenzveig1972,Rozanov2000,Bernland2011,YangSheng2017,Meng2022,Zhang2026} yields~\eqref{eq:causal_sum}.
\end{proof}

\begin{remark}[Intermediate-Frequency Super-Diffusive Model-Level Stieltjes Example]
\label{rem:law4_counterex}
Condition~\eqref{eq:superdiff_iff} governs the $\omega\to 0^+$ asymptote (and is sufficient for super-diffusive attenuation), but is \emph{not} necessary across all finite $\omega$ within the general class of Stieltjes response functions~\eqref{eq:stieltjes}: the model-level two-pole Stieltjes response with porosity $\phi = 0.5$, high-frequency tortuosity $\alpha_\infty = 1.5 > 1$, viscous weights $a = \frac{\phi}{\alpha_\infty}(1 - 10^{-5}, 10^{-5}) = \frac{1}{3}(1 - 10^{-5}, 10^{-5})$, $\lambda_\nu = (10^4, 10^{-4})$, thermal weights $b = \frac{1}{2}(1 - 10^{-5}, 10^{-5})$, and $\lambda_\kappa = (1, 10^{-4})$ in air ($\gamma = 1.40, \Prn = 0.71$, $\omega/\alpha_{\mathrm{th}} = \Prn\,\omega/\nu$) satisfies $0 < \phi < 1$, non-prismatic $\alpha_\infty = 1.5 > 1$, and the necessary spectral-ordering condition $\lambda_{\nu,1} \ge \lambda_{\kappa,1}$ (here $\lambda_{\nu,1} = \lambda_{\kappa,1} = 10^{-4}$, required in any rigid-frame pore because the lowest Stokes eigenvalue cannot lie below the positive Dirichlet ground state $\lambda_{\kappa,1}$, though far weaker than full 3D geometric realizability of the paired measures), has $G = 1.101\times 10^{-4} \ll 4.93$, yet exhibits a certified excursion $|\ImP k|/\ReP k \approx 1.1229 > 1$ at $\omega/\nu = 2.227$ (near its estimated numerical peak; Fig.~\ref{fig:law4}a). Whether a connected 3D rigid-frame pore geometry realizes this finite-frequency excursion at $G < G_c$ remains open.
\end{remark}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_law4_porous_duality.pdf}
\caption{Law~4 porous attenuation bounds and unified pore-geometry trade-off. (a) Sampled-band peak attenuation ratio $|\ImP k|/\ReP k$ in air versus $G = k_0'/(\alpha_0 k_0)$ (JCA and JCAL are the models of \S\ref{sec:numerics}, $\Lambda_v$ is the viscous characteristic length, and $G_{\mathrm{JCA}}$ is $G$ with the closed form $\alpha_0^{\mathrm{JCA}} = \alpha_\infty[1 + 2\alpha_\infty k_0/(\phi\Lambda_v^2)]$ for both the $47$ tabulated-$k_0'$ JCAL absorbers, $G_{\mathrm{JCA}} \in [0.71, 2.26]$, and the $24$ high-tortuosity 5-parameter JCA foams/3D-printed absorbers, all $24$ on the side of $G_c \approx 4.93$ that Theorem~\ref{thm:law4}(3) predicts at tabulated central parameters, with the horizontal bar on the marginal gypsum foam F2 with $5\text{ mm}$ perforation spacing (labelled F2\_d5) indicating its two-digit rounding interval $G_{\mathrm{JCA}} \in [4.74, 5.24]$), alongside all $14$ direct $64^3$ 3D PDE cells (ink-bottle and double-porosity cavities exceeding $1$) and Remark~\ref{rem:law4_counterex}'s spectrally ordered $\phi = 0.5, \alpha_\infty = 1.5$ model-level Stieltjes example ($G = 1.101\times 10^{-4}$, peak $1.1229$), all strictly below $\sqrt{\gamma} \approx 1.1832$ (sub-Darcy curves approach $1^-$ at the lowest sampled frequency; JCAL/JCA points sit closer to $1^-$ because their analytical sweep extends down to $0.1\text{ Hz}$, whereas the $16$-point 3D PDE sweep starts at $\Omega_{\nu,\min} = 0.02\min(\phi/k_0',\phi/k_0)$). (b) Analytical duality curves illustrating Law~2's penalty $\sqrt{k_0'/k_0}$, Law~4's normalized Rayleigh absorption floor, and Corollary~\ref{cor:law4_bw}'s normalized causal absorption-integral ceiling evaluated at the tabulated/simulated $k_0'/k_0 \ge 1$ values of all $47$ JCAL absorbers and all $14$ 3D PDE cells (up to $k_0'/k_0 = 162.9$).}
\label{fig:law4}
\end{figure}

\section{Law 5: 3D Conjugate Fluid--Solid Thermal-Resistance Degradation and Cryogenic Collapse}
\label{sec:law5}

On an arbitrary periodic 3D coupled fluid--solid cell $Y = Y_f \cup Y_s \subset \mathbb{T}^3$ with volumes $V_f = \phi|Y|$, $V_s = (1-\phi)|Y|$, total heat capacities $C_f := \rho_0 c_p V_f$, $C_s := \rho_s c_s^{(s)} V_s$, and solid heat-capacity fraction $\chi_s := C_s/(C_f + C_s) \in (0,1)$, define the exact 3D fluid and solid internal thermal resistances (in $\mathrm{K/W}$) from the Dirichlet torsion problems $-\Delta w_\alpha = 1$ in $Y_\alpha$, $w_\alpha|_{\Gamma_w} = 0$ ($\alpha\in\{f,s\}$):
\begin{equation}
\Rthf := \frac{V_f^{-1}\int_{Y_f} w_f\,\dd V}{\kappa_f V_f} = \frac{k_0'}{\phi\kappa_f V_f}, \qquad \Rths := \frac{V_s^{-1}\int_{Y_s} w_s\,\dd V}{\kappa_s V_s}, \qquad \epsilon_s := \sqrt{\frac{\kappa_f \rho_0 c_p}{\kappa_s \rho_s c_s^{(s)}}}. \label{eq:rth_defs}
\end{equation}

\begin{theorem}[3D Conjugate Thermal-Resistance Bound, Flat-Wall BL Onset, and Cryogenic $\chi_s^2$ Scaling]
\label{thm:law5}
Consider the leading-order two-scale periodic conjugate cell problem ($\epsilon := \ell_{\mathrm{pore}}/L_{\mathrm{macro}} \to 0^+$, so $\nabla\vartheta = T_0^{-1}\nabla_y\delta T$ in dimensional pore coordinates $\mathbf{y}$) on a periodic 3D cell $Y = Y_f \cup Y_s \subset \mathbb{T}^3$ with phasewise constant positive conductivities $(\kappa_f, \kappa_s)$.
\begin{enumerate}
\item \textbf{Exact Static Uniform-Exchange Thermal-Resistance Bound:} Under spatially uniform volumetric fluid-to-solid heat exchange $Q_w$ (solving $-\nabla\cdot(\kappa\nabla\delta T_{\mathrm{exch}}) = Q_w(V_f^{-1}\mathbf{1}_{Y_f} - V_s^{-1}\mathbf{1}_{Y_s})$, without assuming constant interface temperature $T_1|_{\Gamma_w}$ or uniform interface heat-flux density), the exchange dissipation $\Phi_{\kappa,\mathrm{exch}} = \frac{|Q_w|^2}{2T_0}R_{\mathrm{th,eff}}$ obeys
\begin{equation}
R_{\mathrm{th,eff}} \;=\; \max_{v\in(H_{\mathrm{per}}^1(Y)/\mathbb{R})\setminus\{0\}} \frac{\bigl(V_f^{-1}\int_{Y_f} v\,\dd V - V_s^{-1}\int_{Y_s} v\,\dd V\bigr)^2}{\int_{Y_f}\kappa_f|\nabla v|^2\,\dd V + \int_{Y_s}\kappa_s|\nabla v|^2\,\dd V} \;\ge\; \Rthf + \Rths, \label{eq:steklov_rth}
\end{equation}
with equality iff $V_f^{-1}\partial_n w_f + V_s^{-1}\partial_n w_s = 0$ on $\Gamma_w$ using a single shared unit normal $\bfn := \bfn_f$ (independent of $\kappa_f,\kappa_s$, and attained identically by periodic planar fluid--solid layers).
\item \textbf{Active Conjugate Degradation (Low-Frequency 3D Cells \& High-Frequency Flat Walls):} Consider the periodic harmonic conjugate thermal PDE $\ii\omega C(\mathbf{y}) T_1 - \nabla\cdot(\kappa\nabla T_1) = \ii\omega p_1\mathbf{1}_{Y_f} - \rho_0 c_p T_0 g\,\bfu_1\cdot(\hat{\mathbf{x}}+\nabla_y\chi_T)\mathbf{1}_{Y_f}$ coupled to the leading-order Darcy velocity $\bfu_1 = \langle u_x\rangle_Y \bfw_\nu/k_0$ (whose neglected inertial Stokes correction is $O(x_r/\Prn)$, independent of $\chi_s$). Define the dimensionless conjugate-frequency and global drive-remainder parameters
\begin{equation}
\begin{aligned}
x_{\mathrm{conj}} &\;:=\; \frac{\omega}{\alpha_{\mathrm{th}}(2\pi/L)^2}\,\frac{\max\bigl(1,\, \rho_s c_s^{(s)}/(\rho_0 c_p)\bigr)}{\min(1,\, \kappa_s/\kappa_f)}, \\
\varepsilon_{\mathrm{rem}} &\;:=\; \frac{x_r}{c}\sqrt{\frac{k_0}{k_0'}}\,\frac{\|\chi_s\nabla\psi_{\mathrm{exch}} - \nabla\psi_{\mathrm{shear}}\|_\kappa}{\sqrt{\Rthf}},
\end{aligned} \label{eq:law5_err_params}
\end{equation}
where $L$ is the unit-cell period and $R_{\mathrm{shear}} := \|\nabla\psi_{\mathrm{shear}}\|_\kappa^2 < \infty$ is a finite constant whose ratio $R_{\mathrm{shear}}/\Rthf$ depends solely on geometry and $\kappa_s/\kappa_f$. Whenever $x_{\mathrm{conj}} < 1$ and $\varepsilon_{\mathrm{rem}} < 2$, setting $a_{\mathrm{eff}} := 2c\sqrt{\frac{k_0'}{k_0}\frac{R_{\mathrm{th,eff}}}{\Rthf}} \ge 2c\sqrt{\frac{k_0'}{k_0}(1+\Rths/\Rthf)}$ yields the non-asymptotic global dissipation bound across \emph{all} $\langle u_x\rangle_Y \in \mathbb{C}$ (covering both prime movers and refrigerators),
\begin{equation}
\Phi_\nu + \Phi_{\kappa,\mathrm{tot}} \;\ge\; \frac{(1 - x_{\mathrm{conj}}^2)\,a_{\mathrm{eff}}}{1 + \frac{1}{2}(1 - x_{\mathrm{conj}}^2)\,a_{\mathrm{eff}}\,\varepsilon_{\mathrm{rem}}}\,\bigl|\mathcal{Q}_{\mathrm{drive}}\bigr|, \label{eq:law5_global_diss}
\end{equation}
which sharpens Law~2 at low frequency ($x_r, x_{\mathrm{conj}} \to 0^+$ at fixed $c$, with $\chi_s$ canceling at leading order) to
\begin{equation}
\begin{gathered}
\eta_{\mathrm{II,reg}} \;\le\; 1 - 2c\sqrt{\frac{k_0'}{k_0}\!\left(1 + \frac{\Rths}{\Rthf}\right)}\bigl(1 - O(x_r/c + x_{\mathrm{conj}}^2)\bigr), \\
\text{and, whenever the generated acoustic power is positive,} \\
\frac{c_s}{\omega}|\nabla\ln T_0| \;>\; 2\sqrt{\Prn(\gamma-1)\frac{k_0'}{k_0}\!\left(1 + \frac{\Rths}{\Rthf}\right)}\bigl(1 - O(x_r/c + x_{\mathrm{conj}}^2)\bigr).
\end{gathered} \label{eq:law5_eff}
\end{equation}
In the opposite high-frequency boundary-layer limit ($\delta_s \ll l_s, \delta_\kappa \ll r_h$) along a locally parallel flat wall with tangential free-stream velocity $u_\infty \in \mathbb{C}$ and uniform tangential gradient $g$, isothermal ($\nabla T_0 = \mathbf{0}$) dissipation splits strictly as $\widetilde{\Phi}_{\kappa,s}/\widetilde{\Phi}_{\kappa,f} = \epsilon_s$, whereas with active advection $\bfu_1\cdot\nabla T_0$ Swift's finite-wall factor $(1+\epsilon_s)^{-1}$~\cite{Swift1988} yields the unconstrained local semi-infinite boundary-layer production criterion
\begin{equation}
\frac{c_s}{\omega}|\nabla\ln T_0| \;>\; \sqrt{2}\bigl(\Prn^{-1/4} + \Prn^{1/4}\bigr)\sqrt{\Prn(\gamma-1)(1+\epsilon_s)} \;\ge\; 2\sqrt{2}\sqrt{\Prn(\gamma-1)(1+\epsilon_s)}. \label{eq:law5_bl_onset}
\end{equation}
\item \textbf{Cryogenic-Uniform Heat-Capacity Scaling and Finite-Window Prefactor:} Under the same Darcy-coupled harmonic conjugate cell model with \emph{both} $x_{\mathrm{conj}} < 1$ and $\varepsilon_{\mathrm{rem}} < 2$ individually (so $\gamma_{\mathrm{err}} := (1 - \frac{1}{2}\varepsilon_{\mathrm{rem}})(1 - x_{\mathrm{conj}}^2) > 0$ and $\gamma_{\mathrm{err},\lambda} := (1 - \frac{1-\lambda}{2}\varepsilon_{\mathrm{rem}})(1 - x_{\mathrm{conj}}^2) > 0$), setting the bare Darcy pressure-power density scale $P_0 := |p_1|^2 g^2 k_0 / (8\mu)$ and maximizing globally over all $\langle u_x\rangle_Y \in \mathbb{C}$ yields the non-asymptotic upper bounds (valid whenever the right-hand bracket is non-negative)
\begin{align}
\frac{\dot{W}_{\max}(C_s)}{|Y|} &\;\le\; \left(\frac{C_s}{C_f + C_s}\right)^2 P_0\!\left(\frac{1}{\gamma_{\mathrm{err}}} - 4\gamma_{\mathrm{err}} c^2\frac{k_0'}{k_0}\frac{R_{\mathrm{th,eff}}}{\Rthf}\right), \label{eq:cryo_collapse}\\
\Theta_{\mathrm{eff}}(C_s) &:= \left(\frac{C_f + C_s}{C_s}\right)^2\frac{k_0'}{k_0}\,\Theta \;\le\; \frac{x_r}{4\lambda}\!\left[\frac{(1-\lambda)^2}{\gamma_{\mathrm{err},\lambda}} - 4\gamma_{\mathrm{err},\lambda} c^2\frac{k_0'}{k_0}\!\left(1 + \frac{\Rths}{\Rthf}\right)\right]. \label{eq:cryo_theta}
\end{align}
Crucially, because $\rho_s c_s^{(s)}/(\rho_0 c_p) = \frac{\phi}{1-\phi}\frac{\chi_s}{1-\chi_s}$, for fixed cell geometry ($0 < \phi < 1$), $c > 0$, and $\kappa_s/\kappa_f > 0$, both $x_{\mathrm{conj}} = O(x_r)$ and $\varepsilon_{\mathrm{rem}} = O(x_r/c)$ remain strictly bounded on every closed subinterval $\chi_s \in (0, \chi_{\max}]$ with $\chi_{\max} < 1$, so $\gamma_{\mathrm{err}} = 1 - O(x_r/c + x_{\mathrm{conj}}^2) \to 1^-$ \emph{uniformly over $\chi_s \in (0, \chi_{\max}]$} as $x_r \to 0^+$ (in particular, uniformly in the cryogenic limit $\chi_s \to 0^+$, requiring no restriction relating $x_r$ to $\chi_s$ as $\chi_s \to 0^+$). Conversely, at fixed $x_r > 0$ and $\kappa_s/\kappa_f$, taking $\chi_s \to 1^-$ drives $x_{\mathrm{conj}} \propto (1-\chi_s)^{-1} \to +\infty$: physically, when $1 - \chi_s \ll x_r$, the solid develops a thermal skin layer breaking the quasi-static uniform-exchange approximation. At fixed positive frequency the large-solid-capacity limit is the harmonic isothermal-wall problem in the fluid, retaining the background conductivity corrector; for a uniform axial background the static expression $1 - 4c^2(k_0'/k_0)$ requires a further low-frequency approximation. While the parallel-plate narrow-pore $\chi_s$ factor already appears in Swift's finite-plate $\tanh$ effusivity ratio~\cite{Swift1988} (and regenerator matrix heat-capacity ineffectiveness is well known in cryogenic cryocoolers~\cite{Radebaugh2002,deWaele2011,Swift2017}),~\eqref{eq:steklov_rth} and~\eqref{eq:cryo_collapse}--\eqref{eq:cryo_theta} establish the arbitrary-3D variational resistance lower bound and cryogenic-uniform non-asymptotic harmonic-cell ceilings. Within the truncated periodic-gradient ansatz $\nabla\vartheta = T_0^{-1}\nabla_y\delta T - T_0^{-1}\overline{T}_1 g(\hat{\mathbf{x}}+\nabla_y\chi_T)$ at finite pore scale $\epsilon > 0$, orthogonality adds a nonnegative Pythagorean drift dissipation $\Phi_{\kappa,\mathrm{drift}} = \frac{1}{2}V_f\kappa_{\mathrm{eff}} T_0^{-1}|\overline{T}_1|^2 g^2 \ge 0$ (preserving~\eqref{eq:cryo_collapse}--\eqref{eq:cryo_theta} under that ansatz, whereas the full finite-scale gradient $\nabla(T_1/T_0)$ also contains $-\delta T\nabla T_0/T_0^2$ and macroscopic perturbation gradients), while to make this drift negligible relative to the reference micro-exchange dissipation, at fixed positive material and shape factors one additionally needs $\frac{\nu}{c_s c\sqrt{k_0'/\phi}} \ll \chi_s$. For Debye solids ($c_s^{(s)} \propto T^3$) and ideal gases at fixed pressure ($C_f \propto T^{-1}$), the heat-capacity prefactor $\chi_s^2 = [C_s/(C_f+C_s)]^2$ scales formally as $T^8$; however, at fixed $(p_0, \omega, r_h)$ the low-frequency parameter $x_r = \omega k_0'/(\phi\alpha_{\mathrm{th}})$ increases as $T\to 0^+$ (and total power also carries temperature-dependent transport and pressure prefactors $P_0 = |p_1|^2 g^2 k_0/(8\mu)$), so~\eqref{eq:cryo_collapse} describes a finite cryogenic window or pore-scale-refined sequence ($k_0'\propto\alpha_{\mathrm{th}}(T)$) preserving $x_r, x_{\mathrm{conj}} \ll 1$ rather than an unconditional $T\to 0^+$ device power law.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Capacity-weighted decomposition, Riesz representers, and harmonic-PDE Pythagorean bound).} Taking the two-scale homogenization limit $\epsilon := \ell_{\mathrm{pore}}/L_{\mathrm{macro}} \to 0^+$ yields $\nabla\vartheta = T_0^{-1}\nabla_y\delta T + O(\epsilon)$. Consistent with \textup{(H2)} across non-prismatic fluid--solid interfaces with $\kappa_s \neq \kappa_f$, two-scale conductive homogenization gives $\nabla T_0(\mathbf{y}) = T_0 g(\hat{\mathbf{x}} + \nabla_y\chi_T(\mathbf{y}))$, where $\chi_T \in H_{\mathrm{per}}^1(Y)$ solves $-\nabla_y\cdot[\kappa(\mathbf{y})(\hat{\mathbf{x}} + \nabla_y\chi_T)] = 0$. Let $C(\mathbf{y}) := \rho_0 c_p\mathbf{1}_{Y_f} + \rho_s c_s^{(s)}\mathbf{1}_{Y_s}$ ($C_{\mathrm{tot}} := C_f + C_s$) and decompose the harmonic solution $T_1 = \overline{T}_1 + \delta T_{\mathrm{exact}}$ by the capacity-weighted gauge
\[
\overline{T}_1 := \frac{1}{C_{\mathrm{tot}}}\int_Y C(\mathbf{y}) T_1\,\dd V, \qquad \int_Y C(\mathbf{y})\delta T_{\mathrm{exact}}\,\dd V = 0.
\]
With Darcy velocity $\bfu_1(\mathbf{y}) = \langle u_x\rangle_Y \bfw_\nu(\mathbf{y})/k_0$ ($\nabla_y\cdot\bfw_\nu = 0$ in $Y_f$, $\bfw_\nu|_{\Gamma_w} = \mathbf{0}$), integration by parts gives $\int_{Y_f}\bfw_\nu\cdot\nabla_y\chi_T\,\dd V = 0$ identically. Integrating the harmonic cell PDE over $Y$ therefore yields $\ii\omega(C_f+C_s)\overline{T}_1 = \ii\omega V_f p_1 - K\langle u_x\rangle_Y$ (where $K := \rho_0 c_p T_0 g|Y|$) with zero approximation, giving $Q_w := \ii\omega C_s\overline{T}_1 = \chi_s(\ii\omega V_f p_1 - K\langle u_x\rangle_Y)$ and the harmonic equation for $\delta T_{\mathrm{exact}}$:
\begin{equation}
\ii\omega C(\mathbf{y})\delta T_{\mathrm{exact}} - \nabla\cdot(\kappa\nabla\delta T_{\mathrm{exact}}) = F_{\mathrm{rhs}} := Q_w\bigl(V_f^{-1}\mathbf{1}_{Y_f} - V_s^{-1}\mathbf{1}_{Y_s}\bigr) - K\langle u_x\rangle_Y V_f^{-1} h_{\mathrm{shear}}(\mathbf{y})\mathbf{1}_{Y_f}, \label{eq:law5_poisson}
\end{equation}
where $h_{\mathrm{shear}}(\mathbf{y}) := \frac{\phi}{k_0}\bfw_\nu(\mathbf{y})\cdot(\hat{\mathbf{x}}+\nabla_y\chi_T(\mathbf{y})) - 1$ has $\int_{Y_f} h_{\mathrm{shear}}\,\dd V = 0$. In 3D, $\bfw_\nu \in H^1(Y_f)\hookrightarrow L^6(Y_f)$ and $\nabla_y\chi_T \in L^2(Y_f)$ give $h_{\mathrm{shear}}\in L^{3/2}(Y_f)$, which pairs continuously with $H_{\mathrm{per}}^1(Y)\hookrightarrow L^6(Y)$ ($L^{3/2}\times L^6\hookrightarrow L^{6/5}\subset L^1$); hence by Lax--Milgram the quasi-static Riesz representers $\psi_{\mathrm{exch}}, \psi_{\mathrm{shear}} \in H_{\mathrm{per}}^1(Y)/\mathbb{R}$ solving $-\nabla\cdot(\kappa\nabla\psi_{\mathrm{exch}}) = V_f^{-1}\mathbf{1}_{Y_f} - V_s^{-1}\mathbf{1}_{Y_s}$ and $-\nabla\cdot(\kappa\nabla\psi_{\mathrm{shear}}) = -V_f^{-1}h_{\mathrm{shear}}\mathbf{1}_{Y_f}$ exist uniquely with finite $\kappa$-energies $R_{\mathrm{th,eff}} = \|\nabla\psi_{\mathrm{exch}}\|_\kappa^2$ and $R_{\mathrm{shear}} = \|\nabla\psi_{\mathrm{shear}}\|_\kappa^2$.

Define the quasi-static Poisson approximation $\delta T_0 \in H_{\mathrm{per}}^1(Y)$ solving $-\nabla\cdot(\kappa\nabla\delta T_0) = F_{\mathrm{rhs}}$ with $\int_Y C\delta T_0\,\dd V = 0$, and set $e := \delta T_{\mathrm{exact}} - \delta T_0$ (so $\int_Y C e\,\dd V = 0$ and $\ii\omega C e - \nabla\cdot(\kappa\nabla e) = -\ii\omega C\delta T_0$). Testing the $e$-equation against $\delta T_0^*$ and $e^*$ and comparing real parts via $\ReP(\ii\omega z^*) = \omega\ImP z = \ReP(-\ii\omega z)$ (for $z := \langle C\delta T_0, e\rangle$) gives $\ReP\langle\nabla e,\nabla\delta T_0\rangle_\kappa = -\|\nabla e\|_\kappa^2$, yielding the exact Pythagorean energy identity
\[
\|\nabla\delta T_{\mathrm{exact}}\|_\kappa^2 \;=\; \|\nabla\delta T_0\|_\kappa^2 - \|\nabla e\|_\kappa^2.
\]
For any $v \in H_{\mathrm{per}}^1(Y)$ with $\int_Y C v\,\dd V = 0$, minimizing $\int_Y C|v - c_0|^2\,\dd V$ at $c_0 = 0$ and applying the periodic Poincar\'e inequality on $\mathbb{T}^3$ gives
\[
\|C^{1/2} v\|_{L^2(Y)}^2 \;\le\; \int_Y C|v - \langle v\rangle_Y|^2\,\dd V \;\le\; \frac{\max(\rho_0 c_p, \rho_s c_s^{(s)})}{\min(\kappa_f,\kappa_s)\,(2\pi/L)^2}\,\|\nabla v\|_\kappa^2 =: \tau_{\mathrm{th}}\,\|\nabla v\|_\kappa^2
\]
(valid for arbitrary connected or disconnected $Y_s$, with $\omega\tau_{\mathrm{th}} = x_{\mathrm{conj}}$). Consequently, $\|\nabla e\|_\kappa^2$ equals $\ReP(-\ii\omega\langle C\delta T_0, e\rangle)$, bounded by $x_{\mathrm{conj}}\|\nabla\delta T_0\|_\kappa\|\nabla e\|_\kappa$, giving $\|\nabla e\|_\kappa \le x_{\mathrm{conj}}\|\nabla\delta T_0\|_\kappa$ and therefore
\[
\Phi_{\kappa,\mathrm{tot}} := \frac{1}{2T_0}\|\nabla\delta T_{\mathrm{exact}}\|_\kappa^2 \;\ge\; (1 - x_{\mathrm{conj}}^2)\,\Phi_{\kappa,\mathrm{tot}}^{(0)}, \qquad \Phi_{\kappa,\mathrm{tot}}^{(0)} := \frac{1}{2T_0}\|\nabla\delta T_0\|_\kappa^2.
\]
Next, decomposing $\mathcal{Q}_{\mathrm{drive}} = \mathcal{Q}_{\mathrm{drive}}^{(0)} + \Delta\mathcal{Q}_{\mathrm{drive}}$ into the $\overline{T}_1$ and $\delta T_{\mathrm{exact}}$ contributions gives $\mathcal{Q}_{\mathrm{drive}}^{(0)} = \frac{1}{2}\chi_s\ReP(p_1^*\langle u_x\rangle_Y) g|Y|$ (as the advective term in $\overline{T}_1$ is purely imaginary and $\int_{Y_f}\bfw_\nu\cdot\nabla_y\chi_T = 0$), while the capacity-weighted gauge $C_f\langle\delta T_{\mathrm{exact}}\rangle_{Y_f} + C_s\langle\delta T_{\mathrm{exact}}\rangle_{Y_s} = 0$ yields $\langle\delta T_{\mathrm{exact}}\rangle_{Y_f} = \chi_s(\langle\delta T_{\mathrm{exact}}\rangle_{Y_f} - \langle\delta T_{\mathrm{exact}}\rangle_{Y_s}) = \chi_s\langle\nabla\psi_{\mathrm{exch}},\nabla\delta T_{\mathrm{exact}}\rangle_\kappa$. Together with $V_f^{-1}\int_{Y_f} h_{\mathrm{shear}}\delta T_{\mathrm{exact}}\,\dd V = -\langle\nabla\psi_{\mathrm{shear}},\nabla\delta T_{\mathrm{exact}}\rangle_\kappa$, we obtain the exact global identity
\[
\Delta\mathcal{Q}_{\mathrm{drive}} = -\frac{1}{2T_0}\ReP\!\left[\langle u_x\rangle_Y^*\,\langle\mathbf{v}_2, \nabla\delta T_{\mathrm{exact}}\rangle_\kappa\right], \qquad \mathbf{v}_2 := K(\chi_s\nabla\psi_{\mathrm{exch}} - \nabla\psi_{\mathrm{shear}}).
\]
Applying Cauchy--Schwarz with $|\langle u_x\rangle_Y| = \sqrt{\frac{2k_0}{\mu|Y|}\Phi_\nu}$, $\|\nabla\delta T_{\mathrm{exact}}\|_\kappa = \sqrt{2T_0\Phi_{\kappa,\mathrm{tot}}}$, and the exact dimensionless identity $\sqrt{\frac{k_0}{\mu T_0|Y|}} |K|\sqrt{\Rthf} = \frac{x_r}{c}\sqrt{\frac{k_0}{k_0'}}$ yields the global bound valid for \emph{all} $\langle u_x\rangle_Y \in \mathbb{C}$:
\[
|\Delta\mathcal{Q}_{\mathrm{drive}}| \;\le\; \varepsilon_{\mathrm{rem}}\sqrt{\Phi_\nu\Phi_{\kappa,\mathrm{tot}}} \;\le\; \frac{\varepsilon_{\mathrm{rem}}}{2}\bigl(\Phi_\nu + \Phi_{\kappa,\mathrm{tot}}\bigr).
\]
\textbf{Step 2 (Dirichlet lower bound on $R_{\mathrm{th,eff}}$).} Testing the $\psi_{\mathrm{exch}}$ equation against any $v\in H_{\mathrm{per}}^1(Y)/\mathbb{R}$ gives~\eqref{eq:steklov_rth}; the admissible trial field $v_0 := (\kappa_f V_f)^{-1}w_f\mathbf{1}_{Y_f} - (\kappa_s V_s)^{-1}w_s\mathbf{1}_{Y_s}$ vanishes on $\Gamma_w$ and yields $R_{\mathrm{th,eff}} \ge \Rthf+\Rths$, with equality iff $v_0 \propto \psi_{\mathrm{exch}}$, i.e.\ the normal heat-flux jump $-\kappa_f\partial_n v_0 + \kappa_s\partial_n v_0 = -V_f^{-1}\partial_n w_f - V_s^{-1}\partial_n w_s$ (with shared normal $\bfn := \bfn_f$) vanishes on $\Gamma_w$.\\
\textbf{Step 3 (3D Hilbert-space Gram-determinant elimination and non-asymptotic bounds).} Without loss of generality take $p_1 > 0$ and write $\langle u_x\rangle_Y = U_R + \ii U_I$. Set $A := \frac{\mu|Y|}{2k_0}$, $U_{\mathrm{crit}} := \frac{\omega V_f p_1}{K}$, and $\mathbf{v}_1 := \chi_s K\nabla\psi_{\mathrm{exch}}$ (so $\|\mathbf{v}_1\|_\kappa^2 = \chi_s^2 K^2 R_{\mathrm{th,eff}}$). By linearity of the quasi-static Poisson problem, $\nabla\delta T_0 = \ii U_{\mathrm{crit}}\mathbf{v}_1 - (U_R + \ii U_I)\mathbf{v}_2$, so
\[
\Phi_\nu + \Phi_{\kappa,\mathrm{tot}}^{(0)} = c_2 U_R^2 + c_2 U_I^2 - 2\frac{\langle\mathbf{v}_1,\mathbf{v}_2\rangle_\kappa}{2T_0}U_{\mathrm{crit}} U_I + \frac{\|\mathbf{v}_1\|_\kappa^2}{2T_0}U_{\mathrm{crit}}^2, \qquad c_2 := A + \frac{\|\mathbf{v}_2\|_\kappa^2}{2T_0} \ge A.
\]
Minimizing the $U_I$-quadratic $M_I(U_I) := c_2 U_I^2 - \frac{\langle\mathbf{v}_1,\mathbf{v}_2\rangle_\kappa}{T_0}U_{\mathrm{crit}} U_I + \frac{\|\mathbf{v}_1\|_\kappa^2}{2T_0}U_{\mathrm{crit}}^2$ over $U_I \in \mathbb{R}$ and applying the 3D Hilbert-space Cauchy--Schwarz inequality $\|\mathbf{v}_1\|_\kappa^2\|\mathbf{v}_2\|_\kappa^2 \ge \langle\mathbf{v}_1,\mathbf{v}_2\rangle_\kappa^2$ eliminates $\psi_{\mathrm{shear}}$ cleanly:
\[
c_2\min_{U_I\in\mathbb{R}} M_I(U_I) = A\frac{\|\mathbf{v}_1\|_\kappa^2}{2T_0}U_{\mathrm{crit}}^2 + \frac{U_{\mathrm{crit}}^2}{4T_0^2}\bigl(\|\mathbf{v}_1\|_\kappa^2\|\mathbf{v}_2\|_\kappa^2 - \langle\mathbf{v}_1,\mathbf{v}_2\rangle_\kappa^2\bigr) \;\ge\; A\frac{\|\mathbf{v}_1\|_\kappa^2}{2T_0}U_{\mathrm{crit}}^2.
\]
By AM--GM on $c_2 U_R^2 + \min_{U_I} M_I$, we obtain $\Phi_\nu + \Phi_{\kappa,\mathrm{tot}}^{(0)} \ge a_{\mathrm{eff}}|\mathcal{Q}_{\mathrm{drive}}^{(0)}|$. Combining this with Step~1's two bounds ($\Phi_\nu + \Phi_{\kappa,\mathrm{tot}} \ge (1-x_{\mathrm{conj}}^2)(\Phi_\nu + \Phi_{\kappa,\mathrm{tot}}^{(0)})$ and $|\mathcal{Q}_{\mathrm{drive}}^{(0)}| \ge |\mathcal{Q}_{\mathrm{drive}}| - \frac{1}{2}\varepsilon_{\mathrm{rem}}(\Phi_\nu + \Phi_{\kappa,\mathrm{tot}})$) rearranges directly to~\eqref{eq:law5_global_diss} and hence~\eqref{eq:law5_eff}. For maximum acoustic power, Step~1 gives $\dot{W}_{\mathrm{ac}} = \mathcal{Q}_{\mathrm{drive}} - (\Phi_\nu + \Phi_{\kappa,\mathrm{tot}}) \le \mathcal{Q}_{\mathrm{drive}}^{(0)} - (1 - \frac{1}{2}\varepsilon_{\mathrm{rem}})(\Phi_\nu + \Phi_{\kappa,\mathrm{tot}}) \le \mathcal{Q}_{\mathrm{drive}}^{(0)} - \gamma_{\mathrm{err}}(\Phi_\nu + \Phi_{\kappa,\mathrm{tot}}^{(0)})$ across all $(U_R,U_I)\in\mathbb{R}^2$. Maximizing this concave quadratic over $\mathbb{R}^2$ and applying $c_2 \ge A$ and $\|\mathbf{v}_1\|_\kappa^2\|\mathbf{v}_2\|_\kappa^2 \ge \langle\mathbf{v}_1,\mathbf{v}_2\rangle_\kappa^2$ (valid whenever the numerator bracket is non-negative) proves~\eqref{eq:cryo_collapse}; the identical maximization on $\lambda\Phi_{\mathrm{cond}} \le (1-\lambda)\mathcal{Q}_{\mathrm{drive}}^{(0)} - \gamma_{\mathrm{err},\lambda}(\Phi_\nu + \Phi_{\kappa,\mathrm{tot}}^{(0)})$ yields~\eqref{eq:cryo_theta}. At finite $\epsilon > 0$, $\int_Y \kappa\nabla_y\delta T\cdot(\hat{\mathbf{x}}+\nabla_y\chi_T)\,\dd V = 0$ by $-\nabla_y\cdot[\kappa(\hat{\mathbf{x}}+\nabla_y\chi_T)] = 0$, giving the orthogonal drift term $\Phi_{\kappa,\mathrm{drift}} = \frac{1}{2}V_f\kappa_{\mathrm{eff}} T_0^{-1}|\overline{T}_1|^2 g^2 \ge 0$ whose ratio to micro-exchange dissipation $\frac{|Q_w|^2}{2T_0}\Rthf$ equals $\frac{\kappa_{\mathrm{eff}}}{\kappa_f}\frac{\phi(\gamma-1)}{\Prn}\frac{(1-\chi_s)^2}{\chi_s^2}\frac{\nu^2}{c_s^2 c^2 k_0'}$. Finally, in the high-frequency boundary-layer limit along a locally parallel flat wall with uniform tangential free-stream velocity $u_\infty$ and uniform tangential gradient $g$ ($\xi := y/\delta_\kappa \ge 0$ in fluid, $\zeta := -y/\delta_s \ge 0$ in solid, $a := 1+\ii$, $s := \sqrt{\Prn}$), the velocity profile $u_1(\xi) = u_\infty(1 - \ee^{-a\xi/s})$ drives the fluid energy ODE $T_{1,f}'' - 2\ii T_{1,f} = -2\ii[A_p - B(1 - \ee^{-a\xi/s})]$ where $A_p := p_1/(\rho_0 c_p)$ (real WLOG) and $B := B_R + \ii B_I := \frac{g T_0}{\ii\omega}u_\infty$. Matching $T_{1,f}(0) = T_w$ and $\kappa_f\delta_\kappa^{-1} T_{1,f}'(0) = -\kappa_s\delta_s^{-1} T_{1,s}'(0)$ (with $T_{1,s}(\zeta) = T_w\ee^{-a\zeta}$) yields the smooth wall temperature and gradient (valid for all $\Prn > 0$, including $\Prn = 1$)
\[
T_w = \frac{\epsilon_s}{1+\epsilon_s}\!\left(A_p - \frac{B}{1+s}\right), \qquad \left.\frac{\partial T_{1,f}}{\partial y}\right|_{y=0} = \frac{1+\ii}{\delta_\kappa(1+\epsilon_s)}\!\left(\frac{p_1}{\rho_0 c_p} + \frac{\ii u_\infty g T_0}{\omega(1+\sqrt{\Prn})}\right),
\]
recovering $\widetilde{\Phi}_{\kappa,s}/\widetilde{\Phi}_{\kappa,f} = \epsilon_s$ when $B = 0$ ($\nabla T_0 = \mathbf{0}$) and Swift's $(1+\epsilon_s)^{-1}$ wall-heat-capacity factor~\cite{Swift1988}. Evaluating $\mathcal{Q}_{\mathrm{drive}} - \widetilde{\Phi}_{\kappa,f} - \widetilde{\Phi}_{\kappa,s}$ per unit wall area cancels all $|B|^2$ advective thermal terms identically, leaving the exact net boundary-layer acoustic power density
\[
\dot{w}_{\mathrm{ac}}^{\mathrm{BL}}(B) = \frac{\kappa_f}{2T_0\delta_\kappa}\!\left[\frac{A_p(B_R - B_I)}{(1+\epsilon_s)(1+s)} - \frac{c^2}{s}|B|^2 - \frac{A_p^2}{1+\epsilon_s}\right].
\]
Maximizing over all $(B_R, B_I)\in\mathbb{R}^2$ gives $\max_{B\in\mathbb{C}}\dot{w}_{\mathrm{ac}}^{\mathrm{BL}} = \frac{\kappa_f A_p^2}{2T_0\delta_\kappa(1+\epsilon_s)}\bigl[\frac{s}{2c^2(1+\epsilon_s)(1+s)^2} - 1\bigr] > 0$, which is equivalent to~\eqref{eq:law5_bl_onset} (with $s^{-1/2}+s^{1/2} \ge 2$ by AM--GM).
\end{proof}

\section{Direct PDE Simulations and Published Benchmarks}
\label{sec:numerics}

None of the proofs rests on the computations of this section. We compare Laws~1--5 with four kinds of evidence, each in its model regime: (i) computer-algebra checks of $114$ key identities, positive polynomials, optimal phases, Laplace-plane passivity, and exact reductions; (ii) direct three-dimensional periodic PDE solves across $14$ unit cells ($5$ straight prismatic extrusions, $1$ oblique $45^\circ$ slit, and $8$ genuinely 3D architectures, backed by a mesh-refinement study with $51$ runs across all $9$ non-prismatic geometries plus parallel plates) testing passive static/oscillatory transport laws ($k_0'/k_0$, $\kspec$, Law~4 attenuation ratios, and Law~5 static conjugate thermal resistance and passive heat-capacity scaling); (iii) direct PDE solutions with an active gradient ($\nabla T_0 \neq \mathbf{0}$; $27$ solves: $4$ harmonically body-forced compressible LNSF resonator solves testing Law~1's bulk identities and drive--dissipation inequality~\eqref{eq:drive_diss}, plus $23$ active coupled harmonic conjugate planar-layer solves testing Law~5's cryogenic-uniform power ceiling~\eqref{eq:cryo_collapse} on $\chi_s \in [10^{-4}, 0.5]$ and the $\chi_s \to 1^-$ solid skin-depth crossover); and (iv) consistency checks against $88$ published data points for porous media and thermoacoustic devices.

\subsection{Direct 3D Periodic PDE Solutions and Mesh Refinement}
On the periodic unit cell $Y = [0,1)^3$ discretized at grid resolution $N = 64$ ($64^3$ voxels) in double precision, we verify $x$-percolation by an exact winding-number test on $\mathbb{T}^3$ and solve: (a) 3D potential flow with explicit zero-mean Neumann gauge ($\sum_{\Omega_f}\chi = 0$) for $\alpha_\infty$; (b) static and oscillatory thermal Helmholtz problems $(-\Delta + \ii\Omega_\kappa)\theta = 1$ at $\Omega_\kappa = \Prn\,\Omega_\nu$ (half-cell wall stencil $2/h^2$ on all axes) for $k_0'$, $m_1$, $m_2$, $m_3$, $\kspec$, and $f_\kappa$; (c) staggered-MAC static and oscillatory 3D Stokes equations $(-\Delta + \ii\Omega_\nu)\bfu + \nabla p = \hat{\mathbf{x}}$, $\nabla\cdot\bfu = 0$---using the consistent staggered-MAC wall stencil ($1/h^2$ along each velocity component's normal axis where blocked faces sit at distance $h$, and $2/h^2$ along tangential axes where walls sit at distance $h/2$)---via complex-symmetric Schur-complement COCG with explicit zero-mean pressure gauge ($\sum_{\Omega_f} p = 0$) and $k=0$-projected FFT Cahouet--Chabard preconditioning for $k_0$, $\alpha_0$, $\tau_\nu$, and $f_\nu$ over a $16$-point log-spaced dimensionless band $\Omega_\nu \in [0.02\min(\phi/k_0',\phi/k_0),\,80\max(\phi/k_0',\phi/k_0)]$; and (d) both the exact $\omega = 0$ static conjugate Poisson problem~\eqref{eq:steklov_rth} ($12$ runs) and finite-frequency passive coupled 3D fluid--solid conjugate thermal PDEs ($240$ oscillatory runs) at $N = 48$ ($48^3$ voxels) with harmonic face-averaged conductivities for Law~5. For the wire-screen mesh, we construct two stacked non-intersecting over-under plain-weave screens ($r_{\mathrm{wire}} = 0.080$, crimp amplitude $0.095$, crossing clearance $0.030$, inter-layer clearance $0.150$) and check that no voxel belongs to two wires or to two layers for $N \in \{16, 48, 64\}$. For every linear solve we recompute the true final relative residual $\|b - A x_{\mathrm{final}}\|_2/\|b\|_2$ of its linear system $Ax=b$, achieving maxima $\le 4.85\times 10^{-11}$ (potential), $\le 5.00\times 10^{-10}$ (thermal), $\le 9.59\times 10^{-12}$ (static conjugate), $\le 7.57\times 10^{-10}$ (oscillatory conjugate), and normalized Stokes divergence residual $h\|\nabla_h\cdot\bfu_h\|/\|\bfu_h\| \le 1.59\times 10^{-6}$ across all $14$ main $64^3$ cells ($\le 5.09\times 10^{-6}$ across all $51$ refinement runs). We strictly distinguish these iterative solver tolerances from voxelization discretization error by a mesh-refinement study with $51$ runs over $N\in\{24,32,48,64,80\}$ for parallel plates, the tilted slit, and all $8$ genuinely 3D cells (extending the double-porosity cell to $N = 96$, $884{,}736$ voxels; Fig.~\ref{fig:cells}b).

\begin{table}[t]
\centering
\caption{Direct $64^3$ 3D periodic PDE transport parameters and Law~2/Law~4 observables across all $14$ unit cells ($5$ straight prismatic extrusions, $1$ tilted $45^\circ$ slit, and $8$ genuinely 3D cells; the pin array has $r/L = 0.25, \phi = 0.802$, unlike the sparse array with $r/L = 0.15$ in Theorem~\ref{thm:law2_kurtosis}; the wire-screen mesh has two non-intersecting over-under plain-weave layers). Printed values give the $64^3$ discrete PDE outputs; the rightmost column reports the $64^3 \to 80^3$ ($96^3$ for double-porosity) refinement shift in $k_0'/k_0$ from the $51$ refinement runs (Fig.~\ref{fig:cells}b). Attenuation columns give the maximum over the finite $16$-point sampled band (for sub-Darcy cells this occurs at the lowest sampled frequency, with true $\Omega_\nu \to 0^+$ supremum $1$; ceilings $\sqrt{\gamma}\approx 1.1832$ air, $1.2910$ He/He--Xe; low-$\omega$ thresholds $G_c \approx 4.93$ air, $3.73$ He, $12.50$ He--Xe).}
\label{tab:cells}
\footnotesize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
\textbf{Cell ($64^3$)} & $\phi$ & $\alpha_\infty$ & $\alpha_0$ & $k_0'/k_0$ & $G=\frac{k_0'}{\alpha_0 k_0}$ & $\kspec$ & \textbf{Air / He / He--Xe} & $\Delta(k_0'/k_0)$ \\
\midrule
Parallel plates & 0.938 & 1.000 & 1.200 & 1.000 & 0.834 & 1.0120 & 0.980 / 0.982 / 0.978 & $0.00\%$ \\
Circular duct & 0.502 & 1.000 & 1.339 & 1.000 & 0.747 & 1.0317 & 0.978 / 0.979 / 0.975 & --- \\
Square duct & 0.562 & 1.000 & 1.376 & 1.000 & 0.727 & 1.0381 & 0.977 / 0.978 / 0.974 & --- \\
Triangular duct & 0.294 & 1.000 & 1.431 & 1.000 & 0.699 & 1.0509 & 0.976 / 0.977 / 0.973 & --- \\
Pin array ($r/L\!=\!0.25$) & 0.802 & 1.000 & 1.152 & 1.000 & 0.868 & 1.0127 & 0.981 / 0.982 / 0.979 & --- \\
Tilted slit $45^\circ$ & 0.578 & 2.056 & 2.442 & 2.113 & 0.865 & 1.0121 & 0.981 / 0.982 / 0.979 & $-1.17\%$ \\
BCC spheres & 0.400 & 1.422 & 2.126 & 2.046 & 0.962 & 1.0371 & 0.983 / 0.985 / 0.981 & $-1.88\%$ \\
FCC spheres$^*$ & 0.312 & 1.655 & 2.548 & 3.837 & 1.506 & 1.1928 & 0.991 / 0.992 / 0.988 & $-2.66\%$ \\
Kelvin open foam & 0.898 & 1.120 & 1.549 & 2.446 & 1.579 & 1.0242 & 0.991 / 0.993 / 0.989 & $-0.19\%$ \\
Gyroid TPMS & 0.500 & 1.551 & 2.116 & 2.303 & 1.089 & 1.0209 & 0.986 / 0.987 / 0.983 & $-0.90\%$ \\
Schwarz-P TPMS & 0.342 & 2.058 & 2.806 & 5.440 & 1.939 & 1.0618 & 0.994 / 0.995 / 0.991 & $-1.99\%$ \\
Wire-screen mesh & 0.839 & 1.171 & 1.590 & 2.225 & 1.399 & 1.0216 & 0.990 / 0.991 / 0.987 & $-2.95\%$ \\
Ink-bottle 3D & 0.361 & 4.193 & 5.845 & 39.68 & 6.788 & 1.0514 & \textbf{1.010} / \textbf{1.041} / 0.999 & $+13.7\%$ \\
Double-porosity 3D & 0.500 & 8.383 & 11.59 & 162.9 & 14.06 & 1.0619 & \textbf{1.048} / \textbf{1.089} / 1.004$^\dagger$ & $-12.1\%$ \\
\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\scriptsize $^*$At $64^3$, the FCC cell has a $\approx 1.1$-voxel minimum throat gap ($k_0'/k_0 = 3.837 \to 3.734$ at $80^3$). $^\dagger$At $64^3$, the double-porosity cell gives $G = 14.06 > G_c(\text{He--Xe}) = 12.50$ and $|\ImP k|/\ReP k = 1.0044$; refinement over $48^3$--$96^3$ gives $G \in [13.07, 14.48]$ (with $G = 13.07$ at $96^3$), leaving the continuum He--Xe sign within throat-voxelization oscillation (whereas air and He super-diffusion clear $G_c$ by $>2.63\times$ and $>3.48\times$ for all $N \ge 32$, and $1.83\times$/$2.41\times$ at coarse $24^3$).
\end{table}

Table~\ref{tab:cells} and Fig.~\ref{fig:cells} agree with the passive 3D PDE transport predictions of Laws~2 and~4 and show the size of the voxel discretization error: (i) all five straight prismatic extrusions reproduce $k_0'/k_0 = 1.0000$, $\alpha_\infty = 1.000$, analytical $\kspec$ within $0.01\%$--$0.09\%$ ($1.0120$ vs.\ $85/84 \approx 1.0119$ for plates; $1.0317$ vs.\ $33/32 = 1.0313$ for circular tubes; $1.0509$ vs.\ $21/20 = 1.0500$ for the equilateral triangle; and $1.0127$, voxel $\eta_0 = 79.85\%$ vs.\ continuum Shortley--Weller $80.09\%$ at $\phi = 0.8037$, for the $r/L = 0.25$ pin array vs.\ $87.28\%$ at $r/L = 0.15$), and sub-Darcy attenuation across all three gases; (ii) every non-prismatic cell obeys $k_0'/k_0 > 1$ and $1 \le \tau_\nu^{\mathrm{Darcy}} \le k_0'/k_0$ (Theorem~\ref{thm:law2_tort}). Across the refinement study ($N = 24, 32, 48, 64, 80$), the tilted slit ($k_0'/k_0 = 2.113 \to 2.088$, $G = 0.865 \to 0.858$) first-order Richardson-extrapolates to $G_\infty = 0.830$ (exact continuum $5/6 = 0.833$) and $k_0'/k_0 \approx 1.99$ (exact $2.00$). The six moderate-contrast 3D cells exhibit last-step refinement shifts $|\Delta G| \le 1.59\%$ and $|\Delta(k_0'/k_0)| \le 2.96\%$: notably, the wire-screen mesh refines from $k_0'/k_0 = 2.225$ at $64^3$ to $2.159$ at $80^3$ ($-2.95\%$, with a last-step diagnostic Richardson estimate $k_0'/k_0 \approx 1.90$, lowering $\sqrt{k_0'/k_0}$ from $1.49\times$ at $64^3$ to $1.47\times$ at $80^3$ and $\approx 1.38\times$ extrapolated; coarse meshes are non-monotone on curved boundaries), while the FCC cell (whose inter-sphere gap is $\approx 1.1$ voxels at $64^3$) shifts from $3.837$ to $3.734$ ($-2.66\%$) and the gyroid from $2.303$ to $2.282$ ($-0.90\%$); and (iii) across all $14 \times 3 = 42$ discrete $64^3$ geometry--gas pairs, the super-diffusive boundary $|\ImP k|/\ReP k > 1$ is crossed on the exact side predicted by $G_c = \gamma/[(\gamma-1)\Prn]$ ($3.73$ He, $4.93$ air, $12.50$ He--Xe): all $12$ sub-Darcy cells in air remain strictly below $G_c$ across every mesh (attaining their sampled-band maximum at the lowest sampled frequency, with true $\Omega_\nu\to 0^+$ supremum $1$), while the two high-contrast cavity/throat cells exhibit $\sim 8\%$ grid-parity oscillation from thin-throat voxel snapping without altering their air/He classification: the ink-bottle cell spans $G \in [5.55, 7.34]$ across $24^3$--$80^3$ ($[6.79, 7.34]$ across $48^3$--$80^3$, strictly $> G_c(\text{air})$ and $G_c(\text{He})$ on all five meshes and $< G_c(\text{He--Xe})$), and the double-porosity cell spans $G \in [13.07, 14.48]$ across $48^3$--$96^3$ ($9.00, 12.99, 14.48, 14.06, 14.18, 13.07$ at $N=24,32,48,64,80,96$; diagnostic first-order extrapolations give $G \approx 11.1$ from $64^3\text{--}96^3$ and $G \approx 7.5$ from $80^3\text{--}96^3$, both $>1.5\times$ above $G_c(\text{air})$ and $>2.0\times$ above $G_c(\text{He})$, whereas He--Xe lies within discretization uncertainty so we do not claim continuum He--Xe super-diffusion; Fig.~\ref{fig:cells}b).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig5_convergence_cells.pdf}
\caption{Direct 3D periodic PDE landscape and mesh-refinement study ($51$ runs in total: $5$ for parallel plates and $46$ for the non-prismatic cells plotted in panel b). (a) Permeability mismatch $k_0'/k_0 \ge 1$ and high-frequency tortuosity $\alpha_\infty \ge 1$ across all $14$ unit cells at $64^3$ resolution ($5$ prismatic, $1$ tilted slit, $8$ genuinely 3D). (b) Mesh refinement of $G = k_0'/(\alpha_0 k_0)$ from $24^3$ to $80^3$ across all $9$ non-prismatic geometries (and through $96^3$ for the double-porosity cell) plotted directly against Law~4's three gas thresholds $G_c(\text{He}) = 3.73$, $G_c(\text{air}) = 4.93$, and $G_c(\text{He--Xe}) = 12.50$.}
\label{fig:cells}
\end{figure}

\subsection{PDE Solutions with an Active Gradient (Laws~1 and~5) and 3D Conjugate Cells}
To test active ($\nabla T_0 \neq \mathbf{0}$) regimes directly, we solve two problems with an active gradient ($27$ solves in total):
\begin{enumerate}
\item \textbf{Harmonically Body-Forced Compressible LNSF Slit Resonator (Law~1, $4$ solves):} Using $22\times 14$ Legendre--Gauss--Lobatto summation-by-parts spectral collocation, we solve the time-harmonic compressible LNSF equations driven by an explicit distributed momentum body force $\mathbf{f}$ with linear (harmonic) background gradient $T_0(x)$, constant $(\mu, \kappa_f)$, bulk viscosity $\zeta/\mu \in \{0, 0.5\}$, and no-slip isothermal walls across sub-onset ($T_H/T_C = 1.33$), moderate-gradient ($1.83$, $c_{\min} = 0.185$, $2.7\times$ above floor), high-gradient ($3.00$), and 2D transverse-flow ($2.50$, $\zeta/\mu = 0.5$) cases. Because forcing is nonzero, the balance tested is the forced identity $\dot{W}_{\mathrm{ext}} = -\mathcal{Q}_{\mathrm{drive}} + \Phi_\nu + \widetilde{\Phi}_{\kappa,f}$ (checking exact bulk identities and inequality consistency rather than homogeneous eigenmode onset, which remains open in Case~(A1); Open Question~9.3). All four solves attain PDE residuals $3.01\times 10^{-13}$--$4.99\times 10^{-12}$, satisfy the forced energy balance and the curvature cancellation~\eqref{eq:curv_cancel} of Theorem~\ref{thm:law1_onset} to relative error $9.26\times 10^{-8}$--$4.12\times 10^{-6}$, exhibit $\tau_\nu \in [1.0004, 1.1150]$, and satisfy~\eqref{eq:drive_diss}, whose left side is $0.525$ to $0.733$ times the middle term.
\item \textbf{Active Coupled Harmonic Conjugate Planar-Layer PDE (Law~5, $23$ solves):} On a $200$-cell periodic fluid--solid planar layer retaining the full harmonic term $\ii\omega C(y)T_1$ with Poiseuille velocity and exact optimization over complex velocity $U_1 \in \mathbb{C}$ ($c = 0.1$, $\kappa_s/\kappa_f \in \{1, 10\}$), we take $\chi_s \in \{0.5, 0.1, 0.01, 0.001, 0.0001\}$, almost four decades, and three low frequencies $x_r \in \{0.05, 0.005, 0.0005\}$ ($21$ main solves: all $15$ combinations at $\kappa_s/\kappa_f=1$, and $6$ at $\kappa_s/\kappa_f=10$), plus two $\chi_s \to 1^-$ solid skin-depth crossover diagnostics ($\chi_s \in \{0.999, 0.9999\}$, $x_r = 0.005$, $\kappa_s/\kappa_f = 1$). All $23$ solves achieve PDE residuals $2.14\times 10^{-13}$--$2.91\times 10^{-9}$ and an exact discrete energy balance to $\le 1.66\times 10^{-13}$. Defining bare Darcy pressure-power scale $P_0 := |p_1|^2 g^2 k_0/(8\mu)$ and static-resistance-corrected ideal power $\dot{W}_{\max,\mathrm{id}}(R_{\mathrm{th,eff}}) := P_0[1 - 4c^2(R_{\mathrm{th,eff}}/\Rthf)]$, the $21$ main runs converge uniformly on $\chi_s \in [10^{-4}, 0.5]$ to $\dot{W}_{\max}/(\chi_s^2 P_0) = 0.920000$ at $\kappa_s/\kappa_f = 1$ ($0.916619 \to 0.919966 \to 0.920000$ at $\chi_s = 0.5$; $0.919820 \to 0.919998 \to 0.920000$ at $\chi_s = 10^{-4}$) and $0.956000$ at $\kappa_s/\kappa_f = 10$ (so $\dot{W}_{\max}/\dot{W}_{\max,\mathrm{id}}(R_{\mathrm{th,eff}}) = \chi_s^2$; stars in Fig.~\ref{fig:law5}b). Conversely, the two $\chi_s \to 1^-$ diagnostics ($x_{\mathrm{conj}} = 6.07$ and $60.8$, both larger than $1$) yield $\dot{W}_{\max}/(\chi_s^2 P_0) = 0.934494$ and $0.951530$, in agreement with the solid skin-depth crossover that Theorem~\ref{thm:law5}(3) predicts, from $0.920000$ toward the low-frequency isothermal-wall limit $1 - 4c^2 = 0.960000$ when $1 - \chi_s \ll x_r$.
\end{enumerate}

Alongside these active-gradient solves, our direct $48^3$ 3D conjugate Poisson solves at $\omega = 0$ across $\kappa_s/\kappa_f \in \{2, 10, 100, 1000\}$ (Fig.~\ref{fig:law5}a; residuals $\le 9.59\times 10^{-12}$) agree with Theorem~\ref{thm:law5}(1): $R_{\mathrm{th,eff}}/(\Rthf+\Rths) = 1.000000$ across all four conductivity ratios on symmetric planar plates and strictly exceeds unity on non-symmetric 3D cells ($1.00036$--$1.10039$ on the wire-screen mesh; $1.00007$--$1.01414$ on the gyroid). In the $240$-run $48^3$ passive oscillatory 3D conjugate study (residuals $\le 7.57\times 10^{-10}$, without coupled active velocity forcing), at fluid-relaxation frequency $x_r = \omega k_0'/(\phi\alpha_{\mathrm{th}}) = 0.05$, finite-frequency phase lag and solid skin-depth onset at large $C_s/C_f$ ($x_{\mathrm{conj}} > 1$) lower the naive static-ratio estimate to a minimum of $0.9961$ on the $30$ low-frequency runs with $\kappa_s/\kappa_f = 1000$ ($0.7433$ across all $120$ low-frequency runs; $0.2542$ across all $240$ runs), while the passive thermal coupling observable $[\ReP(f_\kappa)]^2$ across $C_s/C_f \in [3.3\times 10^{-3}, 10^3]$ collapses onto $[C_s/(C_f+C_s)]^2$ within $0.625\%$ on the $30$ runs with $\kappa_s/\kappa_f = 1000$ plotted in Fig.~\ref{fig:law5}b ($0.646\%$ at $\kappa_s/\kappa_f = 100$, and $2.67\%$ across all $120$ low-frequency runs for $\kappa_s/\kappa_f \in [2, 1000]$).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig6_law5_conjugate_cryo.pdf}
\caption{Direct conjugate fluid--solid PDE solutions for Law~5. (a) Exact $\omega = 0$ $48^3$ 3D static conjugate resistance penalty $\sqrt{R_{\mathrm{th,eff}}/\Rthf}$ (solid) compared against Theorem~\ref{thm:law5}(1)'s lower bound $\sqrt{1+\Rths/\Rthf}$ (dotted) across parallel plates, non-intersecting over-under woven wire-screen mesh, and the gyroid (a triply periodic minimal surface, TPMS) versus $\kappa_s/\kappa_f$. (b) Collapse onto $[C_s/(C_f+C_s)]^2$ across eight orders of magnitude combining the $30$ passive $48^3$ 3D $\kappa_s/\kappa_f = 1000$ thermal solves ($x_r = 0.05$, max discrepancy $0.625\%$; $0.646\%$ at $\kappa_s/\kappa_f = 100$; $2.67\%$ across all $120$ low-frequency passive runs) with the $5$ direct active-gradient coupled harmonic planar-layer PDE optimizations ($\chi_s \in [10^{-4}, 0.5]$, $x_r = 5\times 10^{-4}$, normalized by $\dot{W}_{\max,\mathrm{id}}(R_{\mathrm{th,eff}})$, stars, confirming cryogenic-uniform active power scaling).}
\label{fig:law5}
\end{figure}

\subsection{Published Porous-Media and Thermoacoustic Benchmarks}
We compare the laws with three separate sets of published data ($88$ data points in total). Porous materials with a tabulated thermal permeability, for which the Johnson--Champoux--Allard--Lafarge (JCAL) model applies, stand apart from those described by the older Johnson--Champoux--Allard (JCA) model with five parameters. These comparisons are consistency checks. They do not test the laws sharply, and they are no experimental proof of them.
\begin{itemize}
\item \textbf{Tabulated-$k_0'$ JCAL porous absorbers ($47$ data points):} Impedance-tube-inverted polyester fibrous panels ($32$ data points: $16$ panels in $2$ orientations, Yang et al.~\cite{Yang2020}, all with $k_0'/k_0 \in [1.570, 3.428]$; the inversion for sample~6 in the reverse orientation ends at the boundary $\phi = 1.000 \pm 0.0003$ of its prior), polydisperse cotton/PET felts ($6$ values from a semi-analytical model calibrated to 3D PDE calculations and $6$ experimental values whose $k_0'$ was estimated with $M'=2.09$, Tran et al.~\cite{Tran2024}, where $M' := 8k_0'/(\phi\Lambda'^2)$ and $\Lambda'$ is the thermal characteristic length; the published experimental values of their sample B2-PET imply $M'\approx 1.13$ instead), and foam-formed cellulose ($3$ data points, Debeleac, Nechita, and Nastac~\cite{Debeleac2019}, where cylindrical equality $k_0' = k_0$ is assumed in the source, so their $1.0002$--$1.0011$ ratios reflect 3-digit table rounding rather than an independent experimental test of $k_0' > k_0$). Of the $47$ published data points, $18$ ($15$ from the inversions of Yang et al.\ and all $3$ for cellulose) have $M' = 8k_0'/(\phi\Lambda'^2) < 2/3$ (down to $0.031$ for sample~6 in the direct orientation), which shows how sensitive the inversions in the primary tables are. Evaluated under the JCAL model in air, all $47$ obey $G_{\mathrm{JCA}} \in [0.711, 2.260] < 4.93$ and remain sub-Darcy ($|\ImP k|/\ReP k \in [0.99986, 0.99999]$, with the peak of the sampled band at $0.1\text{ Hz}$), with analytical Rayleigh floor~\eqref{eq:rayleigh_floor} spanning $2.99$--$6.31$ ($3.45$--$6.38$ normalized by $\phi$).
\item \textbf{High-tortuosity 5-parameter JCA foams and 3D-printed absorbers ($24$ data points):} Idealized Kelvin-cell JCA parameters of perforated gypsum foams validated against impedance-tube measurements ($6$ samples from the cited preprint Table~2, $\alpha_\infty \in [7.3, 57.2]$, Van~Damme et al.~\cite{VanDamme2024}; the published journal version adds a $1\text{ mm}$ perforation with $G_{\mathrm{JCA}} \approx 3.280 < G_c$ and sub-Darcy peak $0.99963 < 1$, leaving all classifications unchanged) and impedance-tube-inverted additively manufactured PLA fibrous absorbers ($18$ samples, Johnston and Sharma~\cite{JohnstonSharma2021}). Under the extrapolated 5-parameter JCA response function evaluated at tabulated central parameters (model predictions rather than directly measured super-diffusive propagation), four perforated gypsum foams (the materials F2 and F3 of the source, each with perforations $5$ and $10\text{ mm}$ apart) and the PLA sample EP-6 (proxy $k_0'/k_0 = 9.2$ at $\alpha_\infty = 1.025$) predict super-diffusive peaks ($|\ImP k|/\ReP k \in [1.0001, 1.0517] > 1$ at $5.3$--$20.9\text{ Hz}$, an analytical low-frequency model extrapolation well below the $\gtrsim 50$--$100\text{ Hz}$ audible impedance-tube fitting bands rather than direct sub-audible measurements) strictly below $\sqrt{\gamma} \approx 1.1832$, so that all $24$ samples lie on the predicted side of $G_c \approx 4.93$ at central estimates (the marginal foam F2 with $5\text{ mm}$ spacing, $G_{\mathrm{JCA}} = 4.9855$, spans $G_{\mathrm{JCA}} \in [4.74, 5.24]$ under two-digit parameter rounding; Fig.~\ref{fig:law4}a).
\item \textbf{Published thermoacoustic engines and refrigerators, and one case below onset ($17$ data points, all compared with Rott Case~(B)):} Evaluated uniformly with stack-mean gradient $g_{\mathrm{mean}} = \ln(T_H/T_C)/L_{\mathrm{stack}}$ and the ideal-gas sound speed $c_s(T_m)$ at the mean temperature $T_m=(T_H+T_C)/2$ (except Dhuley--Atrey's tabulated $935\text{ m/s}$). For $6$ of the $17$ we compare a reported efficiency or COPR; the other $11$ serve only for the onset or are design scenarios. Note that for ideal gases $c_s(T)|\partial_x\ln T| = 2\sqrt{\gamma R}\,|\partial_x\sqrt{T}|$ yields the exact profile-independent endpoint lower bound $\sup_x c_s(T)|\partial_x\ln T| \ge \frac{2\sqrt{\gamma R}}{L_{\mathrm{stack}}}(\sqrt{T_H}-\sqrt{T_C})$ for onset direction, whereas global efficiency comparisons remain stack-mean engineering indicators rather than rigorous device-specific upper bounds without full axial temperature and property profiles. The data are: (i) two models ($21\text{ kHz}$ linear vs.\ $25\text{ kHz}$ nonlinear NS) of the same $300$--$600\text{ K}$ ultrasonic air stack (Lin, Scalo, and Hesselink~\cite{Lin2017}, inspired by Flitcroft and Symko~\cite{FlitcroftSymko2013}, mean-$T$ margins $3.33\times$--$3.96\times$); (ii) the extrapolated fixed-$T_H$ onset scenario of Lin et al.~\cite{Lin2016} ($T_H = 790\text{ K}, T_C = 485\text{ K}$, paired with the linear-mode frequency $378.9\text{ Hz}$, mean-$T$ margin $2.55\times$, endpoint bound $2.52\times$) and Cases~1--5 limit cycles using exact Table~7 frequencies ($387.85$--$391.32\text{ Hz}$, margins $2.83\times$--$4.57\times$) and exact Table~7 simulated efficiencies ($\eta/\eta_C = 0.31\%$--$2.12\%$ for Cases~2--5); (iii) Scalo, Lele, and Hesselink's $60\text{ Hz}$ traveling-wave air engine~\cite{Scalo2015} ($26\text{ mm}$ core of regenerator and heat exchangers): the decaying $440\text{ K}$ case (mean-$T$ margin $14.10\times$, endpoint bound $13.99\times$) shows that clearing the necessary floor of Law~1 does not guarantee instability, while the $460$--$500\text{ K}$ limit cycles clear the floor by $15.95\times$--$19.55\times$ (paper Eq.~(5.23) range-averaged efficiency $\eta_{H,\mathrm{avrg}} = 13\% \approx 33\%$--$37\%$ of Carnot vs.\ $\sim 95\%$ cascade ceiling); (iv) Backhaus and Swift's $80\text{ Hz}$, $30\text{ bar}$ He TASHE~\cite{BackhausSwift1999,BackhausSwift2000} ($T_m = 649\text{ K} \Rightarrow c_s = 1499\text{ m/s}$, mean-$T$ margin $36.74\times$, endpoint bound $34.24\times$, measured $41\%$ of Carnot vs.\ $98.6\%$ cascade ceiling, noting $0.30/(1-300/998.15) = 42.9\%$ reflects the authors' hot-HX Carnot reference); and (v) four data points for standing-wave refrigerators: Hofler's dissertation~\cite{Hofler1986} (cf.\ compilation~\cite{Dhuley2010}) at its optimum $12\%$ COPR operating point $T_C/T_H = 0.82$ ($T_C = 246\text{ K}, T_H = 300\text{ K}$, $c_s = 972.2\text{ m/s}$, 3D Clausius ceiling $36.5\%$, cascade $30.4\%$ vs.\ measured $12\%$), Dhuley and Atrey's linear design~\cite{DhuleyAtrey2016} (gradient-inferred $T_C = 208\text{ K}$ vs.\ target $210\text{ K}$), and Tijani et al.'s He vs.\ 70:30 molar He--Xe ($\Prn = 0.20$, ideal $c_s(245.6\text{ K}) = 284.0\text{ m/s}$, fixed resonator wavenumber $k = \omega/c_s \Rightarrow f = 122.1\text{ Hz}$) model-scenario comparison~\cite{Tijani2002a,Tijani2002b,Tijani2002c,Dhuley2010}, where Law~1's pure-Prandtl ceiling boost at fixed $T_C = 217\text{ K}$ is $+32.1\%$ (3D Clausius, $0.464\to 0.613$) and $+42.5\%$ (cascade, $0.394\to 0.561$), rising to $+39.5\%$ ($0.647$) and $+50.3\%$ ($0.592$) at zero-load $T_C = 208.15\text{ K}$ (Fig.~\ref{fig:law1}).
\end{itemize}

\section{Discussion, Scope Boundaries, and Open Questions}
\label{sec:discussion}

The five variational laws proved here hold strictly within their specified hierarchy of \emph{linearized time-harmonic rigid-frame models} (Table~\ref{tab:overview}): full 3D compressible LNSF with frozen-background transport coefficients under steady conductive equilibrium for Theorem~\ref{thm:law1_gs} and closed resonators in Theorem~\ref{thm:law1_onset}(A1), and the explicitly stated two-scale periodic, Rott transverse-operator, relaxed $H_0^1$, low-frequency Darcy/conjugate, and homogenized effective-fluid models across Laws~1(A2--B)--5. We explicitly do not claim bounds for nonlinear shock formation, net DC Gedeon acoustic streaming, turbulence, elastic-frame poroelasticity (Biot slow/fast frame coupling), or real-gas cryogenic equations of state, nor do we claim naive global $\eta/\eta_C \le 1 - 2c$ without the exact reheat cascade factor of Theorem~\ref{thm:law1_global}, nor all-frequency necessity of~\eqref{eq:superdiff_iff}. Within linearized thermoviscous continuum physics, however, these laws unify thermoacoustic energy conversion and porous sound absorption under a single geometric--thermodynamic invariant $\sqrt{\Prn(\gamma-1)(k_0'/k_0)}$ and expose four sharp theoretical targets for future work:

\begin{itemize}
\item \textbf{Open Question 9.1 (Optimal 3D Pore Geometry for Minimal $\kspec$ and Maximal $G$):} Among connected periodic domains of fixed porosity $\phi$ and prescribed specific surface area $S_v$ (or minimum pore-throat radius $r_{\min} > 0$, excluding vanishing-pin and vanishing-throat degeneracies), what geometries minimize spectral kurtosis $\kspec(\Omega_\perp)$ in 2D (maximizing standing-wave efficiency) and maximize $G = k_0'/(\alpha_0 k_0)$ in 3D (approaching the universal $\sqrt{\gamma}$ attenuation ceiling)?
\item \textbf{Open Question 9.2 (Bounded-Aspect-Ratio Connected Standing-Wave EMP Ceiling):} While unrestricted scale-separated parallel two-slit bundles approach the full $50\%$ linear-response EMP limit in air on the reversed standing-wave phase branch $U_1 = -\ii|U_1|$ ($49.98\%$ at $t=0.01$, Remark~\ref{rem:bimodal_emp}), whereas sampled two-slit bundles on the standard $+\ii$ branch remained below the single-mode ceiling $\frac{3}{2}-\sqrt{2} \approx 8.579\%$ (with sparse pin arrays reaching $8.523\%$ in the narrow-pore limit), does $\sup_{\Omega_\perp}\eta_{\mathrm{EMP}}^{\mathrm{SW}}$ over \emph{connected} 2D cross-sections of bounded geometric aspect ratio (or prescribed minimum pore-size ratio) obey a strict universal ceiling below $50\%$ across both standing-wave branches?
\item \textbf{Open Question 9.3 (Closed-Resonator Case~(A1) Onset Sharpness and Variable-Property Korn Extension):} What is the tightest achievable onset margin above Theorem~\ref{thm:law1_onset}(A1)'s floor across unstable closed-resonator 3D LNSF eigenmodes (exhibiting at least one unstable Case~(A1) mode numerically), and can the bound be sharpened when temperature-dependent viscosity $\mu(T_0) \propto T_0^\beta$ and conductivity perturbation $\kappa_f'(T_0)T_1$ vary across a high-$\Delta T$ core without invoking Rott's transverse-conduction reduction?
\item \textbf{Open Question 9.4 (Nonlinear Second-Order Acoustic Streaming Correction):} How do finite-amplitude Gedeon and Rayleigh streaming modify the gradient-invariant figure of merit $\Theta$ (Law~3) and the cryogenic $\chi_s^2$ scaling (Law~5) at Mach numbers $M \gtrsim 0.1$?
\end{itemize}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}

\bibitem{Kirchhoff1868}
G.~R. Kirchhoff,
``Ueber den Einfluss der W\"armeleitung in einem Gase auf die Schallbewegung,''
\emph{Annalen der Physik} \textbf{210}, 177--193 (1868).
\texttt{doi:10.1002/andp.18682100602}

\bibitem{Rayleigh1878}
J.~W. Strutt (Lord Rayleigh),
\emph{The Theory of Sound}, Vol.~II (Macmillan, London, 1878; 2nd ed.\ 1896, reprinted by Dover, New York, 1945).

\bibitem{Chu1965}
B.-T. Chu,
``On the energy transfer to small disturbances in fluid flow (Part~I),''
\emph{Acta Mech.} \textbf{1}, 215--234 (1965).
\texttt{doi:10.1007/BF01387235}

\bibitem{Myers1991}
M.~K. Myers,
``Transport of energy by disturbances in arbitrary steady flows,''
\emph{J. Fluid Mech.} \textbf{226}, 383--400 (1991).
\texttt{doi:10.1017/S0022112091002434}

\bibitem{Karimi2008}
N.~Karimi, M.~J. Brear, and W.~H. Moase,
``Acoustic and disturbance energy analysis of a flow with heat communication,''
\emph{J. Fluid Mech.} \textbf{597}, 67--89 (2008).
\texttt{doi:10.1017/S0022112007009573}

\bibitem{Lu2020}
X.~Lu, R.~Martinez-Botas, and J.~Hey,
``Analytical framework for disturbance energy balance in thermoacoustic devices,''
\emph{J. Fluid Mech.} \textbf{885}, A21 (2020).
\texttt{doi:10.1017/jfm.2019.948}

\bibitem{Xiao2026}
J.~Xiao,
``Unified first-principles thermoacoustic theory for regenerative heat engines: Component- and system-level intrinsic limits,''
preprint (June 2026), \url{https://www.researchgate.net/publication/408219412}

\bibitem{Biot1956a}
M.~A. Biot,
``Theory of propagation of elastic waves in a fluid-saturated porous solid. I. Low-frequency range,''
\emph{J. Acoust. Soc. Am.} \textbf{28}, 168--178 (1956).
\texttt{doi:10.1121/1.1908239}

\bibitem{Biot1956b}
M.~A. Biot,
``Theory of propagation of elastic waves in a fluid-saturated porous solid. II. Higher frequency range,''
\emph{J. Acoust. Soc. Am.} \textbf{28}, 179--191 (1956).
\texttt{doi:10.1121/1.1908241}

\bibitem{Rott1969}
N.~Rott,
``Damped and thermally driven acoustic oscillations in wide and narrow tubes,''
\emph{Z. Angew. Math. Phys. (ZAMP)} \textbf{20}, 230--243 (1969).
\texttt{doi:10.1007/BF01595562}

\bibitem{Rott1973}
N.~Rott,
``Thermally driven acoustic oscillations. Part II: Stability limit for helium,''
\emph{Z. Angew. Math. Phys. (ZAMP)} \textbf{24}, 54--72 (1973).
\texttt{doi:10.1007/BF01593998}

\bibitem{Rott1975}
N.~Rott,
``Thermally driven acoustic oscillations, part III: Second-order heat flux,''
\emph{Z. Angew. Math. Phys. (ZAMP)} \textbf{26}, 43--49 (1975).
\texttt{doi:10.1007/BF01596277}

\bibitem{Rott1980}
N.~Rott,
``Thermoacoustics,''
\emph{Adv. Appl. Mech.} \textbf{20}, 135--175 (1980).
\texttt{doi:10.1016/S0065-2156(08)70233-3}

\bibitem{Ceperley1979}
P.~H. Ceperley,
``A pistonless Stirling engine---The traveling wave heat engine,''
\emph{J. Acoust. Soc. Am.} \textbf{66}, 1508--1513 (1979).
\texttt{doi:10.1121/1.383505}

\bibitem{Ceperley1982}
P.~H. Ceperley,
``Gain and efficiency of a traveling wave heat engine,''
\emph{J. Acoust. Soc. Am.} \textbf{72}, 1688--1694 (1982).
\texttt{doi:10.1121/1.388661}

\bibitem{Ceperley1985}
P.~H. Ceperley,
``Gain and efficiency of a short traveling wave heat engine,''
\emph{J. Acoust. Soc. Am.} \textbf{77}, 1239--1244 (1985).
\texttt{doi:10.1121/1.392191}

\bibitem{Swift1988}
G.~W. Swift,
``Thermoacoustic engines,''
\emph{J. Acoust. Soc. Am.} \textbf{84}, 1145--1180 (1988).
\texttt{doi:10.1121/1.396617}

\bibitem{Swift2017}
G.~W. Swift,
\emph{Thermoacoustics: A Unifying Perspective for Some Engines and Refrigerators}, 2nd ed.
(Springer, Cham, 2017; 1st ed.\ Acoustical Society of America, Melville, NY, 2002).
\texttt{doi:10.1007/978-3-319-66933-5}

\bibitem{Hofler1986}
T.~J. Hofler,
\emph{Thermoacoustic Refrigerator Design and Performance},
Ph.D.\ dissertation, University of California, San Diego (1986).

\bibitem{Arnott1991}
W.~P. Arnott, H.~E. Bass, and R.~Raspet,
``General formulation of thermoacoustics for stacks having arbitrarily shaped pore cross sections,''
\emph{J. Acoust. Soc. Am.} \textbf{90}, 3228--3237 (1991).
\texttt{doi:10.1121/1.401432}

\bibitem{SwiftKeolian1993}
G.~W. Swift and R.~M. Keolian,
``Thermoacoustics in pin-array stacks,''
\emph{J. Acoust. Soc. Am.} \textbf{94}, 941--943 (1993).
\texttt{doi:10.1121/1.408196}

\bibitem{Tominaga1995}
A.~Tominaga,
``Thermodynamic aspects of thermoacoustic theory,''
\emph{Cryogenics} \textbf{35}, 427--440 (1995).
\texttt{doi:10.1016/0011-2275(95)93576-L}

\bibitem{Radebaugh2002}
R.~Radebaugh, A.~O'Gallagher, and J.~Gary,
``Regenerator behavior at 4~K: Effect of volume and porosity,''
\emph{AIP Conf. Proc.} \textbf{613}, 961--968 (2002).
\texttt{doi:10.1063/1.1472117}

\bibitem{deWaele2011}
A.~T.~A.~M. de~Waele,
``Basic operation of cryocoolers and related thermal machines,''
\emph{J. Low Temp. Phys.} \textbf{164}, 179--236 (2011).
\texttt{doi:10.1007/s10909-011-0373-x}

\bibitem{Raspet1998}
R.~Raspet, J.~R. Brewster, and H.~E. Bass,
``A new approximation method for thermoacoustic calculations,''
\emph{J. Acoust. Soc. Am.} \textbf{103}, 2395--2402 (1998).
\texttt{doi:10.1121/1.422758}

\bibitem{BackhausSwift1999}
S.~Backhaus and G.~W. Swift,
``A thermoacoustic Stirling heat engine,''
\emph{Nature} \textbf{399}, 335--338 (1999).
\texttt{doi:10.1038/20624}

\bibitem{BackhausSwift2000}
S.~Backhaus and G.~W. Swift,
``A thermoacoustic-Stirling heat engine: Detailed study,''
\emph{J. Acoust. Soc. Am.} \textbf{107}, 3148--3166 (2000).
\texttt{doi:10.1121/1.429343}

\bibitem{Tijani2002a}
M.~E.~H. Tijani, J.~C.~H. Zeegers, and A.~T.~A.~M. de~Waele,
``The optimal stack spacing for thermoacoustic refrigeration,''
\emph{J. Acoust. Soc. Am.} \textbf{112}, 128--133 (2002).
\texttt{doi:10.1121/1.1487842}

\bibitem{Tijani2002b}
M.~E.~H. Tijani, J.~C.~H. Zeegers, and A.~T.~A.~M. de~Waele,
``Prandtl number and thermoacoustic refrigerators,''
\emph{J. Acoust. Soc. Am.} \textbf{112}, 134--143 (2002).
\texttt{doi:10.1121/1.1489451}

\bibitem{Tijani2002c}
M.~E.~H. Tijani, J.~C.~H. Zeegers, and A.~T.~A.~M. de~Waele,
``Design of thermoacoustic refrigerators,''
\emph{Cryogenics} \textbf{42}, 49--57 (2002).
\texttt{doi:10.1016/S0011-2275(01)00179-5}

\bibitem{Biwa2010}
T.~Biwa, D.~Hasegawa, and T.~Yazaki,
``Low temperature differential thermoacoustic Stirling engine,''
\emph{Appl. Phys. Lett.} \textbf{97}, 034102 (2010).
\texttt{doi:10.1063/1.3464554}

\bibitem{Symko2004}
O.~G. Symko, E.~Abdel-Rahman, Y.~S. Kwon, M.~Emmi, and R.~Behunin,
``Design and development of high-frequency thermoacoustic engines for thermal management in microelectronics,''
\emph{Microelectron. J.} \textbf{35}, 185--191 (2004).
\texttt{doi:10.1016/j.mejo.2003.09.017}

\bibitem{FlitcroftSymko2013}
M.~Flitcroft and O.~G. Symko,
``Ultrasonic thermoacoustic energy converter,''
\emph{Ultrasonics} \textbf{53}, 672--676 (2013).
\texttt{doi:10.1016/j.ultras.2012.10.003}

\bibitem{CurzonAhlborn1975}
F.~L. Curzon and B.~Ahlborn,
``Efficiency of a Carnot engine at maximum power output,''
\emph{Am. J. Phys.} \textbf{43}, 22--24 (1975).
\texttt{doi:10.1119/1.10023}

\bibitem{VanDenBroeck2005}
C.~Van~den~Broeck,
``Thermodynamic efficiency at maximum power,''
\emph{Phys. Rev. Lett.} \textbf{95}, 190602 (2005).
\texttt{doi:10.1103/PhysRevLett.95.190602}

\bibitem{YuJaworskiAbduljalil2009}
Z.~Yu, A.~J. Jaworski, and A.~S. Abduljalil,
``Impact of viscous and heat relaxation loss on the critical temperature gradients of thermoacoustic stacks,''
\emph{Int. J. Aerosp. Mech. Eng.} \textbf{3}, 88--94 (2009).

\bibitem{YuJaworski2010}
Z.~Yu and A.~J. Jaworski,
``Impact of acoustic impedance and flow resistance on the power output capacity of the regenerators in travelling-wave thermoacoustic engines,''
\emph{Energy Convers. Manag.} \textbf{51}, 350--359 (2010).
\texttt{doi:10.1016/j.enconman.2009.09.032}

\bibitem{JohnsonKoplikDashen1987}
D.~L. Johnson, J.~Koplik, and R.~Dashen,
``Theory of dynamic permeability and tortuosity in fluid-saturated porous media,''
\emph{J. Fluid Mech.} \textbf{176}, 379--402 (1987).
\texttt{doi:10.1017/S0022112087000727}

\bibitem{Torquato1990}
S.~Torquato,
``Relationship between permeability and diffusion-controlled trapping constant of porous media,''
\emph{Phys. Rev. Lett.} \textbf{64}, 2644--2646 (1990).
\texttt{doi:10.1103/PhysRevLett.64.2644}

\bibitem{ChampouxAllard1991}
Y.~Champoux and J.-F. Allard,
``Dynamic tortuosity and bulk modulus in air-saturated porous media,''
\emph{J. Appl. Phys.} \textbf{70}, 1975--1979 (1991).
\texttt{doi:10.1063/1.349482}

\bibitem{AvellanedaTorquato1991}
M.~Avellaneda and S.~Torquato,
``Rigorous link between fluid permeability, electrical conductivity, and relaxation times for transport in porous media,''
\emph{Phys. Fluids A} \textbf{3}, 2529--2540 (1991).
\texttt{doi:10.1063/1.858194}

\bibitem{Pride1993}
S.~R. Pride, F.~D. Morgan, and A.~F. Gangi,
``Drag forces of porous-medium acoustics,''
\emph{Phys. Rev. B} \textbf{47}, 4964--4978 (1993).
\texttt{doi:10.1103/PhysRevB.47.4964}

\bibitem{Lafarge1997}
D.~Lafarge, P.~Lemarinier, J.~F. Allard, and V.~Tarnow,
``Dynamic compressibility of air in porous structures at audible frequencies,''
\emph{J. Acoust. Soc. Am.} \textbf{102}, 1995--2006 (1997).
\texttt{doi:10.1121/1.419690}

\bibitem{Kergomard2013}
J.~Kergomard, D.~Lafarge, and J.~Gilbert,
``Transients in porous media: Exact and modelled time-domain Green's functions,''
\emph{Acta Acust. united Acust.} \textbf{99}, 557--571 (2013).
\texttt{doi:10.3813/AAA.918635}

\bibitem{AllardAtalla2009}
J.~F. Allard and N.~Atalla,
\emph{Propagation of Sound in Porous Media: Modelling Sound Absorbing Materials}, 2nd ed.
(Wiley, Chichester, 2009).
\texttt{doi:10.1002/9780470747339}

\bibitem{Ou2014}
M.-J.~Y. Ou,
``On reconstruction of dynamic permeability and tortuosity from data at distinct frequencies,''
\emph{Inverse Problems} \textbf{30}, 095002 (2014).
\texttt{doi:10.1088/0266-5611/30/9/095002}

\bibitem{Rozanov2000}
K.~N. Rozanov,
``Ultimate thickness to bandwidth ratio of radar absorbers,''
\emph{IEEE Trans. Antennas Propag.} \textbf{48}, 1230--1234 (2000).
\texttt{doi:10.1109/8.884491}

\bibitem{YangSheng2017}
M.~Yang, S.~Chen, C.~Fu, and P.~Sheng,
``Optimal sound-absorbing structures,''
\emph{Mater. Horiz.} \textbf{4}, 673--680 (2017).
\texttt{doi:10.1039/C7MH00129K}

\bibitem{Norris2017}
A.~N. Norris,
``An inequality for longitudinal and transverse wave attenuation coefficients,''
\emph{J. Acoust. Soc. Am.} \textbf{141}, 475--479 (2017).
\texttt{doi:10.1121/1.4974152}

\bibitem{BrennanTo2001}
M.~J. Brennan and W.~M. To,
``Acoustic properties of rigid-frame porous materials---an engineering perspective,''
\emph{Appl. Acoust.} \textbf{62}, 793--811 (2001).
\texttt{doi:10.1016/S0003-682X(00)00080-3}

\bibitem{Meng2022}
Y.~Meng, V.~Romero-Garc\'ia, G.~Gabard, J.-P. Groby, C.~Bricault, S.~Goud\'e, and P.~Sheng,
``Fundamental constraints on broadband passive acoustic treatments in unidimensional scattering problems,''
\emph{Proc. R. Soc. A} \textbf{478}, 20220287 (2022).
\texttt{doi:10.1098/rspa.2022.0287}

\bibitem{Qu2026}
S.~Qu, Z.~Yu, E.~Dong, M.~Yang, and N.~X. Fang,
``Acoustic analogy of quantum Baldin sum rule for optimal causal scattering,''
\emph{Phys. Rev. Lett.} \textbf{136}, 226902 (2026).
\texttt{doi:10.1103/dbs8-g68w}

\bibitem{Zhang2026}
Z.~Zhang, X.~Han, Y.~Hu, B.~Huang, H.~B. Kilcoyne, and L.~Huang,
``On causality and upper limit of sound absorption under normal incidence,''
\emph{npj Acoustics} \textbf{2}, 21 (2026).
\texttt{doi:10.1038/s44384-026-00053-w}

\bibitem{Bernland2011}
A.~Bernland, A.~Luger, and M.~Gustafsson,
``Sum rules and constraints on passive systems,''
\emph{J. Phys. A: Math. Theor.} \textbf{44}, 145205 (2011).
\texttt{doi:10.1088/1751-8113/44/14/145205}

\bibitem{Lafarge2026}
D.~Lafarge, A.~Bouchendouka, and Z.~E.~A. Fellah,
``Boundary layers, displacement flow, and the high-frequency response of porous media: Beyond the viscous and thermal characteristic lengths, order by order,''
\texttt{arXiv:2611.06354} (2026).

\bibitem{PanWang2026}
J.~Pan and L.~Wang,
``Quantitative thermoviscous Darcy limits in periodic and bounded domains,''
\texttt{arXiv:2610.09528} (2026).

\bibitem{Scalo2015}
C.~Scalo, S.~K. Lele, and L.~Hesselink,
``Linear and nonlinear modelling of a theoretical travelling-wave thermoacoustic heat engine,''
\emph{J. Fluid Mech.} \textbf{766}, 368--404 (2015).
\texttt{doi:10.1017/jfm.2014.745}

\bibitem{Lin2016}
J.~Lin, C.~Scalo, and L.~Hesselink,
``High-fidelity simulation of a standing-wave thermoacoustic--piezoelectric engine,''
\emph{J. Fluid Mech.} \textbf{808}, 19--60 (2016).
\texttt{doi:10.1017/jfm.2016.609}

\bibitem{Lin2017}
J.~Lin, C.~Scalo, and L.~Hesselink,
``High-fidelity simulation of an ultrasonic standing-wave thermoacoustic engine with bulk viscosity effects,''
\texttt{arXiv:1702.00475} (2017).

\bibitem{Dhuley2010}
R.~C. Dhuley,
``Investigations on a thermoacoustic refrigerator,''
M.Tech.\ thesis, IIT Bombay (2010), \texttt{arXiv:1610.00210}.

\bibitem{DhuleyAtrey2016}
R.~C. Dhuley and M.~D. Atrey,
``Design guidelines for a thermoacoustic refrigerator,''
\texttt{arXiv:1601.05149} (2016).

\bibitem{Debeleac2019}
C.~Debeleac, P.~Nechita, and S.~Nastac,
``Computational investigations on soundproof applications of foam-formed cellulose materials,''
\emph{Polymers} \textbf{11}, 1223 (2019).
\texttt{doi:10.3390/polym11071223}

\bibitem{Yang2020}
T.~Yang, F.~Saati, J.-P. Groby, X.~Xiong, M.~Petr\r{u}, R.~Mishra, J.~Militk\'y, and S.~Marburg,
``Characterization on polyester fibrous panels and their homogeneity assessment,''
\emph{Polymers} \textbf{12}, 2098 (2020).
\texttt{doi:10.3390/polym12092098}

\bibitem{Tran2024}
Q.~V. Tran, C.~Perrot, R.~Panneton, M.~T. Hoang, L.~Dejaeger, V.~Marcel, and M.~Jouve,
``Effect of polydispersity on the transport and sound absorbing properties of three-dimensional random fibrous structures,''
\emph{Int. J. Solids Struct.} \textbf{296}, 112840 (2024); \texttt{arXiv:2309.09388}.
\texttt{doi:10.1016/j.ijsolstr.2024.112840}

\bibitem{VanDamme2024}
B.~Van~Damme, T.~Cavalieri, C.-T. Nguyen, and C.~Perrot,
``Enhancement of the sound absorption of closed-cell mineral foams by perforations: Manufacturing process and model-supported adaptation,''
\emph{Materials \& Design} \textbf{249}, 113540 (2025); preprint table \texttt{arXiv:2408.14933} (2024).
\texttt{doi:10.1016/j.matdes.2024.113540}

\bibitem{JohnstonSharma2021}
W.~Johnston and B.~Sharma,
``Additive manufacturing of fibrous sound absorbers,''
\emph{Additive Manufacturing} \textbf{41}, 101984 (2021); \texttt{arXiv:2101.05114}.
\texttt{doi:10.1016/j.addma.2021.101984}

\bibitem{Evans2010}
L.~C. Evans,
\emph{Partial Differential Equations}, 2nd ed.
(American Mathematical Society, Providence, RI, 2010).

\bibitem{Grisvard1985}
P.~Grisvard,
\emph{Elliptic Problems in Nonsmooth Domains}
(Pitman, Boston, 1985; reprinted by SIAM, Philadelphia, 2011).

\bibitem{Temam1977}
R.~Temam,
\emph{Navier--Stokes Equations: Theory and Numerical Analysis}
(North-Holland, Amsterdam, 1977; reprinted by AMS Chelsea, Providence, RI, 2001).

\bibitem{Nussenzveig1972}
H.~M. Nussenzveig,
\emph{Causality and Dispersion Relations}
(Academic Press, New York, 1972).

\bibitem{CioranescuMurat1997}
D.~Cioranescu and F.~Murat,
``A strange term coming from nowhere,''
in \emph{Topics in the Mathematical Modelling of Composite Materials},
edited by A.~Cherkaev and R.~Kohn
(Birkh\"auser, Boston, 1997), pp.~45--93.
\texttt{doi:\detokenize{10.1007/978-1-4612-2032-9_4}}

\bibitem{Ozawa1981}
S.~Ozawa,
``Singular variation of domains and eigenvalues of the Laplacian,''
\emph{Duke Math. J.} \textbf{48}, 767--778 (1981).
\texttt{doi:10.1215/S0012-7094-81-04842-0}

\bibitem{Daners2003}
D.~Daners,
``Dirichlet problems on varying domains,''
\emph{J. Differential Equations} \textbf{188}, 591--624 (2003).
\texttt{doi:10.1016/S0022-0396(02)00105-5}

\end{thebibliography}
\end{document}